\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.92in,textheight=8.55in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Constant-factor hardness of complex tensor border rank},pdfauthor={},pdfsubject={Tensor rank, approximation and finite schemes},pdfkeywords={border rank, vertex cover, cactus rank, approximation hardness, stability}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\begin{document}

\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small ALGEBRAIC COMPLEXITY \quad / \quad TENSOR GEOMETRY}
\hfill{\small 15 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{23pt}
{\color{ink}\fontsize{26}{31}\selectfont\bfseries
Constant-factor hardness of\\complex tensor border rank\par}
\vspace{24pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
For every fixed rational $1<\gamma<250/249$, it is NP-hard to
distinguish ordinary rank at most $r$ from complex border cactus
rank greater than $\gamma r$ on binary three-way tensors. Ordinary
rank, border rank and both cactus ranks agree on the constructed
inputs. The threshold is determined by the dimensions. The separation
persists throughout a ball of fixed positive relative Frobenius
radius in the negative case.\par\medskip
For a graph with $m$ edges we construct a tensor with $3m$ ones
whose four ranks equal $m$ plus the minimum vertex-cover size.
A normalized matrix of linear forms gives a common subspace on which
one row satisfies a commutation identity. The subspace survives
degeneration. For bounded degree and every orientation, reducing
rank by $s$ costs order $\sqrt{s}$ in Frobenius norm.\par\medskip
On concise binary cubes of side $d$, one can prescribe the positive
rank to be exactly $\beta d$ for any fixed rational $1<\beta<5/3$
and keep a linear gap. We prove a recovery theorem limiting one
approach to the endpoint $\beta=1$. We also characterize when two
specified optimal decompositions can be joined through arbitrary
optimal complex decompositions. This decision problem is
PSPACE-complete on the specified family.\par
\vfill
{\color{sea}\hrule height .45pt}\vspace{8pt}
{\small\color{stone}2020 Mathematics Subject Classification\quad
68Q17 \enspace 14N07 \enspace 15A69 \enspace 05C69\par}
\endgroup
\clearpage
\markboth{Overview}{}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

For a finite graph $G$, order the endpoints of each of its $m$
edges as $(a_i,b_i)$. Consider the $m$ bilinear forms
\begin{equation}\label{intro:forms}
 (x_{a_i}+x_{b_i})y_i+x_{b_i}z,\qquad 1\le i\le m.
\end{equation}
Each output uses a private variable $y_i$ and all use the same
variable $z$. Suppose we pay one unit for multiplying a linear
form in the $x$ variables by a linear form in the other variables.
All linear combinations are free. If a vertex cover $S$ is known,
compute $x_vz$ for $v\in S$. For an edge covered at $b_i$, the
remaining product is $(x_{a_i}+x_{b_i})y_i$. For an edge covered at
$a_i$, compute $(x_{a_i}+x_{b_i})(y_i+z)$ and subtract $x_{a_i}z$.
The total cost is at most $m+|S|$.

Could fewer products suffice if their coefficients could depend on
a parameter, grow without bound, and cancel in the limit? Our main
algebraic result is that even with this freedom the least cost is
\[
                         m+\tau(G),
\]
where $\tau(G)$ is the smallest size of a vertex cover. The formula
continues to hold for a larger class of representations by spans of
finite schemes and their limits. It yields a gap between the costs
on two families of binary inputs. A further argument puts an entire
ball around each negative instance outside the smaller rank locus.

\subsection{The approximation problem}

A simple tensor is a product $a\otimes b\otimes c$. We write $R$
for the minimum number of such terms in a sum and $\underline R$
for the minimum number when one takes the Zariski closure of the
set of sums. Over the complex numbers this latter closure agrees
with Euclidean closure. Indeed the set of sums is a polynomial
image and is constructible by Chevalley's theorem~\cite{pen:chevalley}.
A dense constructible subset contains a dense open subset on each
irreducible component, and a nonempty Zariski open subset of an
irreducible complex variety is Euclidean dense~\cite[Lemma~20]{main:dense}. In the bilinear
interpretation the three factors index the first linear forms,
the second linear forms and their output coefficients. A binary
tensor means that the given entries belong to $\{0,1\}$.
Coefficients of the decompositions are unrestricted.

Allowing all finite schemes of a given length on the Segre variety
in place of lists of points gives cactus rank $\operatorname{cR}$.
Allowing a closure after this change gives border cactus rank
$\underline{\operatorname{cR}}$. Section~\ref{pen:section} gives
precise definitions. In particular a lower bound on border cactus
rank applies to every rank considered here.

\begin{theorem}[Approximation and separation]\label{intro:main}
For every fixed rational $1<\gamma<250/249$ there exists a constant
$\theta>0$ such that the following promise problem is NP-hard under
deterministic polynomial-time many-one reductions. Given a binary
three-way tensor $T$ and a positive integer $r$, distinguish
\begin{align*}
 \text{yes}\quad &R(T)\le r,\\
 \text{no}\quad &\underline{\operatorname{cR}}(X)>\gamma r
       \quad\text{whenever } \|X-T\|_F\le\theta\|T\|_F .
\end{align*}
The inputs can have format $n\times(2n+1)\times 2n$ and three ones
per third-mode slice. The threshold is a polynomial-time computable
function of $n$. On both sides the four ranks of $T$ agree.
\end{theorem}
\begin{proof}
The graph formula is Theorem~\ref{pen:graph}. Theorem~\ref{red:explicit}
gives the gap before perturbation. Theorem~\ref{dist:hard} retains
any strictly smaller gap at positive relative tolerance. The
threshold in that proof uses a fixed intermediate factor larger than
$\gamma$. Theorem~\ref{orient:any} permits the balanced orientation
as well.
\end{proof}

For example take $\gamma=251/250$. An algorithm returning a number
between $\underline R(T)$ and $(251/250)\underline R(T)$ would
separate the two cases by comparison with $(251/250)r$. A symmetric
multiplicative error convention requires a smaller factor, since a
lower estimate on the negative side can be divided by that factor.
For this convention any $c>1$ with $c^2<250/249$ leads to the same
hardness by using an intermediate rational $\gamma>c^2$. The distance
in Theorem~\ref{intro:main} is an error in the input tensor. It is
distinct from both conventions for error in the numerical rank.

\subsection{Which threshold is hard?}

The flattening of a tensor in one mode is the linear map obtained by
contracting that factor against its dual. Matrix rank gives a lower
bound on each of our four ranks. Call a tensor concise when each of
these maps is injective. On a concise cube of side $d$ all three
lower bounds are $d$. The order of the quantifiers in the next
theorem is important. The parameter is fixed before the input size
grows.

\begin{theorem}[Location of the positive rank]\label{intro:place}
The following problems are NP-hard on concise binary cubes $X$ of
side $d$ with $3d-2$ ones.
\begin{enumerate}
\item For each rational $1<\beta<5/3$, distinguish
$R(X)=\beta d$ from
$\underline{\operatorname{cR}}(X)\ge\beta d+\delta_\beta d$
for a constant $\delta_\beta>0$.
\item For each rational $0<\sigma<1$, distinguish
$R(X)=d+d^\sigma$ from
$\underline{\operatorname{cR}}(X)\ge d+(1+c)d^\sigma$
for an absolute $c>0$.
\end{enumerate}
In each case the two ranks coincide on the inputs and the stated
positive rank is an integer.
\end{theorem}
\begin{proof}
These are Theorems~\ref{red:prescribed} and~\ref{red:power}. The
equality of ranks is supplied by Lemma~\ref{red:last}.
\end{proof}

For a separate explicit factor on concise cubes one may use
$449/448$ with positive rank at most a dimension-dependent threshold
(Theorem~\ref{red:cube}). For the second part of
Theorem~\ref{intro:place}, the relative gap in total rank tends to
zero. The constant-factor statement there concerns the excess over
$d$. In particular no passage to a limit in $\beta$ or $\sigma$
gives a constant-factor gap at positive rank exactly $d$.
For the family of cubes used here, equality at $d$ is detected by a
star, and even a factor-two estimate of the excess is efficient
(Propositions~\ref{red:range} and~\ref{red:read}).

\subsection{How the lower bound works}

Contracting the coefficient tensor of~\eqref{intro:forms} by a
probe $y$ in the vertex coordinates gives an $(m+1)$-by-$m$ matrix.
Its top block is diagonal with entries $y_{a_i}+y_{b_i}$ and its
bottom row has entries $y_{b_i}$. For a general tensor of this
format choose a probe at which the top block is invertible. A
constant row operation makes the top block there the identity and
the last row zero. Write $M(y)$ and $w(y)$ for the resulting blocks
at an arbitrary probe.

Theorem~\ref{pen:kernel} shows that a budget of $m+k$ terms forces a
subspace $L$ of codimension at most $k$ on which
\[
                       w(y)M(t)=w(t)M(y).
\]
It is the \emph{same} $L$ for every coordinate of this row identity.
The proof compresses multiplication operators in a commutative
algebra and controls the row directions lost in the compression.
Passing to the Grassmannian keeps the subspace even when no term
of a decomposing family has a finite limit. On the graph input
the identity says that adjacent vertex coordinates restrict to
dependent functionals on $L$. A coordinate basis of $L^*$ therefore
indexes an independent set of size at least $n-k$.

This description also explains the need for the shared variable $z$.
The normalized square blocks of the graph tensor commute on the
entire probe space. Their commutators by themselves see no cover
number. The extra row detects all edge constraints without one
additional row per constraint.

\subsection{Distances and certificates}

For maximum degree bounded by $D$ the distance from the graph tensor
of rank $r_G$ to rank at most $r_G-s$ is bounded above and below by
positive constants depending only on $D$ times $\sqrt{s}$. The
upper estimate comes from erasing slices. The lower estimate has
three ingredients.
\begin{enumerate}
\item A choice of complex phases keeps the errors from different
columns from adding coherently in the normalization. This choice
is made after the perturbation is known.
\item A singular reference contraction is repaired using a number
of simple terms bounded by a constant times the squared error.
We control the operator norm on a slightly smaller subspace.
\item Squared maximal minors give a probability law on sets of
coordinates. Its expected number of internal edges bounds how
far the selected set can be from independence.
\end{enumerate}
Theorem~\ref{dist:profile} gives the calculation for a decreasing
color order. Section~\ref{sec:orientation} modifies the phase choice
to handle directed cycles.

For every orientation and with no degree restriction, an explicit
list whose sum has sufficiently small entry error yields a cover
with at most the list length minus $m$ vertices
(Theorem~\ref{rob:graph}). A more demanding task is to recover a
cover when only a tensor and maps are given. Suppose $U$ is rational,
its largest flattening has rank $r$, and a supplied triple of
rational linear maps depending on one parameter sends $U$ to $T_G$
in the limit. If $U$ has cactus rank $r$, we can find a cover of
size at most $r-m$ deterministically in polynomial time. The maps
may have poles, and the spanning scheme of $U$ can be unknown and
nonreduced. Theorem~\ref{ext:main} includes entry error, and
Theorem~\ref{ext:quadratic} gives a recovery bound quadratic in
Frobenius error for the decreasing orientation.

Thus a proposed reduction that raises the flattening bound to the
positive threshold and supplies such maps would already solve the
cover problem on its positive inputs. A proposed cover can be checked
without any promise on the negative inputs. Corollary~\ref{ext:barrier}
makes this limitation precise.

\subsection{Related results and distinctions}

H{\aa}stad~\cite{main:hastad} proved hardness results for ordinary
tensor rank, including NP-completeness over finite fields. Hillar and
Lim~\cite{main:hillar} studied a range of tensor problems, and
Schaefer and \v{S}tefankovi\v{c}~\cite{main:ss} related exact rank to
existential feasibility over the ground field. Swernofsky~\cite{main:sw}
proved constant-factor hardness of ordinary rank over every field,
with factors below $1+1/1852$. Derksen's rank minimization
construction~\cite{pen:derksen} gives the ordinary-rank calculation
for a family containing our tensors. An ordinary lower bound can
disappear under degeneration. The examples of
Corollary~\ref{pen:strict} exhibit this behavior in the same format
as our more general formula.

The threshold theorem in Ganz~\cite{main:ganz} already distinguishes
an exact rational decomposition from border cactus rank greater than
the specified number of independent symmetric slices. Its threshold
equals a flattening rank. It also gives a quantitative separation and
coloring recovery for that threshold. The present reduction uses
vertex cover, permits the threshold to exceed the flattening bound
and obtains a multiplicative gap. The prescribed-ratio and recovery
results describe how the two threshold regimes interact.

The obstruction is related to Strassen's commutation equations
\cite{pen:strassen}, their generalizations~\cite{main:lm}, and
commuting extensions~\cite{pen:commute,pen:abelian}. The finite
algebra formulation lets us treat arbitrary spanning schemes in the
same calculation. For the distinction between finite scheme spans,
their closure and ordinary degenerations see
\cite{pen:cactus,pen:wild,pen:apolar}. The unrestriction results of
Jagie\l{}\l{}a and Jelisiejew~\cite{pen:apolar} motivate the question
of what information is present in maps from a source at its
flattening bound. We impose explicit field and representation
conditions when a polynomial-time recovery algorithm is involved.

Approximation of the tensor itself is subject to nonattainment
phenomena for ordinary rank~\cite{main:silva}. Our distance statements
therefore use infima or quantified balls. They do not assume an
algorithm returns a closest tensor. The reductions use the precise
combinatorial promises of~\cite{red:CC,red:GGJS,red:Petrank}. We
separate the explicit numerical factor from the gap with exact
completeness since they rely on different source promises.

\subsection{Reading the proofs}

For the main numerical gap one may read
Sections~\ref{pen:section}, \ref{pen:graphsec} and~\ref{red:section}
in sequence. The one-row formula and its geometric consequences are
developed in Sections~\ref{pen:diagonal}--\ref{pen:recognize}.
Sections~\ref{sec:geometry} and~\ref{sec:paths} treat the subspaces
as a scheme and use them to obstruct paths between decompositions.
In particular, connectivity for two supplied cover decompositions
is PSPACE-complete even though their optimality is promised.
Section~\ref{sec:sum} explains when the lower bounds can be combined
across different tensors. The final group of results, beginning
with Section~\ref{ext:source}, develops the extraction algorithm
in all three possible choices of the maximizing mode.

We write $a_i,b_i$ interchangeably with $a(i),b(i)$ for edge
endpoints. The first, second and third tensor factors are called the
variable, row and column modes in the contraction picture. A fiber
is obtained by varying one index and fixing the other two, while a
slice fixes one index. All algorithms with rational coefficients
count bit operations unless otherwise indicated.

\section{A subspace obstruction for a rectangular family of matrices}\label{pen:section}

The lower bound starts with a distinguished square block of
a matrix of linear forms. The rest of the matrix carries information
even when the distinguished block is already diagonal. We need an
obstruction that uses all columns at once. A convenient way to retain
this information is to bound the codimension of a \emph{single}
subspace on which a list of alternating forms vanishes.

In this section the ground field $F$ is algebraically closed, of any
characteristic. The field for the complexity result can be taken to be
$\mathbb C$ throughout. All spaces are finite dimensional. We write
$\mathbb P(A)$ for the space of lines in $A$. We use $T(y)$ for the
contraction of $T\in A\otimes B\otimes C$ with $y\in A^*$, written as a
matrix from $C^*$ to $B$. Thus the first factor indexes linear forms,
the second indexes rows, and the third indexes columns.

\subsection{The four rank bounds}

We specify the convention for finite schemes since two different
closure operations will occur. Put
\[
 X=\mathbb P(A)\times\mathbb P(B)\times\mathbb P(C)
     \ \subseteq\ \mathbb P(A\otimes B\otimes C)
\]
in its Segre embedding. For a finite closed subscheme $Z$ of $X$, its
linear span is the intersection of the hyperplanes whose equations
vanish \emph{on the scheme}. In particular, vanishing on the points of
the support alone is insufficient. The length of $Z$ is
$\dim_F H^0(Z,\mathcal O_Z)$. We use the cactus rank convention of
finite scheme spans, as in \cite{pen:cactus,pen:apolar}.

\begin{definition}\label{pen:four}
For a nonzero tensor $T$, let $R(T)$ be the minimum number of simple
tensors in an expression for $T$ as a sum. Let
$\operatorname{cR}(T)$ be the minimum length of a finite closed
subscheme $Z\subseteq X$ whose span contains $[T]$. Define
$\underline R(T)$ and $\underline{\operatorname{cR}}(T)$ by taking,
respectively, the minimum $s$ such that $T$ belongs to the Zariski
closure of the locus $R\le s$ or $\operatorname{cR}\le s$ in the
affine tensor space. All four values are zero at zero.
\end{definition}

The definitions give
\begin{equation}\label{pen:order}
\begin{aligned}
 \underline{\operatorname{cR}}(T)&\le\underline R(T)\le R(T),\\
 \underline{\operatorname{cR}}(T)&\le\operatorname{cR}(T)\le R(T).
\end{aligned}
\end{equation}
Indeed, finitely many points supporting a decomposition form a
reduced finite scheme. We need no ordering between the two middle
quantities. The closure for border cactus rank is taken after allowing
all finite schemes, including schemes that cannot be deformed to
reduced schemes of the same length. In particular a proof for the
border of sums of simple tensors alone would leave the left side of
\eqref{pen:order} untreated.

\subsection{Multiplication in a finite algebra}

We record exactly the part of the finite algebra description of
scheme spans that is needed below. For more general results on
restriction of multiplication tensors, see \cite{pen:apolar}.
The direct argument also explains why no nondegeneracy assumption
on a trace pairing is appropriate.

\begin{lemma}\label{pen:algebra}
Suppose $[T]$ is in the span of a finite scheme $Z$ of length $s$ on
$X$. There exist a commutative unital algebra $D$ of dimension $s$,
linear maps
\[
 a:A^*\to D,\qquad b:B^*\to D,\qquad c:C^*\to D
\]
and a linear functional $\ell:D\to F$ such that
\begin{equation}\label{pen:pair}
 T(y,\beta,\gamma)=\ell\big(a(y)b(\beta)c(\gamma)\big).
\end{equation}
One may take $a(u)=1$ for any $u\in A^*$ nonvanishing at all
first coordinates of the support. Each matrix flattening has rank
at most $s$.
\end{lemma}

\begin{proof}
Take $D=H^0(Z,\mathcal O_Z)$. Choose linear forms $u,v,w$ in the
three factors that vanish at none of the corresponding coordinates
of the support. Such forms exist because a finite union of proper
hyperplanes cannot cover a vector space over an infinite field.
The open set defined by $uvw\ne0$ contains $Z$, including its
nilpotent structure. On this open set the ratios
$y/u,\beta/v,\gamma/w$ are regular functions. Their restrictions
give $a(y),b(\beta),c(\gamma)$. Dividing a trilinear form by $uvw$
and restricting to $Z$ gives a linear map
\[
 \rho:A^*\otimes B^*\otimes C^*\longrightarrow D.
\]
Its kernel consists of exactly the linear equations of the span.
Evaluation against $T$ vanishes on this kernel. Thus it factors
through a functional on $\operatorname{im}\rho$, which extends by
linear algebra to $\ell$ on $D$. Applying this observation to a
product of linear forms proves \eqref{pen:pair}.

For example the map $y\mapsto T(y)$ factors through $a$ and the map
$d\mapsto[(\beta,\gamma)\mapsto \ell(d b(\beta)c(\gamma))]$. Its
rank is bounded by $\dim D$. Permuting the inputs proves all three
bounds.
\end{proof}

The flattening bounds persist on the closure by the minor
equations. The same is true of the bound on the rank of any
matrix $T(y)$ for a fixed $y$, either by the factorization in the
proof or by taking a submatrix of the flattening after changing
basis. In particular an invertible $m$-rowed minor in such a
contraction implies $\underline{\operatorname{cR}}(T)\ge m$.

Fix bases of $B$ and $C$. In a basis of $D$, let $D(y)$ denote the
matrix of multiplication by $a(y)$. The columns of a matrix $Q_0$
are the coordinate vectors of $c(\gamma_j)$ for the dual basis of
$C^*$. The rows of $P_0$ are the functionals
$d\mapsto \ell(b(\beta_i)d)$ for the dual basis of $B^*$. Then
\begin{equation}\label{pen:factor}
 T(y)=P_0 D(y)Q_0,\qquad D(u)=I_s,\qquad
 D(y)D(t)=D(t)D(y).
\end{equation}
For a reduced scheme the multiplication matrices are diagonal in a
basis of point idempotents. In general they may have nilpotent
parts. The only properties of these matrices used below are
linearity, their normalization at $u$, and pairwise commutation.

\subsection{Normalization and the common subspace}

Write $n=\dim A$. In bases of the last two factors, take a matrix
of size $(m+1)\times(m+q)$, where $m\ge1$ and $q\ge0$, of the form
\[
 T(y)=
 \begin{pmatrix}
 B(y)&H(y)\\
 b(y)&h(y)
 \end{pmatrix}.
\]
Here $B(y)$ is $m\times m$, $b(y)$ is a single row of length $m$,
and the last $q$ columns may be absent. Assume $B(u)$ is invertible.
Left multiplication by
\[
 \begin{pmatrix}
 B(u)^{-1}&0\\
 -b(u)B(u)^{-1}&1
 \end{pmatrix}
\]
gives a matrix whose blocks we name as follows.
\begin{equation}\label{pen:norm}
 \begin{pmatrix}
 M(y)&N(y)\\
 w(y)&v(y)
 \end{pmatrix}
 =
 \begin{pmatrix}
 B(u)^{-1}B(y)&B(u)^{-1}H(y)\\
 b(y)-b(u)M(y)&h(y)-b(u)N(y)
 \end{pmatrix}.
\end{equation}
In particular $M(u)=I_m$ and $w(u)=0$. There is no hypothesis on
$N(u)$ or $v(u)$.

\begin{theorem}[Common subspace]\label{pen:kernel}
If $\underline{\operatorname{cR}}(T)\le m+k$ for $k\ge0$, there is a
linear subspace $L\subseteq A^*$ of codimension at most $k$ such that
\begin{align}
 w(y)M(t)&=w(t)M(y) &&(y,t\in L),\label{pen:alt}\\
 v(y)&=w(y)N(u) &&(y\in L).\label{pen:tail}
\end{align}
The same conclusion holds under $\underline R(T)\le m+k$.
The assertion is valid for every fixed $u$ with $B(u)$ invertible.
The subspace may depend on $u$.
\end{theorem}

\begin{proof}
The case $k\ge n$ is immediate from $L=0$. Suppose $k<n$ and put
$d=n-k$. It suffices to find a subspace of dimension $d$ since
both identities are preserved by shrinking $L$.

\smallskip\noindent\emph{Commuting matrices.}
First suppose \eqref{pen:factor} holds at the chosen $u$ with
$s\le m+k$. Apply the normalizing row operation to $P_0$, calling
the resulting top $m$ rows $P$ and the final row $p$. Write
$Q_0=[\,Q\ Q'\,]$ in blocks of $m$ and $q$ columns. Thus
\[
 M(y)=PD(y)Q,\quad w(y)=pD(y)Q,\quad
 N(y)=PD(y)Q',\quad v(y)=pD(y)Q'.
\]
At $u$ these give $PQ=I_m$, $pQ=0$ and $PQ'=N(u)$. In particular
$s\ge m$. Put $K=I_s-QP$. This idempotent acts as zero on
$\operatorname{im}Q$ and as the identity on $\ker P$. These are
complementary subspaces since $PQ=I_m$. Consequently
$\operatorname{rank}K=s-m$.

The map $y\mapsto pD(y)K$ is linear and takes its values in the
row space of $K$, of dimension $s-m\le k$. Choose $L$ of dimension
$d$ inside its kernel. For $y\in L$ one has
\begin{equation}\label{pen:left}
 pD(y)=pD(y)QP=w(y)P.
\end{equation}
Multiplication on the right by $Q'$ gives \eqref{pen:tail}.
Multiplication on the right by $D(t)Q$ gives
\[
 w(y)M(t)=pD(y)D(t)Q.
\]
If also $t\in L$, the right side is unchanged by exchanging $y$ and
$t$. This proves \eqref{pen:alt}.

\smallskip\noindent\emph{Closedness on the minor chart.}
Let $\mathcal U$ consist of the pairs $(T,u)$ given by
$\det B(u)\ne0$. The entries in \eqref{pen:norm}, viewed as
coefficients of linear maps in $y$, are regular on $\mathcal U$.
Form the incidence subset of
$\mathcal U\times\operatorname{Gr}(d,A^*)$ defined by
\eqref{pen:alt} and \eqref{pen:tail}. On each standard
Grassmannian chart, take a basis matrix for $L$ with a prescribed
identity minor. Test \eqref{pen:alt} on all pairs of its columns
and \eqref{pen:tail} on each column. These are regular equations,
and by bilinearity and linearity their common zero sets agree on
overlaps. The incidence subset is therefore closed. The Grassmannian
is projective under the Pl\"ucker embedding. The projection of the
incidence subset to $\mathcal U$ is closed by properness of
projective morphisms \cite{pen:proper}. Call this projection
$\mathcal E$.

\smallskip\noindent\emph{Removing the support condition.}
Fix any $T$ of cactus rank at most $m+k$ with a nonempty fiber
$\mathcal U_T$. Choose one witnessing scheme. The points of
$\mathcal U_T$ where the first coordinates of its support all
evaluate nontrivially form a dense open subset of $\mathcal U_T$.
On that subset Lemma~\ref{pen:algebra} applies with exactly the
specified $u$. The first part of the proof gives membership in
$\mathcal E$. The fiber $\mathcal E_T$ is closed in $\mathcal U_T$,
so the inclusion holds at every $u$ in that fiber of $\mathcal U$.
This step allows a reference contraction selected solely from $T$,
even when the witness has points in its kernel.

\smallskip\noindent\emph{Passing to the border.}
Finally fix $u$. In the open set of tensors with $\det B(u)\ne0$,
the fiber of $\mathcal E$ contains all tensors of cactus rank at most
$m+k$. A closed subset of an open set containing a locus there
contains the intersection of that open set with the ambient closure
of the locus. This proves the border cactus claim. Equation
\eqref{pen:order} gives the border rank claim.
\end{proof}

The argument is related to Strassen's commutation equations
\cite{pen:strassen,pen:abelian} and to the use of commuting
extensions in tensor rank bounds \cite{pen:commute}. In the square
block alone one obtains
\[
 M(y)M(t)-M(t)M(y)
  =P\big(D(t)KD(y)-D(y)KD(t)\big)Q.
\]
Each term on the right has rank at most $s-m$. This gives the
familiar rank bound on each commutator. For the matrices used in
the graph construction the left side is identically zero on the
entire first dual space. The extra row in \eqref{pen:left} changes
what can be measured. It gives a map into a space of dimension
$s-m$ and its kernel controls all columns simultaneously. For
$q>0$ this very same kernel also controls the extra columns.

\begin{remark}[The ordinary and real versions]\label{pen:real}
For a sum of $s$ simple tensors over an infinite field, one can take
$D(y)$ diagonal after choosing $u$ nonzero on all the first
factors. The diagonal entries are the evaluations at $y$ divided
by the evaluations at $u$. Absorb the denominators' inverses in
the diagonal entries and the evaluations at $u$ in the second
factors. This gives \eqref{pen:factor} without schemes. Over
$\mathbb R$ and for a fixed $u$ with $\det B(u)\ne0$, one may
perturb the first factors by arbitrarily small amounts to obtain
nonzero evaluations while staying on the minor chart. The
Grassmannian of real $d$-planes is compact, since it is identified
with the symmetric idempotent matrices of trace $d$, which form a
closed bounded set. A sequence of real rank at most $m+k$ converging
to $T$ therefore gives a real subspace $L$ for \eqref{pen:alt} and
\eqref{pen:tail}. To see the identities pass to the limit, project
each vector of the limiting $L$ orthogonally to the approximating
planes and use continuity of \eqref{pen:norm}. No bound on the
individual simple terms is required.
\end{remark}

\section{The graph construction}\label{pen:graphsec}

Let $G$ be a finite simple graph on $n$ vertices with $m\ge1$ edges.
Write $\tau(G)$ for its vertex cover number and $\alpha(G)$ for
its independence number. These parameters sum to $n$ because
complementation interchanges independent sets and vertex covers.
Index the edges by $i=1,\ldots,m$ and choose an order $(a(i),b(i))$
for the two endpoints of each. Let $A$ have basis $e_v$ indexed by
the vertices, $B$ have basis $f_1,\ldots,f_m,z$, and $C$ have basis
$c_1,\ldots,c_m$. Define
\begin{equation}\label{pen:graphdef}
 T_G=\sum_{i=1}^m
 \big((e_{a(i)}+e_{b(i)})\otimes f_i
                  +e_{b(i)}\otimes z\big)\otimes c_i.
\end{equation}
The basis vector $f_i$ occurs in just column $i$ of the contraction
matrix. We will call such a row private to the column. The row
indexed by $z$ is shared among all columns. There are exactly $3m$
nonzero entries, each equal to one.

\begin{theorem}[Graph formula]\label{pen:graph}
Over any algebraically closed field,
\[
 \underline{\operatorname{cR}}(T_G)
 =\operatorname{cR}(T_G)=\underline R(T_G)=R(T_G)=m+\tau(G).
\]
Over every field the ordinary rank is $m+\tau(G)$ and stays equal
to its geometric border rank, computed over an algebraic closure.
The same value is obtained for real Euclidean border rank.
\end{theorem}

\begin{proof}
For the upper bound fix a minimum cover $S$ and designate an
endpoint of each edge belonging to $S$. For an edge $(a,b)$, if
$b$ is designated, write the column tensor in $A\otimes B$ as
\[
 (e_a+e_b)\otimes f_i+e_b\otimes z.
\]
If $a$ is designated, write it as
\[
 (e_a+e_b)\otimes(f_i+z)-e_a\otimes z.
\]
In both cases one simple term is assigned to column $i$. All
remaining terms can be grouped by designated vertex. Their sum is
\[
 \sum_{v\in S} e_v\otimes z\otimes
        \left(\sum_{i\ {\rm designating}\ v}\epsilon_i c_i\right),
\]
where $\epsilon_i=1$ for designation of $b(i)$ and $\epsilon_i=-1$
for designation of $a(i)$. Thus $R(T_G)\le m+\tau(G)$. Only $0$,
$1$ and $-1$ are needed as coefficients.

For the lower bound work over the algebraic closure and put
$\underline{\operatorname{cR}}(T_G)=m+k$. Here $k\ge0$ since
the columns have independent private entries. More explicitly,
choose $u\in A^*$ with $u_a+u_b\ne0$ on every edge, where
$u_v=u(e_v)$. This is possible by avoidance of finitely many
hyperplanes, and $T_G(u)$ has column rank $m$. In characteristic
different from two one can take all $u_v=1$.

In the notation of \eqref{pen:norm} there are no extra columns and,
writing $y_v=y(e_v)$, one has
\[
 M_{ii}(y)=\frac{y_a+y_b}{u_a+u_b},\qquad
 w_i(y)=y_b-u_b\frac{y_a+y_b}{u_a+u_b}.
\]
All off-diagonal entries of $M(y)$ vanish. The $i$th entry of the
alternating row in \eqref{pen:alt} is
\begin{equation}\label{pen:edgeform}
 w_i(y)M_{ii}(t)-w_i(t)M_{ii}(y)
      =\frac{y_b t_a-y_a t_b}{u_a+u_b}.
\end{equation}
The terms involving $u_b$ cancel before any expansion is needed.
For the all-ones choice this is $(y_b t_a-y_a t_b)/2$.

By Theorem~\ref{pen:kernel} there is a subspace $L\subseteq A^*$
of dimension at least $n-k$ on which every numerator in
\eqref{pen:edgeform} vanishes for all pairs $y,t$. In other words
the coordinate functionals at adjacent vertices, restricted to $L$,
are linearly dependent. This includes the case where one or both
restrictions are zero. The coordinate restrictions span $L^*$,
since every linear functional on $L$ extends to one on $A^*$.
Select a basis from them. Its vertices form an independent set, so
\[
 n-k\le\dim L\le\alpha(G)=n-\tau(G).
\]
Consequently $k\ge\tau(G)$. Equation \eqref{pen:order} proves all
four equalities. Any decomposition over the original field remains
a decomposition after extension of scalars. The upper bound over
that field therefore proves the ordinary rank assertion. Finally,
a Euclidean limit of real decompositions belongs to their complex
Zariski closure, which gives the real assertion.
\end{proof}

Two features of the argument matter for the reductions. First, the
independent set is obtained after taking the closure, even if no
term of a sequence of decompositions has a finite limit. Second, the
proof makes no assertion that the subspace $L$ is a coordinate
subspace. For a graph consisting of a single edge the condition on
any line in $A^*$ is automatic. The selection of a coordinate basis
of the dual is the step that produces vertices.

\begin{example}[The triangle]\label{pen:triangle}
Orient the edges cyclically. The contraction matrix is
\[
 \begin{pmatrix}
 y_1+y_2&0&0\\
 0&y_2+y_3&0\\
 0&0&y_3+y_1\\
 y_2&y_3&y_1
 \end{pmatrix}.
\]
Any two independent vectors in $A^*$ have a nonzero two-rowed
minor in the matrix of their coordinates. Each such minor is, up
to sign, one of the numerators in \eqref{pen:edgeform}. Hence
$\dim L\le1$, and the lower bound is five. Designating vertices
from $\{1,2\}$ gives five terms. The three private slices in the
second mode are independent. The fourth slice cannot be their
linear combination, because its column at edge $(1,2)$ is $e_2$
and the private slice there has column $e_1+e_2$. The second
flattening therefore has rank four. The other two flattenings have
rank at most three by their dimensions. Thus the formula can
exceed the largest flattening even in the smallest cyclic example.
\end{example}

\subsection{Which changes to the graph tensor preserve the answer?}

Changing the order of the endpoints of an edge changes the
displayed binary array. It does not affect the argument. There is
a more general weighted version in which the private and shared
entries can both be changed.

\begin{proposition}\label{pen:weighted}
For each edge $(a,b)$ choose two vectors
\[
 g_i=p_i e_a+q_i e_b,\qquad h_i=r_i e_a+s_i e_b
\]
with $p_iq_i\ne0$ and $p_i s_i-q_i r_i\ne0$. Replace the column
tensor at that edge in \eqref{pen:graphdef} by
$g_i\otimes f_i+h_i\otimes z$. All conclusions of
Theorem~\ref{pen:graph} still hold.
\end{proposition}

\begin{proof}
Choose $u$ with $u(g_i)\ne0$ for all $i$ over the algebraic
closure. Each expression in \eqref{pen:edgeform} becomes
\[
 \frac{y(h_i)t(g_i)-t(h_i)y(g_i)}{u(g_i)}
  =\frac{p_i s_i-q_i r_i}{u(g_i)}(y_b t_a-y_a t_b).
\]
The same independent set bound applies. For the upper bound, if
$a$ is designated, use
\[
 g_i\otimes(f_i+(s_i/q_i)z)
      +(r_i-p_i s_i/q_i)e_a\otimes z.
\]
If $b$ is designated, interchange the two coordinates and the
corresponding coefficients. The second terms again group by vertex.
\end{proof}

The independence of $g_i,h_i$ is the condition used in the lower
bound. Nonzero coefficients at both endpoints of $g_i$ are used
only when converting the designation into an ordinary decomposition.
The next section explains the exact difference between the two
requirements.

\section{An exact formula for a diagonal block with one extra row}
\label{pen:diagonal}

We now allow arbitrary first-mode vectors in place of the endpoint
data. One common row couples the columns. This case has a complete
description in terms of two optimization problems, one involving
affine lines and the other involving projective lines. There is
also a role for columns carried entirely by the common row. They
allow one to impose a subspace that every solution must contain.

\subsection{Two minima}

Over a field $F$ take $g_i,h_i\in A$ with $g_i\ne0$ for
$1\le i\le m$. Use $B$ as in \eqref{pen:graphdef} and enlarge the
basis of $C$ by $d_1,\ldots,d_q$. For arbitrary $v_j\in A$ put
\begin{equation}\label{pen:T}
 \begin{split}
 T(g,h;v)={}&\sum_{i=1}^m
       (g_i\otimes f_i+h_i\otimes z)\otimes c_i\\
 &+\sum_{j=1}^q v_j\otimes z\otimes d_j,\qquad
 V=\operatorname{span}\{v_1,\ldots,v_q\}.
 \end{split}
\end{equation}
An empty second sum means $V=0$. A column with $g_i=0$ can
always be moved to the second sum, with its unused private row
discarded. We write $T(g,h)$ when there is no second sum.

For a subspace $W\subseteq A$ let $\pi_W:A\to A/W$ be the quotient
map. Consider the following two minimal dimensions over $F$.
\begin{align}
 d_{\rm aff}&=\min\{\dim W: V\subseteq W,\
          h_i\in W+F g_i\text{ for all }i\},\label{pen:aff}\\
 d_{\rm proj}&=\min\{\dim W: V\subseteq W,\
      \dim\pi_W(\operatorname{span}\{g_i,h_i\})\le1
                                  \text{ for all }i\}.\label{pen:proj}
\end{align}
The feasible sets are nonempty since one may take $W=A$. Both
minima depend on the ground field, which we indicate by an argument
when needed. The first condition means that $W$ meets each affine
line $h_i+Fg_i$. When $g_i,h_i$ are independent, the second
condition means that $W$ meets their two-plane in a nonzero vector.
When they are dependent the corresponding condition in each problem
is automatic.

\begin{theorem}[One extra row]\label{pen:planes}
For \eqref{pen:T} over any field $F$,
\begin{equation}\label{pen:ordinary}
 R_F(T)=m+d_{\rm aff}(F).
\end{equation}
Over the algebraic closure $\overline F$,
\begin{equation}\label{pen:border}
 \underline{\operatorname{cR}}(T)
      =\underline R(T)=m+d_{\rm proj}(\overline F).
\end{equation}
For tensors with real entries the real Euclidean border rank is
$m+d_{\rm proj}(\mathbb R)$. In particular if $V=0$ and every
$P_i=\operatorname{span}\{g_i,h_i\}$ has dimension two, the excess
of geometric border rank over $m$ is exactly the minimum dimension
of a subspace meeting every $P_i$ nontrivially over $\overline F$.
\end{theorem}

\begin{proof}
\emph{Ordinary rank.}
The calculation is the rank-one matrix minimization construction
of Derksen \cite[Theorem~2]{pen:derksen}. We give it explicitly to
track the affine restriction. For scalars $\lambda_i$, subtract the
$m$ terms
\[
 \sum_i g_i\otimes(f_i-\lambda_i z)\otimes c_i.
\]
What remains has only the $z$ row and corresponds to the matrix
with columns
\begin{equation}\label{pen:column}
 h_1+\lambda_1 g_1,\ldots,h_m+\lambda_m g_m,\ v_1,\ldots,v_q.
\end{equation}
The minimum rank of this matrix is exactly $d_{\rm aff}$.
Indeed, its column span is feasible in \eqref{pen:aff}, and for
each feasible $W$ one can choose each $\lambda_i$ so that all
columns belong to $W$. A rank factorization of the remaining
matrix proves the upper bound over $F$.

Conversely, let $T$ have a decomposition into $s$ simple tensors
with second factors $b_1,\ldots,b_s$. Their projections to $B/Fz$
span that quotient. Otherwise a nonzero linear functional on
$B/Fz$ annihilating them would give a nontrivial linear relation
among the private slices $g_i\otimes c_i$, which are independent
because the $c_i$ are independent and $g_i\ne0$. Select $m$ of the
$b_j$ forming a basis modulo $Fz$. There is a functional on $B$
that kills the selected factors and takes value one at $z$. Write
its values on $f_i$ as $\lambda_i$. Contracting $T$ against it
gives \eqref{pen:column} and kills $m$ terms in the decomposition.
The matrix rank is at most $s-m$, proving the reverse bound.

\smallskip\noindent\emph{Border lower bound.}
Work over $\overline F$ and choose $u$ nonzero on every $g_i$.
In \eqref{pen:norm} one has $N(y)=0$ for all $y$ and
\[
 M_{ii}(y)=\frac{y(g_i)}{u(g_i)},\qquad
 w_i(y)=y(h_i)-u(h_i)\frac{y(g_i)}{u(g_i)},\qquad
 v(y)_j=y(v_j).
\]
The off-diagonal entries of $M(y)$ vanish. Set
$k=\underline{\operatorname{cR}}(T)-m$, which is nonnegative by
the invertible block at $u$. Theorem~\ref{pen:kernel} supplies
$L$ of codimension at most $k$ on which all $y(v_j)$ vanish and
\begin{equation}\label{pen:wedge}
  \frac{y(h_i)t(g_i)-t(h_i)y(g_i)}{u(g_i)}=0
  \qquad (y,t\in L,\ 1\le i\le m).
\end{equation}
Let $W=L^\perp\subseteq A$, with perpendicular denoting the
annihilator under the natural pairing. Then $V\subseteq W$.
Restriction identifies $A/W$ with $L^*$, and the numerator in
\eqref{pen:wedge} is the alternating two-form given by the two
restrictions. These vanish as alternating products precisely when
the two restrictions are dependent. Thus $W$ is feasible in
\eqref{pen:proj}. This proves $k\ge d_{\rm proj}$. For real
Euclidean border rank the very same proof uses
Remark~\ref{pen:real} in place of Theorem~\ref{pen:kernel}.

\smallskip\noindent\emph{A degeneration with a single parameter.}
Take an optimal $W$ in \eqref{pen:proj} over the field in question.
Partition the indices into
\[
 I=\{i:h_i\in W+Fg_i\},\qquad J=\{1,\ldots,m\}\setminus I,
\]
where here $F$ denotes the working field. For $i\in I$ use the
ordinary construction with $h_i+\lambda_i g_i\in W$. For $i\in J$
one necessarily has $g_i\in W$. Indeed, if $\pi_W(g_i)\ne0$, the
dimension condition implies $\pi_W(h_i)\in F\pi_W(g_i)$. For
these exceptional indices use a nonzero parameter $x$ and the
identity
\begin{equation}\label{pen:pole}
 \begin{split}
 &(g_i+xh_i)\otimes(f_i+x^{-1}z)-x^{-1}g_i\otimes z\\
 &\hspace{18mm}=g_i\otimes f_i+h_i\otimes z+xh_i\otimes f_i.
 \end{split}
\end{equation}
The correction $-x^{-1}g_i$ belongs to $W$. Collect all the
corrections in the common row, including the $v_j$. Their matrix
has column space in $W$, so its rank is at most $\dim W$ even if
many columns use \eqref{pen:pole}. We have therefore proved
\begin{equation}\label{pen:linear}
 R\left(T+x\sum_{i\in J} h_i\otimes f_i\otimes c_i\right)
              \le m+\dim W\qquad(x\ne0).
\end{equation}
This is a polynomial line in tensor space. Over an algebraically
closed field its value at zero is in the Zariski closure of its
nonzero parameter values. Over the reals one can take $x\to0$
in the ordinary topology. Together with the lower bounds and
\eqref{pen:order} this proves all assertions.
\end{proof}

\subsection{Quotients, equality, and a sharp extremum}

The extra columns give a useful quotient rule. Write
$\bar g_i,\bar h_i$ for the images in $A/V$. Ignore indices for
which these images are dependent and call the remaining planes
$\bar P_i$. Then
\begin{equation}\label{pen:quotient}
 d_{\rm proj}=\dim V+\min\{\dim U:U\subseteq A/V,\
                 U\cap\bar P_i\ne0\text{ for every remaining }i\}.
\end{equation}
Indeed $W\mapsto W/V$ is a bijection between subspaces containing
$V$ and subspaces of $A/V$. Corresponding subspaces have dimensions
differing by $\dim V$. The quotient of $A/V$ by $W/V$ identifies
with $A/W$. The corresponding formula for $d_{\rm aff}$ requires
meeting each $\bar h_i+F\bar g_i$. If $\bar g_i=0$, this last
requirement forces $\bar h_i\in U$. Such an index imposed no
condition in \eqref{pen:quotient}. Thus the two optimizations can
differ even when every projected pair is dependent.

\begin{corollary}\label{pen:equality}
Over an algebraically closed field, $R(T)=\underline R(T)$ in
\eqref{pen:T} if and only if some optimal $W$ in
\eqref{pen:proj} satisfies
\[
             g_i\in W\ \Longrightarrow\ h_i\in W
                         \quad\text{for every }i.
\]
If this holds, all four ranks coincide.
\end{corollary}

\begin{proof}
The implication in the statement is necessary for every affine
solution. An optimal affine solution is projectively optimal when
the two ranks agree. Conversely, for any projective solution the
indices with $g_i\notin W$ already obey $h_i\in W+Fg_i$. The
extra implication makes it an affine solution. Apply
Theorem~\ref{pen:planes} and \eqref{pen:order}.
\end{proof}

\begin{proposition}\label{pen:generic}
Over an infinite field, fix two-planes $P_i$ and a subspace $V$,
and suppose an optimal solution $W$ of the projective problem is
defined over this field. For a nonempty Zariski open set of choices
of ordered bases $(g_i,h_i)$ of the $P_i$, one has
$d_{\rm aff}=d_{\rm proj}$ over that field.
\end{proposition}

\begin{proof}
When $P_i\subseteq W$ there is no restriction on its basis. At each
other index the intersection with $W$ is a line. Require $g_i$ to
lie off that line. These are independent nonempty open conditions
in the product of the basis spaces. On their product $W$ satisfies
the implication in Corollary~\ref{pen:equality}, whose elementary
criterion for equality of the minima works over any field.
\end{proof}

In particular the geometric border rank depends only on the planes
and $V$ when the original pairs are independent. Ordinary rank can
be sensitive even to the choice of which vector in a fixed ordered
basis is taken first. The largest possible discrepancy at a given
border rank has a simple bound.

\begin{proposition}\label{pen:extremum}
Suppose the geometric border rank in \eqref{pen:T} is $s\ge2$. Then
$R_F(T)\le2s-1$. If $V=0$ or some $g_i\notin V$,
then $R_F(T)\le2s-2$. These bounds hold even when the optimal
projective solution is defined only over the algebraic closure.
\end{proposition}

\begin{proof}
Using $\lambda_i=0$ in \eqref{pen:column} gives
$R_F(T)\le2m+\dim V$. Write $d=d_{\rm proj}(\overline F)$, so
$s=m+d$. If $d\ge2$, then $\dim V\le d\le2d-2$ and the claim
follows. If $d=0$, all $h_i$ are multiples of $g_i$ over the
algebraic closure and hence over $F$. The tensor has ordinary
rank $m=s$. If $d=1$ and $V=0$ the first estimate suffices.

In the remaining case $d=\dim V=1$, the estimate just given
gives $2s-1$. If some $g_i\notin V$, its image in $A/V$ is
nonzero. Since $W=V$ solves the projective problem, the image of
$h_i$ is a multiple of this image, also over $F$ by linear algebra.
Choose $\lambda_i$ to put the column in $V$, saving one dimension
in the estimate from \eqref{pen:column}.
\end{proof}

\section{Exact cactus rank when the private vectors are parallel}
\label{pen:parallel}

Taking the closure in the definition of border cactus rank can
change the answer substantially even in \eqref{pen:T}. The reason
is visible in a matrix contraction in the \emph{third} direction.
The general distinction between a limit of scheme spans and a
scheme spanning a given tensor also occurs in work on concise
tensors of minimal border rank \cite{pen:wild}. We give the
calculation including the excess over minimal rank. In the examples
below the schemes witnessing cactus rank can even be chosen as
unions of points and at most one double point.

\subsection{A necessary condition on a scheme span}

For $T\in A\otimes B\otimes C$ let $r_A$ and $r_B$ denote its
flattening ranks in the first two directions. Set
\[
 \rho_C=\max_{\gamma\in C^*}\operatorname{rank}T(\,\cdot\,,\,\cdot\,,\gamma).
\]
The following argument uses the possibility of choosing a linear
form nonzero on the entire support of \emph{one} scheme.

\begin{lemma}[Contraction bound]\label{pen:contraction}
Over an algebraically closed field,
\[
             \operatorname{cR}(T)\ge r_A+r_B-\rho_C .
\]
\end{lemma}

\begin{proof}
For $T\ne0$ let a scheme of length $s$ span $[T]$. In
Lemma~\ref{pen:algebra} choose $\gamma_0$ nonvanishing on all
third coordinates of the support and use this very form to
trivialize the third factor, so $c(\gamma_0)=1$. Let
$\Phi:D\to D^*$ send $d$ to the functional $e\mapsto\ell(de)$.
The first flattening factors through $\Phi a$, since
\[
 T(y,\beta,\gamma)=(\Phi a(y))(b(\beta)c(\gamma)).
\]
Consequently $\operatorname{rank}(\Phi a)\ge r_A$. The map $b$
itself has rank at least $r_B$. The contraction with $\gamma_0$,
viewed as a map $A^*\to B$, is $b^*\Phi a$. Its rank is at least
\[
 \operatorname{rank}(\Phi a)-\dim\ker(b^*)
   =\operatorname{rank}(\Phi a)+\operatorname{rank}(b)-s
   \ge r_A+r_B-s.
\]
This gives the claim, including when $\Phi$ has a kernel. The
zero tensor satisfies the inequality directly.
\end{proof}

The difference of ranks on the right need not be lower
semicontinuous. In particular this argument cannot be passed to the
border simply by taking a limit. The next family measures how much
can be lost in such a passage.

\subsection{All four ranks}

Assume in \eqref{pen:T} that every $g_i$ is proportional to one
nonzero vector $g$. By rescaling each $f_i$ we may take $g_i=g$.
Define
\[
 b_0=\dim V,\qquad
 t=\dim\operatorname{span}\{h_i+(V+Fg):1\le i\le m\}
                    \quad\text{in } A/(V+Fg).
\]
The vectors $h_i$ can contribute dimensions already present in
$V$, a direction proportional to $g$, and $t$ further dimensions.
Only the last of these contributes to ordinary rank beyond $m+b_0$.

\begin{theorem}\label{pen:parallelrank}
Over an algebraically closed field the tensor just described has
\[
 \begin{aligned}
 R(T)&=m+b_0+t,\\
 \underline R(T)=\underline{\operatorname{cR}}(T)
     &=m+b_0+\begin{cases}
        1 & \text{if }t>0\text{ and }g\notin V,\\
        0 & \text{otherwise},
       \end{cases}\\
 \operatorname{cR}(T)&=m+b_0+t-\begin{cases}
        1 & \text{if }t>0\text{ and }g\in V,\\
        0 & \text{otherwise}.
       \end{cases}
 \end{aligned}
\]
The ordinary formula holds over any field.
\end{theorem}

\begin{proof}
The images of the columns in \eqref{pen:column} in the quotient
by $V+Fg$ span a $t$-space, and their span upstairs contains $V$.
Choose a complementary space to $V+Fg$ in $A$. If $g\notin V$,
adjust each $h_i$ by a multiple of $g$ so that its component in
$Fg$ in the resulting decomposition is zero. If $g\in V$ no
adjustment is needed. In either case the span of
\eqref{pen:column} has dimension $b_0+t$. This proves the
ordinary formula.

For the projective problem in the quotient $A/V$ there are no
two-planes to meet when $g\in V$ or $t=0$. Otherwise there is
at least one two-plane, and all such planes contain the line
through the image of $g$. This gives the two border formulas by
Theorem~\ref{pen:planes}. In particular when $t=0$ all four values
coincide. Assume henceforth that $t>0$.

The first flattening has rank
\[
 r_A=\dim(V+Fg)+t,
\]
as its image in $A$ in the transpose convention is spanned by the
coefficient vectors $g,h_i,v_j$. The second flattening has rank
$m+1$ since the private slices are independent and the common
slice has a column outside $Fg$. Every contraction in the third
direction has the form
\[
 g\otimes\left(\sum_i x_i f_i\right)
 +\left(\sum_i x_i h_i+\sum_j y_j v_j\right)\otimes z.
\]
Thus $\rho_C\le2$, with equality obtained already at a column
with $h_i\notin V+Fg$. Lemma~\ref{pen:contraction} gives
\[
 \operatorname{cR}(T)\ge m-1+\dim(V+Fg)+t .
\]
When $g\notin V$ this equals ordinary rank.

Suppose now that $g\in V$. We give the scheme saving one term.
View the map on the first $m$ column coordinates as the map with
columns $h_i$ reduced modulo $V$. Its rank is $t$. An invertible
column operation on these coordinates makes its first $t$ columns
independent modulo $V$ and its other columns zero modulo $V$.
The same operation carries the private entries to an invertible
linear combination of the $f_i$, which we use as the new private
basis. Independently perform invertible column operations on the
last $q$ coordinates so that the nonzero $v_j$ are a basis of
$V$ starting with $g$. Adding multiples of these last columns to
the first $m$ columns affects only the common row. We may therefore
eliminate the components of the $h_i$ in $V$ with respect to a
chosen complement. After these operations the tensor has the form
\[
 \sum_{i=1}^m g\otimes f_i\otimes c_i
 +\sum_{i=1}^t h_i\otimes z\otimes c_i
 +g\otimes z\otimes d_1
 +\sum_{j=2}^{b_0}v_j\otimes z\otimes d_j.
\]
We have reused the letters for the new coordinates. Invertible
changes preserve scheme spans and lengths because they induce
automorphisms of the ambient Segre variety.

The three terms with indices $i=1$ and $j=1$ are the coefficient of
$x$ in
\[
 (g+x h_1)\otimes(z+x f_1)\otimes(c_1+x d_1).
\]
This coefficient is in the affine cone over the linear span of
the length-two subscheme obtained by taking $x^2=0$. Indeed a
linear equation vanishing on this subscheme annihilates both
coefficients modulo $x^2$. The map from
$\operatorname{Spec}(F[x]/(x^2))$ is a closed immersion into a
product of affine charts because one coordinate ratio in the
second factor pulls back to $x$. Its image is also closed in the
projective product since the support is a closed point and the
description near that point defines the entire scheme. Adjoin
the points for the other $m-1+t-1+b_0-1$ simple terms. Their
union with the double point has length at most $m+t+b_0-1$
and spans $[T]$. This attains the lower bound.
\end{proof}

\begin{corollary}[Sharp examples]\label{pen:strict}
Let $g,h_1,\ldots,h_m$ be independent basis vectors and define
\[
 U_m=\sum_{i=1}^m(g\otimes f_i+h_i\otimes z)\otimes c_i,\qquad
 U_m^+=U_m+g\otimes z\otimes d_1.
\]
With the natural inclusions of third factors the ranks are
\[
\begin{array}{c|cccc}
 &\underline{\operatorname{cR}}&\underline R&\operatorname{cR}&R\\ \hline
 U_m&m+1&m+1&2m&2m\\
 U_m^+&m+1&m+1&2m&2m+1
\end{array}
\]
for every $m\ge1$ over an algebraically closed field.
\end{corollary}

\begin{proof}
In both cases $t=m$. For $U_m$ we have $V=0$. For $U_m^+$ we
have $V=Fg$. Apply Theorem~\ref{pen:parallelrank}.
\end{proof}

Both tensors are binary, and their ordinary ranks attain the two
upper bounds in Proposition~\ref{pen:extremum}. For $m\ge2$ the
second tensor has three distinct values among the four ranks.
Its flattening ranks all equal $m+1$. The first two were computed
in the proof, and the last follows because the first $m$ columns
have private entries while the additional column is nonzero with
all private entries zero. A punctured line of tensors of rank at most $m+1$
approaching this tensor is given explicitly by
\eqref{pen:linear}, taking $W=Fg$ and $J=\{1,\ldots,m\}$. For
every nonzero parameter the private vectors in that family are
$g+xh_i$. They are independent, so the private rows of a contraction with all
$c_i$-coordinates one are independent. Its common row can be made
independent of them by varying the $d_1$-coordinate, since $g$ is
outside their span. This is the loss of
information that prevents Lemma~\ref{pen:contraction} from giving
a border bound here.

\section{How large can the excess be for arbitrary two-planes?}
\label{pen:genericsec}

For this section take $V=0$, let $n=\dim A\ge2$, and require
$g_i,h_i$ to be independent in each column. We have reduced the
border problem to a question about a family of $m$ projective lines
in $\mathbb P^{n-1}$. The elementary bound obtained by choosing one
point per line is $d_{\rm proj}\le m$. A hyperplane also meets every
line, giving $d_{\rm proj}\le n-1$. There is a sharp simultaneous
improvement, and the same number governs the ordinary rank of a
general member of this family of tensors.

\subsection{An incidence calculation}

For $1\le d\le n-1$, meeting a fixed two-plane is a special
Schubert condition on $\operatorname{Gr}(d,A)$ \cite{pen:buch}. We give an
argument for the required intersection statement. A dimension
count alone only proves one direction. For the converse we
construct a point at which all incidence conditions can be
satisfied independently to first order, and verify dominance by
local coordinates.

\begin{theorem}\label{pen:genericrank}
Let $F$ be algebraically closed and $m\ge1$. Set
\[
 d_*=\min\{d\in\{1,\ldots,n-1\}:
                  m(n-d-1)\le d(n-d)\}.
\]
Every collection of $m$ two-planes in $A$ admits a $d_*$-dimensional
subspace meeting all of them nontrivially. For a Zariski general
ordered collection, no smaller dimension suffices. Consequently
the maximum and the generic geometric border rank of $T(g,h)$
with independent pairs are both $m+d_*$. For a Zariski general
choice of the ordered vector pairs all four ranks equal $m+d_*$.
\end{theorem}

\begin{proof}
Fix $d$ and put $p=n-d$. Let $\mathcal P=\operatorname{Gr}(2,A)^m$.
Consider tuples $(W,(\ell_i,P_i)_i)$ with $W$ a $d$-plane,
$\ell_i$ a line in $W$ and $P_i$ a two-plane in $A$ containing
$\ell_i$. All dimensions refer to vector spaces. The incidence
variety is projective, being given by containment conditions in
a product of Grassmannians. It is irreducible of dimension
\[
                 dp+m\big((d-1)+(n-2)\big).
\]
Indeed after choosing $W$ one chooses each $\ell_i$ as a point of $\mathbb P(W)$
and then a point of $\mathbb P(A/\ell_i)$. The latter
corresponds to the image of $P_i$ in $A/\ell_i$, or
equivalently a one-dimensional vector subspace of $A/\ell_i$.
These choices are locally products on the ordinary basis charts.
The dimensions of the Grassmannians themselves follow from writing
a plane as a graph over a fixed coordinate plane. Their
irreducibility also follows from the surjective parametrization
by full-column-rank matrices.

The projection to $\mathcal P$ is closed by projectivity. The
target has dimension $2m(n-2)$, so the source dimension minus the
target dimension is $dp-m(p-1)$. If this is negative the image
is a proper closed subset. For instance the dimension inequality
for the image follows by the inclusion of function fields after
replacing the target by the closure of the image.

Now suppose $m(p-1)\le dp$. Decompose $A=W_0\oplus U$ with
$\dim W_0=d$ and $\dim U=p$. Choose $u_i\in W_0$ such that every
subset of at most $d$ of them is independent. One may use the
columns $(1,\xi_i,\ldots,\xi_i^{d-1})^{\mathsf T}$ with distinct
$\xi_i\in F$ by the Vandermonde determinant. Take a basis
$e_1,\ldots,e_p$ of $U$ and assign labels $j_i\in\{1,\ldots,p\}$
so that for each $a$ at most $d$ of the labels differ from $a$.
For $m\le d$ any choice works. For $m>d$ assign every label at
least $m-d$ times, which is possible because
$p(m-d)\le m$. Distribute leftover labels arbitrarily. Use
\[
 W=W_0,\qquad \ell_i=F u_i,\qquad
             P_i^0=\operatorname{span}\{u_i,e_{j_i}\}.
\]

We show that the projection to $\mathcal P$ is dominant near
this point. For each $i$ choose a complement of $P_i^0$ in $A$.
In the corresponding chart a moving two-plane has basis
$g_i=u_i+\Delta_i$ and $h_i=e_{j_i}+\Delta'_i$, where the two
increments lie in the complement. Write $W$ as the graph of
$X:W_0\to U$. A candidate intersection line close to $\ell_i$
has generator $g_i+\lambda_i h_i$. The exact equations are
\begin{equation}\label{pen:local}
 \operatorname{pr}_U(g_i+\lambda_i h_i)
    -X\operatorname{pr}_{W_0}(g_i+\lambda_i h_i)=0
               \qquad(1\le i\le m).
\end{equation}
At zero increments, $X=0$ and $\lambda=0$, the linearization
in the unknowns $X,\lambda$ is
\[
        (X,\lambda)\longmapsto
                    \big(\lambda_i e_{j_i}-X u_i\big)_i.
\]
It surjects onto $U^m$. To prescribe the $a$th coordinate at
indices where $j_i\ne a$, choose the $a$th row of $X$ by
interpolation on the corresponding at most $d$ independent
vectors $u_i$. All prescribed coordinates with $a=j_i$ can then
be reached by choosing $\lambda_i$.

For completeness, this linearization gives dominance even in
positive characteristic. Choose $mp$ unknown coordinates whose
linearization is invertible and set all other unknowns to zero.
Treat the increments as independent formal variables. Starting
with zero constant terms, solve \eqref{pen:local} degree by degree
for the selected unknowns in the formal power series ring. At
degree $r\ge1$ the still unknown homogeneous parts of degree $r$
enter through the same invertible constant matrix, because every
other occurrence is multiplied by a term of positive degree.
The resulting formal series solve all the equations. In the
fraction field of that power series ring the increments give the
generic point of the target chart, since its polynomial coordinate
ring injects there. The series supply a point over that generic
point. Thus the closed image contains the full chart and hence the
whole irreducible target. This proves existence for every ordered
tuple of planes. The finitely many proper closed images for
$d<d_*$ prove generic optimality.

It remains to address the order of the two vectors in a pair.
Take the incidence variety at $d_*$ and over it adjoin ordered
bases of the $P_i$. This gives an irreducible variety by local
triviality with fibers products of general linear groups. Its
projection to the space of independent ordered vector pairs is
surjective, by the result already proved. The condition that
$g_i\notin W$ for every $i$ gives a nonempty open subset of this
incidence variety with bases. For nonemptiness choose arbitrary
$W$, choose each $h_i$ nonzero in $W$ and choose each $g_i$
outside $W$. The image of the open subset is dense and
constructible by Chevalley's theorem \cite{pen:chevalley}, so it
contains a dense open set. There $W$ is feasible for the affine
problem as well. Intersecting with the inverse image of the open
set giving generic optimality proves the final assertion by
Theorem~\ref{pen:planes}.
\end{proof}

\begin{example}
For $n=6$ and $m=4$, the test for $d=2$ reads $12\le8$ and fails.
For $d=3$ it reads $8\le9$ and succeeds. Thus every four
two-planes in six-dimensional space over an algebraically closed
field can be met by a three-dimensional space. A general tuple
requires dimension three. At the same dimensions, if the planes
have a common line the border rank drops from seven to five.
\end{example}

\subsection{Extension of the ground field}

Four projective lines in three-dimensional projective space
already show why the field in the preceding theorem matters. We
spell out a family that computes both rank minima over the
original field and explains how a quadratic extension can change
them. Take $A=F^2\oplus F^2$ and a linear map $D:F^2\to F^2$.
Use the four two-planes
\begin{equation}\label{pen:quad}
 F^2\oplus0,\qquad 0\oplus F^2,\qquad
 \{(x,x):x\in F^2\},\qquad \{(x,Dx):x\in F^2\}.
\end{equation}
In each take $g_i,h_i$ to be the images of the first and second
standard basis vectors, respectively, under the displayed
parametrization.

\begin{proposition}\label{pen:field}
Suppose $D e_1$ is not proportional to $e_1$. The ordinary rank
of the four-column tensor equals six if $D$ has an eigenline over
$F$ and seven otherwise. Its geometric border rank is six.
Over $\mathbb R$ its Euclidean border rank equals its real
ordinary rank.
\end{proposition}

\begin{proof}
The first two planes in \eqref{pen:quad} force every solution of
dimension two to have the form
$(L\oplus0)+(0\oplus L')$ for lines $L,L'\subseteq F^2$.
The third plane forces $L=L'$. The fourth then requires
$D L\subseteq L$. Conversely such a line gives a solution of
dimension two, which must be optimal since the first two planes
have zero intersection. The assumption on $D e_1$ ensures that
every eigenline has a vector with second coordinate one. Applying
each parametrization to this vector gives an affine solution of
dimension two.

If there is no eigenline, dimension two is impossible. The choice
of all four $h_i$ spans a space of dimension at most three because
the third is the sum of the first two. Thus dimension three
suffices even in the affine problem. An eigenline exists after
extension to the algebraic closure. All assertions now follow
from Theorem~\ref{pen:planes}.
\end{proof}

Taking $D e_1=e_2$ and $D e_2=-e_1$ gives a tensor with entries
in $\{0,1,-1\}$ of real Euclidean border rank seven and complex
rank six. More generally $D e_1=e_2$, $D e_2=b e_1+a e_2$
tests the existence of a root of $X^2-aX-b$ in the ground field.
No separability assumption is needed. Over the complex numbers
this is the equality case $m(n-d-1)=d(n-d)$ at $n=m=4$, $d=2$.
In contrast, the coordinate planes coming from graphs always
have optimal solutions defined over the prime field by the cover
construction.

\section{Recognizing the one-row form without a diagonal basis}
\label{pen:recognize}

The diagonal presentation in \eqref{pen:T} is convenient for a
reduction because the private rows and the columns are specified.
For a tensor in other coordinates the distinguished object may
be only the direction of the common row. We give a criterion using
this direction and one full-row-rank contraction in the quotient.
The criterion also gives a version of the two minima that does
not require a choice of eigenvectors inside repeated eigenspaces.

\subsection{A test in the quotient}

Fix a nonzero $z\in B$, write $\bar B=B/Fz$ and let
$m=\dim\bar B$, $\dim C=m+q$ with $q\ge0$. Work over an
algebraically closed field. Write
\[
 E=C^*,\qquad
 F_y:E\longrightarrow \bar B,\qquad
 F_y=\pi_{Fz}\circ T(y).
\]
Suppose there exists $u\in A^*$ such that $F_u$ is onto.
Choose any section $\sigma:\bar B\to E$ of $F_u$, so
$F_u\sigma=I_{\bar B}$. Write $K_0=\ker F_u$.

\begin{proposition}\label{pen:normal}
There exist bases of $B,C$, with last row direction $Fz$, in
which $T$ has form \eqref{pen:T} with every $g_i\ne0$ if and only
if both of the following conditions hold.
\begin{enumerate}
\item $K_0\subseteq\ker F_y$ for every $y\in A^*$.
\item The endomorphisms $F_y\sigma$ of $\bar B$ for a basis of
$A^*$ are diagonalizable and pairwise commute.
\end{enumerate}
When the first condition holds the endomorphisms are independent
of the choice of $\sigma$.
\end{proposition}

\begin{proof}
In any such presentation $F_y$ is a diagonal matrix with diagonal
$y(g_i)$ followed by $q$ zero columns. Since $F_u$ is onto, each
$u(g_i)$ is nonzero. Its kernel is exactly the last $q$ coordinate
directions of $E$. For any section, $F_y\sigma$ is the diagonal
matrix with entries $y(g_i)/u(g_i)$. This proves necessity.

Conversely the first condition implies
\[
                    F_y=(F_y\sigma) F_u
\]
since $E$ is the direct sum of $K_0$ and the image of $\sigma$.
It also implies independence of the section, as two sections
differ by a map into $K_0$. Commuting diagonalizable operators
admit a common eigenbasis. Indeed the eigenspaces of one are
invariant under all the others, whose restrictions remain
diagonalizable since their minimal polynomials still divide a
product of distinct linear factors. Successively refining the
eigenspace decompositions proves the assertion. In this basis
the diagonal entries of $F_y\sigma$ are linear in $y$ and hence
are $y(g_i)$ for some $g_i\in A$. All $u(g_i)=1$.
Take the basis of $E$ consisting of the images under $\sigma$ of
this eigenbasis followed by any basis of $K_0$. Take the dual
basis of $C$. Finally lift the eigenbasis to $B$ and append $z$.
The quotient entries now have the required form. All coefficients
in the last row are arbitrary linear forms in $y$, giving exactly
the vectors $h_i$ and $v_j$ of \eqref{pen:T}.
\end{proof}

One must retain the kernel test when $q>0$. For example, let
$m=q=1$ and let $F_y=[\,y_1\ \ y_2\,]$ on $F^2$, with
$u=(1,0)$. All endomorphisms on the quotient row space are
scalars, yet the intersection of the kernels is zero. In the
one-row form there would be at least one common kernel vector.
One must also retain diagonalizability. For $m=2,q=0$ the
commuting family
\[
 F_y=
 \begin{pmatrix} y_1& y_2\\0&y_1\end{pmatrix},
                 \qquad u=(1,0)
\]
has $F_u=I$ and contains a nonzero nilpotent. It fails the
criterion for this fixed row direction.

\subsection{A formulation by joint eigenspaces}

Assume both conditions of Proposition~\ref{pen:normal}. Let
$\bar B=\bigoplus_{\chi}\bar B_\chi$ be the decomposition into
maximal joint eigenspaces, where
$(F_y\sigma)|_{\bar B_\chi}=y(g_\chi)I$ and the vectors $g_\chi$
are distinct and satisfy $u(g_\chi)=1$. Choose a linear functional
$\eta\in B^*$ with $\eta(z)=1$, and define $H:E\to A$ by
\[
              y(Hx)=\eta(T(y)x)\qquad(x\in E,\ y\in A^*).
\]
Set $V=H(K_0)$ and $H_\chi=H(\sigma(\bar B_\chi))$.
These are subspaces of $A$. The first is independent of $\eta$,
because $T(y)x\in Fz$ for $x\in K_0$. Although $H_\chi$ itself
may depend on the choices, the space
\[
                  V+Fg_\chi+H_\chi
\]
is independent of $\eta$ and $\sigma$. A change of $\sigma$
adds values in $V$. A change of $\eta$ is given by a linear
functional $\delta$ on $\bar B$ acting through the quotient.
On $\sigma(\bar x)$ with $\bar x\in\bar B_\chi$ the resulting
linear form in $y$ changes by $\delta(\bar x)y(g_\chi)$.

\begin{corollary}\label{pen:groups}
The ordinary rank excess over $m$ is the minimum dimension of
a space $W$ containing $V$ such that
\begin{equation}\label{pen:allfinite}
              H_\chi\subseteq W+Fg_\chi
              \qquad\text{for all }\chi.
\end{equation}
For both border ranks replace this requirement by
\begin{equation}\label{pen:someinfinite}
       g_\chi\in W\quad\text{or}\quad H_\chi\subseteq W+Fg_\chi
                   \qquad\text{for each }\chi.
\end{equation}
\end{corollary}

\begin{proof}
Lift the eigenbasis to $\ker\eta$ in
Proposition~\ref{pen:normal}. The common-row coefficients in
columns corresponding to a basis of $\bar B_\chi$ span precisely
$H_\chi$. The tail coefficients span $V$. Apply
Theorem~\ref{pen:planes}. If $g_\chi\in W$ the projective
condition is automatic on every column of that eigenspace.
Otherwise it is exactly \eqref{pen:allfinite} there.
\end{proof}

This description permits an alternative computation of the
projective minimum using a finite family of ordinary matrix
minimizations. For each subset $S$ of the joint eigenvalues, put
$V_S=V+\operatorname{span}\{g_\chi:\chi\in S\}$. Minimize
$\dim W$ subject to $V_S\subseteq W$ and
\eqref{pen:allfinite} for $\chi\notin S$. Each such problem is
an instance of \eqref{pen:column}, using a basis of $V_S$ as
the prescribed columns and bases of $H_\chi$ as the adjustable
columns with direction $g_\chi$. Take the smallest of these
values over $S$. Every feasible space for a fixed $S$ satisfies
\eqref{pen:someinfinite}. Conversely, any solution of
\eqref{pen:someinfinite} occurs in the problem for
$S=\{\chi:g_\chi\in W\}$. Thus the minimum is exact. The number
of subsets can be exponential, and ordinary matrix minimization
itself can be difficult. The benefit is to separate the possible
directions of degeneration by joint eigenspace, independently
of basis and multiplicity.

\subsection{Several common rows}

The same calculation gives a necessary condition when the common
row is replaced by a block. A complication is that linear
combinations of rows must be controlled together. We record this
extension separately from the exact one-row formulas.

Let the bottom block in \eqref{pen:norm} now have $b$ rows,
indexed by a basis of a space $Z$ of dimension $b$. Keep the same
notation $M,N,w,v$, with $w(y)$ now a $b\times m$ matrix and
$v(y)$ a $b\times q$ matrix. The row normalization uses $I_b$
in place of the bottom-right entry $1$. Put
$Y=Z^*\otimes A^*$. For
$\xi=\sum_i\lambda_i\otimes y_i\in Y$ write
\[
 w[\xi]=\sum_i\lambda_i w(y_i),\qquad
 v[\xi]=\sum_i\lambda_i v(y_i),
\]
where the $\lambda_i$ are rows. For each $t\in A^*$ define the
linear map from $Y$ to rows of length $m$ by
\[
       D_t[\xi]=w[\xi]M(t)-\sum_i\lambda_i w(t)M(y_i).
\]
These expressions depend only on $\xi$, by bilinearity in each
$\lambda_i,y_i$ pair. They have no dependence on a particular
expression for $\xi$.

\begin{proposition}\label{pen:multi}
Suppose $\underline{\operatorname{cR}}(T)\le m+k$ and $B(u)$ is
invertible. There exist subspaces $U\subseteq Y$, $L\subseteq A^*$
such that
\[
 \operatorname{codim} U\le k,\qquad
 \operatorname{codim} L\le bk,\qquad Z^*\otimes L\subseteq U,
\]
and
\begin{align*}
 v[\xi]&=w[\xi]N(u) &&(\xi\in U),\\
 D_t[\xi]&=0 &&(\xi\in U,\ t\in L).
\end{align*}
Consequently there is an $L$ of codimension at most $bk$ for
which the single linear map
\[
       Y\longrightarrow F^{1\times q}
                         \oplus\operatorname{Hom}(L,F^{1\times m}),
       \qquad
       \xi\longmapsto
       \big(v[\xi]-w[\xi]N(u),\ t\mapsto D_t[\xi]\big)
\]
has rank at most $k$.
\end{proposition}

\begin{proof}
Start with \eqref{pen:factor} and repeat the block factorization
in Theorem~\ref{pen:kernel}, with $p$ now consisting of $b$ rows.
For this proof write $D(y)$ for the multiplication matrices as in
\eqref{pen:factor}, distinct from the alternating maps $D_t$.
Take the kernel of the map
\[
       \xi\longmapsto \sum_i\lambda_i pD(y_i)K.
\]
Its codimension is at most $k$ since its image lies in the row
space of $K$. Choose any subspace $U$ of this kernel of dimension
$\max\{0,bn-k\}$. For a fixed basis of $Z^*$ require that the
tensor product of each basis vector with $t$ belong to $U$.
These are at most $bk$ linear conditions on $t\in A^*$. Choose
$L$ of dimension $\max\{0,n-bk\}$ in their common kernel. Then
$Z^*\otimes L\subseteq U$. For $\xi\in U$, the analogue of
\eqref{pen:left} is
\[
            \sum_i\lambda_i pD(y_i)=w[\xi]P .
\]
Right multiplication by $Q'$ gives the condition on $v$. For
$t\in L$ the same identity applied to all $\lambda\otimes t$
gives $pD(t)=w(t)P$. Thus
\[
 \begin{aligned}
 w[\xi]M(t)&=\sum_i\lambda_i pD(y_i)D(t)Q\\
            &=\sum_i\lambda_i pD(t)D(y_i)Q
              =\sum_i\lambda_i w(t)M(y_i).
 \end{aligned}
\]
These equations are closed on the minor chart with the two
Grassmannians of the fixed dimensions just chosen. The inclusion
$Z^*\otimes L\subseteq U$ is closed as well, since it is the
vanishing of the map to $Y/U$ on $Z^*\otimes L$. Projecting out
the two projective factors and then applying the two closure
steps of Theorem~\ref{pen:kernel} proves the assertion for border
cactus rank. The final rank bound follows since the displayed map
kills $U$.
\end{proof}

For $b=1$ the two subspaces in this proof may be identified and
the obstruction gives Theorem~\ref{pen:kernel}. For larger $b$ the
last map keeps a common rank budget across all linear combinations
of rows. The distinction is present even if one looks only at its
first component. For example let $A$ have basis $g,h$ and take
one private row, $b$ common rows $z_j$, and $b$ extra columns.
Use the tensor
\[
      g\otimes f_1\otimes c_1
       +\sum_{j=1}^b h\otimes z_j\otimes d_j .
\]
At a contraction with $u(g)=1$ the matrices $w,N$ are zero.
The map $\xi\mapsto v[\xi]$ has rank $b$, as seen by taking the
dual rows and a form evaluating to one on $h$. This forces a
total of at least $1+b$ terms, attained as displayed. Keeping
only one nonzero linear combination of the bottom rows would give
a tensor of rank two for every such choice. In this example the
ordinary flattening also detects the joint cost. The proposition
shows how the joint condition interacts with the alternating
equations when $w$ is nonzero.

\section{The space of common subspaces}\label{sec:geometry}

The proof of the graph formula replaces a decomposition by a subspace
and then chooses a basis of coordinate restrictions. We now examine
the information retained by the first step. This also gives a way
to detect when two \emph{actual decompositions} cannot be deformed
into one another. The distinction between the subspace and the list
of summands matters throughout.

Fix an arbitrary field $F$. In the Grassmannian of $d$-planes in
$F^n$ define $\mathcal I_d(G)$ by the equations
\begin{equation}\label{geom:eq}
 (y_a t_b-y_b t_a)|_{L\times L}=0\qquad (\{a,b\}\in E(G)).
\end{equation}
These are the restrictions of alternating forms to the tautological
bundle. In a local basis put its vectors in the columns of an
$n\times d$ matrix $U$. The equations set to zero all two-by-two
minors using the rows of an edge. We use the scheme cut out by these
equations. It exists also for a graph with no edges. For $d=0$ the
scheme is a point.

\subsection{Coordinates, reducedness and support}

\begin{proposition}\label{geom:linear}
The scheme $\mathcal I_d(G)$ is the linear section of the Pl\"ucker
embedding obtained by setting $p_I=0$ for every nonindependent
$d$-set $I$. It is geometrically reduced. It is nonempty precisely
when $d\le\alpha(G)$.
\end{proposition}
\begin{proof}
Every maximal minor using an edge lies in the edge ideal by expansion
along those two rows. Conversely, work on a chart with an identity
minor. Complete any pair of edge rows to a maximal minor by the
identity rows in all positions complementary to two selected columns.
The determinant is the desired two-by-two minor up to sign. A repeated
row means the two-by-two minor was identically zero. This proves the
equality of ideals on the charts. Existence follows by choosing an
independent coordinate set, and necessity by taking any nonzero
maximal minor.

For reducedness we use the generalized binomial edge ideal studied
by Rauh~\cite{main:rauh}. We include an argument so the change from
matrices to the Grassmannian is explicit. Before imposing full rank,
write $x_{ij}$ for the matrix entries. For $S\subseteq V(G)$ send
$x_{ij}$ to zero for $i\notin S$ and send it otherwise to
\[
 a_i b_{C(i),j}
\]
in a polynomial ring with distinct indeterminates $a_i,b_{C,j}$,
where $C(i)$ is the component of $i$ in $G[S]$. Each such map kills
the edge minors.

Grade by the degrees in the rows. Consider a multihomogeneous
polynomial in the intersection of the kernels, with positive degree
precisely on $S$. Two monomials of this degree have the same image
under the map indexed by $S$ exactly when they have the same counts
of each column label in each component of $G[S]$. For a positive
row degree $b_i'$ imagine $b_i'$ slots at vertex $i$ holding the
column labels of its factors. We can interchange labels at adjacent
vertices modulo an edge minor and permute labels within a vertex
without changing the monomial. These swaps generate all permutations
within each component. Indeed the graph on the slots obtained by
joining slots at equal or adjacent vertices is connected there, and
a transposition of the endpoints of a path is a product of edge
transpositions by moving out and back. Thus each class with the
same image is a single monomial modulo the edge ideal. Its sum of
coefficients must vanish. All kernel ideals are multigraded, so this
proves the equality with the intersection of kernels in all degrees.

The kernels are prime and the proof works after every field extension.
On the open set where a fixed maximal minor is invertible, the matrix
is uniquely the chart representative times an invertible $d$-by-$d$
matrix. Multiplication by such a matrix and its inverse preserves the
ideal of edge minors by the two-row minors formula. Thus this open
part of the reduced matrix scheme is the product of the required
chart with $\mathrm{GL}_d$. The chart is reduced because its functions
inject into the functions on that product, by evaluation back at the
identity. The charts cover the Grassmannian.
\end{proof}

For a plane $L$ define its support $S$ by the nonzero rows in any basis
matrix. Along each path in $G[S]$ the rows are nonzero multiples of
one another. Write $c(S)$ for the number of connected components there.
Full column rank forces $c(S)\ge d$. Choosing one vertex per component
also gives $c(S)\le\alpha(G)$. At maximum dimension both inequalities
are equalities. This observation gives a global description.

\begin{theorem}[Products of projective spaces]\label{geom:components}
Set $d=\alpha(G)>0$. Call a subset $S$ admissible if $G[S]$ is a
disjoint union of exactly $d$ nonempty cliques, with no edges between
different cliques. If these cliques have vertex sets $S_1,\ldots,S_d$,
put
\[
 P_S=\left\{\ell_1\oplus\cdots\oplus\ell_d:
         \ell_j\text{ a line in }F^{S_j}\right\}.
\]
Here the description is functorial by the product of the projective
spaces of lines. Then
\begin{enumerate}
\item $\mathcal I_d(G)$ is the reduced union of the $P_S$.
Its irreducible components are the $P_S$ for inclusion-maximal
admissible sets.
\item $P_S$ is isomorphic to $\prod_{j=1}^d\mathbb P^{|S_j|-1}$.
Its dimension is $|S|-d$. Its degree in the Pl\"ucker embedding is
\[
 \frac{(|S|-d)!}{\prod_j(|S_j|-1)!}.
\]
\item Any nonempty finite intersection of these products is the product
for the intersection of their vertex sets, with its reduced structure.
\end{enumerate}
\end{theorem}
\begin{proof}
On the support of any point over an algebraic closure there are $d$
components. A component containing two nonadjacent vertices would
allow an independent set of size $d+1$ by choosing these two and one
vertex from each other component. Thus all components are cliques.
Choose one row in each. They are a basis, and after normalization
the remaining rows in each clique are multiples of the corresponding
basis vector. This is exactly a direct sum of lines. Conversely every
such direct sum satisfies the edge equations.

The map from the product is the Segre embedding followed by a linear
coordinate inclusion with possible signs. Indeed a nonzero Pl\"ucker
coordinate must choose one position in each clique and is then, up to
sign, the product of the corresponding line coordinates. On the chart
of any such nonzero coordinate the individual ratios are recovered by
varying one position at a time. The product is closed and irreducible,
and its degree follows by taking the leading coefficient of the
Hilbert polynomial
$\prod_j\binom{t+|S_j|-1}{|S_j|-1}$ and multiplying by $(|S|-d)!$.
For this polynomial one can count the degree-$t$ monomials directly.
Every product of a degree-$t$ monomial in each group of coordinates
can be paired into $t$ Segre coordinates, and distinct monomials are
linearly independent.

Inclusion of admissible sets forces a bijection of their cliques by
containment, since different cliques cannot merge inside a clique and
both sets have exactly $d$ cliques. Inclusion of the products then
follows. The converse uses a point of full support in the smaller
product. This proves the component assertion using
Proposition~\ref{geom:linear}.

For the intersection statement, work on a chart with an independent
identity minor $I$ at a point of the intersection. In every product
this selects one pivot per clique. An allowed nonpivot row is a
multiple of the coordinate of its unique neighboring pivot. This
pivot is determined by $G$ and $I$ alone. Outside the support all row
entries vanish. These are coordinate linear equations in the chart
and their sum cuts out exactly the product for the intersected
support, which still contains $I$. Such charts cover the intersection.
\end{proof}

\begin{example}\label{geom:examples}
For a complete graph the scheme is $\mathbb P^{n-1}$ and every
coordinate line can move to every other one. For a four-cycle the
maximum independent sets are the opposite pairs. The two products
are disjoint reduced points. For the path with edges $12,23,34$ the
maximal supports are $\{1,2,4\}$ and $\{1,3,4\}$. The two projective
lines meet at the plane indexed by $\{1,4\}$. On its chart the two
nonpivot rows are $(x,0)$ and $(0,y)$, so the remaining equation is
$xy=0$. This exhibits a singularity even though each component is
smooth.
\end{example}

\subsection{The ordinary correction condition}

Consider $L\in\mathcal I_{\alpha(G)}(G)$ and write $W=L^\perp\subset A$
for its algebraic annihilator. The two-plane lower bound says the
images of $g_i=e_{a_i}+e_{b_i}$ and $h_i=e_{b_i}$ in $A/W$ are
dependent. The ordinary correction construction with \emph{this} $W$
requires $h_i+\lambda_i g_i\in W$. It fails precisely if some edge
has two opposite nonzero rows in a basis matrix of $L$. In fact, if
the two rows have nonzero sum, that sum spans both rows. When the sum
is zero, the second row must itself be zero for the correction to work.

Over an infinite field, a dense open part of each product in
Theorem~\ref{geom:components} works for ordinary corrections. Take all
coordinates in the cliques nonzero, with no two in the same clique
summing to zero. There are just finitely many proper linear conditions
to avoid in each factor. At the missing points the degeneration of
Theorem~\ref{pen:planes} still works. Already on a single edge the
line generated by $(1,-1)$ fails the ordinary correction test with its
own annihilator. This failure concerns the prescribed annihilator.
The graph tensor itself always has an exact optimal decomposition.

\subsection{Counting a finite subspace scheme}

For a graph $H$ on $N\ge1$ vertices, build $G$ with four vertices per
vertex $v$ of $H$, arranged as two pairs $A_v,B_v$. Inside each group
put all four edges between the pairs and none within a pair. For each
edge $uv$ of $H$ put all four edges between $A_u$ and $A_v$.

\begin{proposition}\label{geom:count}
For this graph $G$ the common-subspace scheme at the optimum is a
finite reduced union of rational points over every field. Its length
is the number of independent sets of $H$, including the empty set.
The tensor $T_G$ can be supplied together with its rank and an optimal
decomposition in polynomial time. Computing this length on the
constructed family is $\#\mathrm P$-hard under polynomial-time Turing
reductions.
\end{proposition}
\begin{proof}
An independent set has at most two vertices in each group, and all
$B_v$ together achieve $2N$. At equality every group supplies either
$A_v$ or $B_v$. The vertices where $A_v$ is chosen form precisely an
arbitrary independent set of $H$. No two maximum independent sets can
differ by removal and insertion of only one vertex. A positive-dimensional
product in Theorem~\ref{geom:components} would yield such a change
inside a clique of size at least two. Thus the whole scheme consists
of the stated coordinate points. The complement of the all-$B$ choice
gives a known minimum cover. Use Theorem~\ref{pen:graph} to write the
summands. Finally counting independent sets equals counting covers by
complementation, and the latter is $\#\mathrm P$-complete even on
bipartite graphs by Provan and Ball~\cite{main:count}.
\end{proof}

The counted objects are planes satisfying~\eqref{geom:eq}. A count
of all optimal decompositions would be a different problem, since
even a single coordinate plane can be compatible with many choices
of summands.

\section{Connectivity of optimal decompositions}\label{sec:paths}

For the rest of this section work over $\mathbb C$. Fix the graph
tensor in~\eqref{pen:graphdef}, put $d=\alpha(G)$, $r=m+n-d$, and
consider the space
\[
 \mathcal D_G=\left\{(t_1,\ldots,t_r):
           t_i\text{ is a nonzero simple tensor},\
           \sum_i t_i=T_G\right\}.
\]
Using simple tensors instead of triples of factors removes the
rescalings within each term. We allow a final permutation of the
terms. Equivalently we can take the quotient by the symmetric group
for the connected-component question. We will spell out exactly
which pairs of points are being tested. We do not need a
classification of all components of $\mathcal D_G$.

A maximum independent set $I$ determines a minimum cover $S$ by
complementation. Call any list given by the upper bound in
Theorem~\ref{pen:graph} for $S$ a \emph{cover decomposition} for $I$.
Choices arise from edges having both endpoints in $S$ and from the
order of the list. Write $\mathcal J(G)$ for the graph with vertices
the maximum independent sets and adjacency given by replacing one
vertex by another. This is the token jumping rule of independent set
reconfiguration~\cite{main:kmm}. At maximum cardinality the old and
new vertices of any jump must be adjacent in $G$, since otherwise
their union with the common part is larger and independent.

\begin{theorem}[Connectivity criterion]\label{geom:path}
Let $I,J$ be maximum independent sets and choose a cover decomposition
for each. The following conditions are equivalent.
\begin{enumerate}
\item $I,J$ lie in the same component of $\mathcal J(G)$.
\item Their coordinate planes lie in the same Zariski connected
component of $\mathcal I_d(G)$.
\item The two decompositions are joined, up to a final permutation,
by a finite chain of polynomial one-parameter paths in $\mathcal D_G$.
\item The images of the decompositions in the unordered space belong
to the same connected component in the Zariski topology.
\end{enumerate}
One can replace the last condition by existence of a continuous path
in the complex Euclidean topology on the unordered space.
\end{theorem}

\subsection{The discrete components of the subspace scheme}

The coordinate planes in $P_S$ correspond to choosing one vertex in
each clique of $S$. Such choices are connected by changing one choice
at a time. A nonempty intersection of two components contains a
coordinate plane by Theorem~\ref{geom:components}. The intersection
graph of a finite union of irreducible closed subsets controls its
connected components. Indeed any chain with consecutive intersections
has connected union, and a partition with no intersections gives two
disjoint closed sets. Thus any two coordinate planes in one connected
component are connected by jumps.

Conversely, if $I,J$ differ by one jump, their union consists of
$d-1$ isolated vertices and one edge. Its product $P_{I\cup J}$
is a projective line through the two coordinate planes. This proves
the equivalence of the first two conditions. Every component of the
scheme contains a coordinate plane.

\subsection{A locally constant invariant of the full decomposition}

The next step rules out paths that leave the class of cover
decompositions, use arbitrary complex summands, and then return in
a different component. A statement only about paths of covers would
not suffice.

\begin{lemma}\label{geom:invariant}
There is a symmetric locally constant map from $\mathcal D_G$ to
the finite discrete set of connected components of $\mathcal I_d(G)$.
It sends a cover decomposition to the component of its coordinate
plane. Local constancy holds in both the Zariski and Euclidean
topologies.
\end{lemma}
\begin{proof}
Write a list locally as $x_j\otimes b_j\otimes c'_j$, where the
primes distinguish the third factors from basis vectors. These
factorizations can be taken regular in a neighborhood of any list.
For each term choose a nonzero tensor entry as pivot and read off the
three lines through that entry, dividing two of them by the pivot.
Choose $u$ at which $g_i(u)\ne0$ for every edge and $u(x_j)\ne0$
for every term. These conditions define a nonempty open set of
probes for every list. For a fixed $u$ the corresponding lists also
form an open set.

Use the diagonal version of the construction of
Theorem~\ref{pen:kernel}. Concretely let
\[
 D(y)_{jj}=\frac{y(x_j)}{u(x_j)},\qquad
 Q_{j,*}=(c'_j)^{\mathsf T}.
\]
The columns of $\binom{P}{p}$ are $u(x_j)b_j$ after applying the
normalizing row transformation of~\eqref{pen:norm}. Take
\begin{equation}\label{geom:L}
 L=\ker\big(y\longmapsto pD(y)(I_r-QP)\big).
\end{equation}
This kernel has dimension at least $n-(r-m)=d$. By
\eqref{pen:edgeform} it satisfies the edge equations, so its dimension
is \emph{exactly} $d$. It therefore varies regularly wherever the
probe is allowed. To see this directly, take a nonzero minor of the
constant rank $n-d$ and solve for those pivot variables in terms of
the others. The resulting ratios give a Grassmannian chart. If the
rank is zero the map is constant.

The plane is independent of the local factorization. Changing scales
keeps $D(y)$ unchanged and replaces $(P,p,Q)$ by
$(PS,pS,S^{-1}Q)$ for an invertible diagonal $S$. The defining row
map is multiplied on the right by $S$, preserving its kernel. Reordering
the summands also preserves the kernel by permuting coordinates in
the auxiliary space. For any fixed list the allowed probes form a
nonempty Zariski open subset of an affine space, hence are irreducible.
As $u$ varies on that set~\eqref{geom:L} is regular, so the component
of its image is constant. Thus the component labels on the open sets
of lists for different probes agree. A finite type scheme has finitely
many irreducible components, so its connected components are open and
closed. The glued label is locally constant.

To evaluate it on a cover decomposition, take $u$ with all entries
one and order the $m$ private terms first. The last $r-m$ terms have
second factor $z$. Thus the top block $P$ has zero correction columns,
and $I_r-QP$ acts as the identity on the corresponding coordinate
vectors. In these positions the row in~\eqref{geom:L} reads $y_v$
for each $v$ in the cover, with the signs in the third factors. This
forces $L$ into the independent coordinate plane. The dimensions
agree, proving equality.
\end{proof}

The label descends to the unordered space. For the quotient topology
this follows directly from symmetry. For the algebraic quotient the
finite group quotient map is closed, since the coordinate extension
is integral by the monic orbit polynomials. Equivalently, here one
can take the affine variety of sums with each term of rank at most
one. No zero term occurs by minimality, so this affine variety is
already $\mathcal D_G$. Disjoint invariant closed sets of complex
points have disjoint images since the fibers are orbits. For the last
fact, polynomial interpolation separates two distinct finite orbits by
a function equal to zero on one and one on the other. Averaging gives
an invariant with those values. These observations show that neither
connectedness nor the existence of a path in the unordered space can
join labels that differ.

\subsection{Lifting a jump to a path of decompositions}

For each edge write $g_i=e_{a_i}+e_{b_i}$, $h_i=e_{b_i}$. Introduce a
parameter $\lambda_i$ by splitting its matrix as
\begin{equation}\label{geom:split}
 g_i\otimes(f_i-\lambda_i z)
          +(h_i+\lambda_i g_i)\otimes z.
\end{equation}
The choices $0,-1$ designate $b_i,a_i$, respectively. With a fixed
minimum cover, vary $\lambda_i$ linearly between these choices on
edges internal to the cover. Group the second terms by their coordinate
at the covered vertices. Every covered vertex has at least one
neighbor outside the cover, since removing a vertex with no such
neighbor would still give a cover. The coefficient at that external
edge stays fixed and nonzero. Thus all the grouped terms stay nonzero
and all choices for one cover can be connected by polynomial paths.

Now consider an exchange of vertices $a,b$ along the edge $i$.
Write $S_0$ for the intersection of the two covers. Every other edge
can be designated in $S_0$. Indeed an edge avoiding $S_0$ must hit
both of the distinct singleton differences of the covers. Since the
graph is simple it must be edge $i$. Use the fixed assignments in
$S_0$ and vary $\lambda_i$ from $0$ to $-1$ or conversely. Keep the
last summand of~\eqref{geom:split} tensored with $c_i$ as a single
term. Its first factor never vanishes because $g_i,h_i$ are independent.
The common corrections are unchanged. This gives the path for one
jump. Reorder terms at the start of the next path to agree with the
previous endpoint. Concatenation produces the claimed chain. Each
polynomial path has connected image in both topologies and admits the
usual restriction to a real parameter interval. Together with
Lemma~\ref{geom:invariant} this proves Theorem~\ref{geom:path}.

\subsection{Complexity of connecting two supplied lists}

\begin{corollary}\label{geom:pspace}
On the promise of two cover decompositions associated to specified
maximum independent sets of a given graph, deciding whether they can
be joined through arbitrary optimal complex decompositions up to a
final permutation is PSPACE-complete. The input can include both
optimal lists with their signed integral factors. This holds for any
of the equivalent connectivity questions of Theorem~\ref{geom:path}.
\end{corollary}
\begin{proof}
For the upper bound it suffices to test reachability in $\mathcal J(G)$.
Use $n$-bit sets and test independence, size and adjacency directly.
A simple path has length less than $2^n$. To test reachability in
at most $2^j$ steps, enumerate a midpoint set and recursively test the
two halves at depth $j-1$, including equality in the base case. Reuse
the space of each completed subtest. The depth is at most $n$ and each
frame needs only polynomial space.

For hardness use the shortest path reconfiguration theorem of
Bonsma~\cite{main:bonsma} and the reduction to independent sets of
Kami\'nski, Medvedev and Milani\v{c}~\cite{main:kmm}. We recall the
construction to verify optimality. Given an unweighted graph with
endpoints $s,t$ at distance $b$, keep the vertices lying on some
shortest path, in layers of equal distance from $s$. Make each layer
a clique in the new graph. Between consecutive layers put precisely
the missing edges of the original graph. Put no edges between
nonconsecutive layers. An independent set uses at most one vertex
per layer. The given shortest paths attain this bound, and every set
attaining it reads off a shortest path by layer order. A jump must
stay in one layer. It is exactly a change of one internal path vertex
preserving shortestness. If necessary add a disjoint edge and choose
the same endpoint at both ends of the requested reconfiguration.
This adds a freely movable choice and leaves reachability unchanged.

Write the tensor and the two cover lists by Theorem~\ref{pen:graph}.
All sizes are polynomial. Theorem~\ref{geom:path} transfers both
directions, including exclusion of any detour through general complex
decompositions in the negative case.
\end{proof}

The promise in the corollary is an input restriction. The intermediate
lists are unrestricted apart from the sum and length. The upper bound
does not decide connectivity for arbitrary pairs of tensor
decompositions. For the four-cycle, for instance, the two supplied
solutions cannot be joined even though they compute the same tensor
and use the same number of summands.

\section{Two approximation gaps from one rank formula}\label{red:section}

One term per edge is a substantial part of the cost of the tensor.
A multiplicative hardness factor for vertex cover cannot simply be
copied over to tensor rank. The relevant denominator includes every
edge of the graph, including the edges used to enforce consistency in
a reduction. In this section we keep that denominator throughout the
argument.

All inputs in the reductions are explicit. We can list the nonzero
positions, or write every entry of the array, with only polynomial
changes in running time. The rank of a binary input is computed with
no restriction on the factors in a rank decomposition. All gap
statements use deterministic polynomial-time many-one reductions.
In particular, a solver for a promise problem can behave arbitrarily
outside the two specified sets. Every image of a yes instance belongs
to the first set and every image of a no instance belongs to the
second.

By Theorem~\ref{pen:graph} the ranks of the graph tensor have
a common value
\begin{equation}\label{red:cost}
 D(G)=m+\tau(G)=m+n-\alpha(G),
\end{equation}
where $\alpha(G)$ denotes the maximum size of an independent set.
The last equality follows by complementing a subset of vertices in
the \emph{same} graph. We reserve the notation $r$ for the threshold
given to the algorithm. In particular $r$ need not be a lower bound
on the rank of a yes instance.

\subsection{Accounting for the cost of edges}\label{red:account}

\begin{lemma}[Transfer with an affine cost]\label{red:transfer}
Suppose a graph problem has positive integer threshold $K$ and
promises
\[
 \tau(G)\le K \qquad\text{or}\qquad \tau(G)>(1+\gamma)K,
 \qquad \gamma>0.
\]
If $0<m\le dK$, the map $G\mapsto (T_G,m+K)$ sends the two cases
respectively to
\[
 R(T_G)\le r\qquad\text{and}\qquad
 \underline{\operatorname{cR}}(T_G)>
 \left(1+\frac{\gamma}{d+1}\right)r .
\]
If the input graph has maximum degree at most $d$, one can decide
the exceptional cases $m=0$ and $m>dK$ directly on the promise.
\end{lemma}

\begin{proof}
The rank difference on a no instance is greater than
$\gamma K$, and $r\le(d+1)K$. When $m=0$, the empty set covers
all edges. When $m>dK$, counting the edges incident with any $K$
vertices rules out a cover of that size.
\end{proof}

One source of an explicit gap for the lemma is the
partial decision problem in the proof of
\cite[Theorem~17, pp.~23--24]{red:CC} with the constants in
\cite[Corollary~18]{red:CC}. On graphs of maximum degree four, the
ratio of the lower no threshold to the upper yes threshold can
be taken strictly greater than $53/52$. The upper threshold is a
computable linear expression in the instance size with fixed
parameters. One can use a small rational error parameter and take
the floor of the upper threshold. This preserves the yes inequality
because a cover has integer cardinality. It preserves strictness
on the no side because the threshold only decreases. A zero floor
can be handled by the empty-cover test. Thus
Lemma~\ref{red:transfer}, with $d=4$ and $\gamma=1/52$, gives the
factor $261/260$. For a many-one reduction, replace a case decided
directly by the single edge with threshold two for yes and the
triangle with threshold four for no. Their costs are two and five.
These replacements also have three ones in each third-mode slice.

There are two ways to sharpen this bookkeeping. First, work directly
with the independent-set objective before converting it to a ratio.
A unit loss in the independent-set objective is a unit increase in
\eqref{red:cost}. Second, take advantage of regularity. In a
four-regular graph $m=2n$. Consequently the additive gap in
independent-set density is multiplied by $n$ even though the
size of the tensor grows cubically. We now do both and also remove
all dependence of the threshold on the entries of the tensor.

\subsection{A regular source with fixed density thresholds}

We spell out the use of the graph reduction, since the numerical
improvement depends on more information than a hardness ratio for
approximating vertex cover.

\begin{lemma}[Regular graph promises]\label{red:regular}
Fix a rational $0<\eta<1/4$. It is NP-hard, given a simple
four-regular graph $G$ on $n=(247/5)Q$ vertices, to distinguish
\begin{align}
 \tau(G)&<(257/10+\eta)Q, \label{red:smallcover}\\
 \tau(G)&>(131/5-\eta)Q. \label{red:largecover}
\end{align}
Here $Q$ is a positive integer divisible by $40$. It can also be
required to exceed any fixed constant.
\end{lemma}

\begin{proof}
We use three facts from Chleb\'ik and Chleb\'ikov\'a
\cite{red:CC}. To specify the normalization we give the
correspondence with their parameters.

\begin{enumerate}
\item By their Theorem~2 and the cyclic permutation of equations
immediately following it, for sufficiently large fixed $k$ it is
NP-hard to distinguish satisfaction fraction $s>1-\eta$ from
$s<1/2+\eta$ in a system of three-variable parity equations.
Here $s$ is the maximum fraction over all assignments and each
variable occurs exactly $k$ times in each of the three positions.
Write $v$ for the number of variables and $q=vk$ for the
number of equations. The cyclic copies give the same satisfaction
fraction for every assignment.

\item Their construction for degree four in Section~3.2, in
particular the parameter calculation on p.~19 and Theorem~16,
provides a fixed consistency graph $H$ with
$|V(H)|=2M(H)$ and $x=M(H)/k\le217/10$. The same sufficiently
large $k$ can be used in both steps. The graph $H$ is a constant
in the reduction. The running time does not require constructing
a sequence of such graphs with growing $k$.

\item In their proof of Theorem~17, the case labelled
Max-$4(5)$-IS on p.~23 gives
\[
 n_0=(2x+6)q,\qquad \alpha(G_0)=(x+1+s)q.
\]
Here the degree-four construction is used. The count $2xq$ is the
total order of the variable graphs and six further vertices are
contributed by each equation. For regularity, the three groups
of contacts of the degree-four graph have degrees $3,2,2$
before identification. The equation graph in their Fig.~2(i)
adds $1,2,2$ incidences respectively. Its remaining vertices
and the other vertices in the variable graphs have degree four.
See also their Corollary~18. These facts give
\[
 \tau(G_0)=(x+5-s)q.
\]
\end{enumerate}

The quantity $x$ depends on the chosen fixed graph. We can eliminate
it exactly. Take $40$ disjoint copies of $G_0$ and set $Q=40q$.
Add
\[
 b=\frac{(247/5)Q-40n_0}{8}
   =\frac{(217/10-x)Q}{4}
\]
disjoint copies of the complete bipartite graph $K_{4,4}$. The first
expression shows integrality, and the second shows nonnegativity.
This graph has cover number four, by a perfect matching for the lower
bound and one color class for the upper bound. The cover number of a
disjoint union is the sum of the cover numbers, since its restrictions
must cover each component separately. The resulting graph has the
required order, and
\[
 \tau(G)=(x+5-s)Q+4b=(267/10-s)Q.
\]
The two bounds on $s$ now give exactly
\eqref{red:smallcover} and \eqref{red:largecover}. Taking a further
fixed number of disjoint copies increases $Q$ without changing either
density. All disjoint unions here are performed on graphs before
forming a tensor.
\end{proof}

\begin{theorem}[Size-determined gap]\label{red:explicit}
For every fixed rational $\rho$ with $1<\rho<250/249$ it is NP-hard
on binary tensors $T$ to distinguish
\[
 R(T)\le r \qquad\text{from}\qquad
 \underline{\operatorname{cR}}(T)>\rho r .
\]
The tensors can be required to be $T_G$ for simple four-regular
graphs with two incoming and two outgoing edges at every vertex.
Their format is $n\times(2n+1)\times 2n$ and the threshold is a
fixed computable function of $n$. On both sides
\[
 R(T)=\underline R(T)=\underline{\operatorname{cR}}(T).
\]
In particular one may take $\rho=251/250$.
\end{theorem}

\begin{proof}
Choose a sufficiently small positive rational $\eta$ so that
\[
 \rho(249/2+\eta)<125-\eta.
\]
Orient each component of the graph of Lemma~\ref{red:regular}
along an Euler tour. Such a tour can be found by following unused
edges until returning to the start, then splicing in additional
closed walks from vertices with unused edges. Even degrees prevent
a walk from stopping at a different vertex. Each visit uses one
incoming and one outgoing edge.

Since $m=(494/5)Q$, equation~\eqref{red:cost} gives the two
inequalities
\begin{equation}\label{red:density}
 D(G)<(249/2+\eta)Q
 \quad\text{or}\quad
 D(G)>(125-\eta)Q.
\end{equation}
Use $r=\lfloor(249/2+\eta)Q\rfloor$, with $Q=5n/247$.
Integrality on the yes side and the choice of $\eta$ on the no
side give the asserted gap. For $\rho=251/250$ the choice
$\eta=1/2048$ even gives
\[
 125-\eta-\tfrac{251}{250}(249/2+\eta)
  =\tfrac1{500}-\tfrac{501}{250\cdot2048}>\tfrac1{1000}.
\]
The graph has $2n$ edges and the entries of the tensor are generated
by listing three positions per edge. Writing the dense tensor takes
$O(n^3)$ operations. The graph formula gives equality of the ranks.
\end{proof}

The limiting fraction $250/249$ in this calculation comes from
$125/(249/2)$. The source proof uses strictly positive error
parameters. We claim no endpoint result at that limiting fraction.
Every computable polynomial-time choice of orientations gives the
same gap, since \eqref{red:cost} is independent of that choice.
The balanced orientation in the statement will be useful only for
the finer support and spectral conclusions below.

\subsection{Exact completeness from a matching problem}

Theorem~\ref{red:explicit} leaves some slack on the yes side.
Replacing an upper bound by equality requires control of the exact
yes optimum. Rounding the upper bound to an integer is insufficient.
We use a different combinatorial gap for this purpose.

\begin{theorem}[Exact positive rank]\label{red:exact}
There is an absolute rational $\epsilon\in(0,1/2]$ for which the
following problem is NP-hard on graph tensors of maximum graph
degree at most twelve. The two promises are
\begin{align*}
 &R(T)=\underline{\operatorname{cR}}(T)=r,\\
 &\underline{\operatorname{cR}}(T)\ge (1+\epsilon/36)r .
\end{align*}
All third-mode slices have three ones. All four ranks in
Theorem~\ref{pen:graph} coincide on both sides.
\end{theorem}

\begin{proof}
Use the perfect-completeness gap for three-dimensional matching
attributed to Petrank~\cite{red:Petrank}, in the precise form of
G\'alvez, Grandoni, Jabal Ameli and Sornat
\cite[Section~5.2, Theorem~5]{red:GGJS}. There are three disjoint
sets of size $N\ge1$ and a set of $q$ triples, one entry in each
set. Each element occurs at most five times. If $\nu$ is the
maximum number of pairwise disjoint triples, distinguishing
\[
 \nu=N \qquad\text{from}\qquad \nu\le(1-\epsilon)N
\]
is NP-hard for some fixed positive $\epsilon$. Decreasing the
constant if necessary, choose it rational and at most $1/2$.
We do not infer a numerical value of $\epsilon$ from an
approximation hardness result without perfect completeness.

Make a graph $F$ with one vertex per triple and one edge per pair
of triples having a common entry. Two triples sharing two entries
still contribute just one edge. There are at most twelve neighbors
per vertex, since each of the three entries can occur in at most
four other triples. Counting memberships in the first set gives
$q\le5N$. Write $m_F$ for the number of edges. Then
\begin{equation}\label{red:matching}
 m_F\le6q,\qquad \alpha(F)=\nu,\qquad \tau(F)=q-\nu .
\end{equation}
The equality for $\alpha$ follows in both directions from the
definition of the edges.

For $q<N$ the instance is negative. Output the triangle with
threshold four, which satisfies $5\ge4(1+\epsilon/36)$.
Otherwise form $G$ by adjoining to $F$ one disjoint edge. This
ensures a nonempty edge set. Isolated vertices can now be deleted
without affecting the cost. By \eqref{red:cost},
\begin{equation}\label{red:matchingcost}
 D(G)=m_F+2+q-\nu,\qquad r=m_F+2+q-N .
\end{equation}
Here $2\le r\le 6q+2+q-N\le34N+2\le36N$. The rank equals
$r$ exactly in the perfect case. Otherwise on the promise it is
at least $r+\epsilon N$, giving the result.
\end{proof}

A useful feature of \eqref{red:matchingcost} is that the difference
$N-\nu$ is recorded without distortion. In what follows we modify
the format and the location of the yes threshold, retaining this
difference exactly. We will work with the graph $F$ in
\eqref{red:matching}, with no extra edge at first.

\subsection{Estimates, output conventions and certificates}\label{red:noise}

The distinction between a gap for a pair of decision thresholds and
a hardness factor for estimates is important when a small factor is
involved. Write $D$ for any one of the four rank functions on the
hard instances. We assume that numerical answers can be compared
to rational cutoffs in polynomial time, as is the case for binary
rational output.

\begin{corollary}[Value estimation]\label{red:values}
On the regular instances of Theorem~\ref{red:explicit}, each of the
following polynomial-time guarantees would imply $\mathrm P=\mathrm{NP}$.
\begin{enumerate}
\item $D\le y\le cD$, or $D/c\le y\le D$, for fixed
$1\le c<250/249$,
\item $D/c\le y\le cD$ for fixed $1\le c<\sqrt{250/249}$,
\item $|y-D|\le eD$ for fixed $0\le e<1/499$,
\item $|y-D|\le\lambda n$ for fixed $0\le\lambda<5/988$.
\end{enumerate}
In the last line $n$ is the size of the first mode.
\end{corollary}

\begin{proof}
For the first line choose a rational $c'$ with $c<c'<250/249$
and apply Theorem~\ref{red:explicit} with $\rho=c'$. For upper
estimates, compare $y$ with $c'r$. For lower estimates compare
$y$ with $r$. The two promises lie on opposite sides of the
respective cutoff, with equality allowed only on the yes side.
For the second line choose a rational $c'>c$ with
$(c')^2<250/249$. The upper estimate $c'y$ has factor at most
$(c')^2$. For the third choose $e'>e$ rational with $e'<1/499$
and rescale by $1/(1-e')$. The factor is at most
$(1+e')/(1-e')<250/249$.

Finally the midpoint of the two thresholds in \eqref{red:density}
is $(499/4)Q$. Both sides lie more than $(1/4-\eta)Q$ from
this midpoint. Take $\eta>0$ sufficiently small so that
$\lambda(247/5)<1/4-\eta$. Then the output still lies on the
correct side.
\end{proof}

The same comparison applies to a procedure that returns an actual
decomposition and measures its quality by the number of summands.
An exact decomposition always supplies an upper estimate. There is
no hidden need for large coefficient heights in an optimal answer
on these instances. Indeed the following property is stronger.

\begin{proposition}[Sparse factors at the optimum]\label{red:integral}
For every graph tensor $T_G$ of maximum degree $\Delta$, there
is an optimal rank decomposition in which all factors have entries
in $\{-1,0,1\}$. Each summand has at most two entries in its first
factor support, at most two in its second, and at most
$\max(1,\Delta)$ in its third. The sum of the support sizes of
all factors is at most $6m+2\tau(G)$.
\end{proposition}

\begin{proof}
Fix a minimum cover and assign each edge to one of its endpoints
in the cover. The $m$ edge summands from the upper bound in
Theorem~\ref{pen:graph} use factors
\[
 e_{a(i)}+e_{b(i)},\qquad
 f_i\ \text{or}\ f_i+z,\qquad c_i .
\]
There is one further summand per selected vertex $v$ with factors
$e_v$, $z$, and the signed sum of the $c_i$ assigned to $v$.
The sign is positive at a selected head and negative at a selected
tail. Every cover vertex has an edge to the complement, for otherwise
the cover would not be minimal under deletion. Thus the third
factors in the latter group are all nonzero and their supports
partition the edge set. The first group costs at most $5m$ support
positions, and the second costs $2\tau(G)+m$.
\end{proof}

For example, suppose a method searches only decompositions with
the indicated signed factors. On our inputs its optimum equals the
unrestricted complex border rank. Its inability to find a good
approximation in polynomial time under $\mathrm P\ne\mathrm{NP}$
cannot be attributed to a failure of the chosen coefficient alphabet
to contain optimal solutions. The converse issue, extracting discrete
data from unrestricted approximate summands, requires different
arguments.

\section{The format and local structure of hard instances}\label{red:shapes}

A large shared row is visible in the graph construction. One might
try to read the answer from the size of that row, from a singular
value of the corresponding flattening, or by determining a low-rank
basis for the other rows. We first describe precisely how much of
this information can be supplied in advance. We then give a
different construction in which all three ambient dimensions
coincide with their flattening ranks.

\subsection{Sparsity and spectra}\label{red:spectra}

A fiber is obtained by varying one index and fixing the other two.
A slice is obtained by fixing one index and varying the other two.
For $X\in\{A,B,C\}$ let $F_X$ be the flattening whose rows are
indexed by the given basis of $X$. The row Gram matrix $F_XF_X^*$
has the inner products of the corresponding slices as its entries.

\begin{proposition}[Local data of the regular instances]\label{red:grams}
The hard instances with balanced orientations in
Theorem~\ref{red:explicit} satisfy all of the following conditions.
\begin{enumerate}
\item There are $6n$ ones in total, six in each $A$-slice and
three in each $C$-slice. Each fiber contains at most two ones.
\item The $B$-slices consist of $m$ pairwise orthogonal rank-one
matrices of support size two and one matrix of rank $n$ with
exactly $m$ ones. All its nonzero singular values equal $\sqrt2$.
\item Writing $P_G$ for the adjacency matrix of $G$ and
$\mathbf 1$ for the column of $m$ ones, and $J$ for the
$n\times m$ matrix with column $i$ equal to $e_{b(i)}$, the
Gram matrices are
\begin{equation}\label{red:gramform}
 F_AF_A^*=6I_n+P_G,\qquad
 F_BF_B^*=\begin{pmatrix}2I_m&\mathbf 1\\
                 \mathbf 1^{\mathsf T}&m\end{pmatrix},
 \qquad F_CF_C^*=2I_m+J^{\mathsf T}J.
\end{equation}
All three flattenings have full row rank.
\end{enumerate}
\end{proposition}

\begin{proof}
Each vertex occurs once at the private row of every incident edge
and once at the shared row of each incoming edge. These are six
distinct positions. Within a given third slice only two vertex
indices and two row indices occur. Varying the third coordinate
at a fixed vertex and row gives at most one position at a private
row and two at the shared row. The shared slice has column $i$
equal to the head vector $e_{b(i)}$. Its rows therefore have
disjoint supports of size two. A private slice has just one nonzero
column, equal to the sum of two endpoint vectors.

For the $A$-Gram matrix two distinct vertex slices intersect exactly
at the private position of their common edge, if any. In the
$B$-Gram matrix every private slice has one intersection with
the shared slice. In the $C$-Gram matrix, however, two distinct
slices with the same head both contain the position $(b(i),z)$.
Consequently their inner product is one, which accounts for the
off-diagonal entries of $J^{\mathsf T}J$. The two private positions
per slice contribute $2I_m$.

The adjacency matrix has operator norm at most four, as follows
by summing $2|x_u x_v|\le |x_u|^2+|x_v|^2$ over the edges.
Thus the first Gram matrix is bounded below by $2I_n$. In the
second, the Schur complement of $2I_m$ is $m/2>0$. The third
is bounded below by $2I_m$.
\end{proof}

The $B$-Gram matrix has eigenvalue two on the $(m-1)$-dimensional
space of private coordinates summing to zero. On the remaining
two-dimensional space its eigenvalues are the roots of
\[
 t^2-(m+2)t+m=0 .
\]
The $C$-Gram matrix has eigenvalues four and two, both with
multiplicity $n$, since $JJ^{\mathsf T}=2I_n$. Ordering the edges
by their heads actually fixes the entire matrix
$J^{\mathsf T}J$, a direct sum of all-ones matrices of size two.
Thus the reduction can hold two \emph{matrices} in
\eqref{red:gramform} fixed at each input size. The first matrix
retains the graph itself. Its spectrum need not be fixed. Its
smallest and largest eigenvalues are between two and ten, so even
there the least singular value of the flattening is bounded away
from zero.

\begin{corollary}[A single further matrix]\label{red:matrix}
Given a list of $m$ orthogonal binary rank-one matrices and a
further binary matrix, consider the minimum number of complex
rank-one matrices whose span contains the whole list. The gap of
Theorem~\ref{red:explicit} holds for this minimum, even when the
first $m$ matrices have two ones each and the further matrix has
a single one per column and two per row.
\end{corollary}

\begin{proof}
Apply the proposition to the $B$-slices. If the matrices lie in
the span of $s$ rank-one matrices, choose coefficients for each
of the slices in this common list and collect coefficients along
the $B$-mode to obtain a length-$s$ decomposition. Conversely,
slicing a length-$s$ decomposition exhibits such a spanning list,
discarding zero terms. Thus the minimum equals ordinary rank.
\end{proof}

The matrices in the spanning list are free to differ from all the
given matrices. It is natural to ask whether requiring the $m$ private matrices
themselves to be used would change the answer. If the further
matrix is represented modulo those $m$ matrices by a residual,
its column $i$ has the form
\[
 e_{b(i)}-\lambda_i(e_{a(i)}+e_{b(i)}).
\]
Its column span meets each endpoint plane nontrivially. In this
particular graph family one can identify the minimum residual rank
exactly as a combinatorial invariant, and the restricted use of
the private matrices turns out to cost nothing.

\begin{proposition}[Residual rank]\label{red:residual}
Let $J$ be the head matrix above for any oriented graph, and $U$
the matrix with columns $e_{a(i)}+e_{b(i)}$. Then
\[
 \min_{\lambda\in\mathbb C^m}
 \operatorname{rank}\!\left(J-U\operatorname{diag}(\lambda)\right)
 =\min_{\lambda\in\{0,1\}^m}
 \operatorname{rank}\!\left(J-U\operatorname{diag}(\lambda)\right)
 =\tau(G).
\]
From a rational $\lambda$ producing rank $s$, one can find a
binary $\lambda'$ producing rank at most $s$ in deterministic
polynomial time.
\end{proposition}

\begin{proof}
Let $W$ be the column span of the residual. Choose $s$ row
coordinates $S$ giving an injective restriction $W\to\mathbb C^S$
by taking a row basis of the residual matrix. Such a basis is
computable by exact rational elimination on rational data, with
polynomial bit complexity since pivots can be expressed as ratios
of subdeterminants after clearing denominators. No residual column
is zero, and each is supported on its two endpoints. It follows
that $S$ covers every edge. Conversely any cover lets us retain
only one endpoint per column, choosing $\lambda_i=0$ for the head
or $\lambda_i=1$ for the negative of the tail. This gives the
upper bound from a minimum cover and the rounding procedure from
the cover $S$ just computed.
\end{proof}

For these inputs the cost of using the private matrices together
with a decomposition of a residual thus equals the unrestricted
rank by \eqref{red:cost}. This argument alone supplies no lower
bound against a limiting sequence of changing spanning lists.
That is precisely where the graph formula is needed.

\subsection{Balancing dimensions without zero padding}\label{red:balancing}

Simply embedding the three modes into a common larger space preserves
the ranks but introduces null directions in the flattenings. We now
construct a cube with no such directions. Two elementary operations
will suffice. Adjoining disjoint edges to the graph changes the
difference $n-m$, and a final slice at the shared row fills the
one remaining missing dimension.

\begin{lemma}[Filling the last slice]\label{red:last}
Let $H$ have $d$ vertices, $d-1$ edges and no isolated vertices.
Assume $d\ge2$ and let $v$ be a vertex belonging to some minimum
cover of $H$. Enlarge the third mode of $T_H$ by the basis vector
$c_0$ and define
\[
 X(H,v)=T_H+e_v\otimes z\otimes c_0 .
\]
For every orientation, $X(H,v)$ is a binary $d\times d\times d$
tensor with $3d-2$ ones. All three flattenings have rank $d$, and
\begin{equation}\label{red:lastcost}
 \underline{\operatorname{cR}}(X(H,v))=
 R(X(H,v))=d-1+\tau(H).
\end{equation}
\end{lemma}

\begin{proof}
Deleting the last slice recovers $T_H$. For border cactus rank
one can use the following restricted projection argument. A finite
scheme representing a tensor in the cactus locus can first be moved by an
arbitrarily small invertible change in the third factor so that
none of its finitely many support points is killed by projection.
For each point this is a nonempty open condition. The resulting
projection is a morphism on the scheme. The scheme-theoretic image
has length at most that of the source because pullback injects its
algebra of functions into the source algebra. Any linear form
vanishing on the image pulls back to one vanishing on the source.
Thus the tensor projects into the span of that image. Passing to
the limit gives the lower bound in \eqref{red:lastcost}. Equivalently,
for each tensor in the cactus rank locus the good changes are dense
and the preimage under projection of the target border cactus locus
is closed, so the assertion extends first to the identity change
and then to the closure of the source locus.

For the upper bound choose a minimum cover containing $v$.
Its decomposition as in Proposition~\ref{red:integral} already uses
the first two factors $e_v,z$ in one term. Add $c_0$ to the third
factor of that term. The resulting decomposition realizes $X(H,v)$
without increasing its length.

For the $A$-flattening suppose a functional with coordinates $y_u$
annihilates the tensor. At each original edge $i$ its coefficient
at $(z,c_i)$ gives $y_{b(i)}=0$ and its coefficient at $(f_i,c_i)$
gives $y_{a(i)}+y_{b(i)}=0$. There are no isolated vertices.
For the $B$-flattening the new slice detects the coefficient of
$z$ first, and then each private position detects its own
coefficient. For the $C$-flattening the private rows force all
old coefficients to vanish first, after which the last coefficient
vanishes as well. This proves conciseness. The count of ones is
$3(d-1)+1$.
\end{proof}

In applications we always know the designated vertex $v$ without
solving a cover problem. Either endpoint of a component consisting
of a single edge is eligible. The orientation of that edge makes
no difference, since one can select its tail as easily as its head.

\begin{theorem}[Explicit gap on concise cubes]\label{red:cube}
For binary concise cubes of side $d$ with $3d-2$ ones, it is
NP-hard to distinguish
\[
 R(X)\le r\quad\text{from}\quad
 \underline{\operatorname{cR}}(X)>\tfrac{449}{448}r .
\]
The threshold depends only on $d$. The ranks coincide on both
sides, and one can require at most two ones per fiber.
\end{theorem}

\begin{proof}
Take the regular graph $G$ in Lemma~\ref{red:regular} with
$\eta=1/2048$. Adjoin $n+1$ disjoint single-edge components.
The resulting graph $H$ has $d=3n+2$ vertices and $3n+1$ edges.
Choose $v$ on one added edge. Lemma~\ref{red:last} gives the
common cost
\[
 D(G)+2(n+1).
\]
Thus choose $r=\lfloor(249/2+\eta)Q\rfloor+2(n+1)$.
The rank is at most $r$ in the yes case. In the no case the
difference from $r$ is strictly greater than $(1/2-2\eta)Q$.
To verify the factor, observe that $Q\ge40$ and
\[
 \frac rQ\le\frac{249}{2}+\eta+\frac{494}{5}+\frac{2}{40}
 <224-\frac{896}{2048}=448(1/2-2\eta).
\]
Recover $n$ from $d$ and then $Q$ from $n$ to compute the threshold.

This rank calculation works with any orientations. For the
fiber bound take the balanced orientation on the regular part.
The only fiber whose number of old ones can increase when the
slice $c_0$ is added is the fiber at $(v,z)$ in the third
direction. It previously had at most a single one, since $v$ has
degree one. The new fibers in the other two directions have
at most a single one.
\end{proof}

\section{Prescribing the rank relative to the flattenings}\label{red:location}

There are two different questions about the location of a gap.
The threshold in Theorem~\ref{red:explicit} is determined by the
dimensions, yet the cost on a yes instance can vary. The threshold
in Theorem~\ref{red:exact} fixes the cost on a yes instance, yet its
location relative to the flattenings can vary. We will impose both
requirements at once. In fact we can prescribe any fixed rational
ratio in an open interval, all the way down to ratios arbitrarily
close to one.

\begin{theorem}[Prescribed position on concise cubes]\label{red:prescribed}
Fix a rational $\beta$ with $1<\beta<5/3$. There is a positive
constant $\delta_\beta$ such that, given a concise binary cube
$X$ of side $d$, it is NP-hard to distinguish
\begin{equation}\label{red:position}
 R(X)=\beta d\qquad\text{from}\qquad
 \underline{\operatorname{cR}}(X)\ge\beta d+\delta_\beta d .
\end{equation}
One can require $\beta d$ integral, exactly $3d-2$ ones, and
equality of ordinary rank and border cactus rank in both cases.
Each fiber has a bounded number of ones, with a bound independent
of $d$. In the range $1<\beta\le3/2$ one can take
$\delta_\beta=\epsilon(\beta-1)/280$, with $\epsilon$ from
Theorem~\ref{red:exact}.
\end{theorem}

The proof will use the exact matching deficit $N-\nu$. The graph operations have two jobs.
They make the number of vertices one more than the number of edges,
as needed in Lemma~\ref{red:last}. They also arrange a prescribed
relation between this number and the formal cost obtained by putting
$\nu=N$. We call the latter cost formal because we do the bookkeeping
on a no instance as well.

\subsection{An integer change of coordinates}

Let $F$ be the conflict graph in \eqref{red:matching} with its
isolated vertices deleted. Write $u=|V(F)|$, $w=|E(F)|$ and
$t=q-N$, using $q$ for the original number of triples. Deleting
isolated vertices leaves the cover number unchanged, so
\begin{equation}\label{red:inputvector}
 \tau(F)=t+(N-\nu),\quad 0\le u\le 5N,\quad
 0\le w\le30N,\quad -N\le t\le4N.
\end{equation}
The negative lower bound on $t$ is intentional. This time there is
no separate branch for $q<N$. Even the empty graph is allowed
as an initial $F$.

Consider a disjoint union with copies of $K_2,K_3,K_4$.
The matrix of changes in the three statistics (order, size,
cover number), with one column per clique type, and its inverse,
are
\begin{equation}\label{red:cliques}
 M=\begin{pmatrix}2&3&4\\1&3&6\\1&2&3\end{pmatrix},
 \qquad
 M^{-1}=\begin{pmatrix}3&1&-6\\-3&-2&8\\1&1&-3\end{pmatrix}.
\end{equation}
The entry $j-1$ in the last row of the column for $K_j$ follows
because an independent set in a clique contains at most one vertex.
The inverse is integral. This avoids having to split the reduction
into congruence classes of the input.

\begin{lemma}[A common formal cost]\label{red:normalize}
For each fixed integer $L\ge0$ we can construct a simple graph $H_0$
without isolated vertices, of maximum degree at most twelve, with
\begin{align*}
 d_0=|V(H_0)|&=(440+3L)N+2,\\
 |E(H_0)|&=d_0-1,\\
 \tau(H_0)&=(280+2L)N+1+(N-\nu).
\end{align*}
It has at least $29N+1$ components consisting of a single edge.
\end{lemma}

\begin{proof}
Let $b=(80N+1,(40+L)N,40N)^{\mathsf T}$. To $F$ add the numbers
of clique components in the vector
\[
 a=b-M^{-1}(u,w,t)^{\mathsf T}.
\]
The three coordinates of the subtracted vector are bounded above,
in order, by $51N,32N,38N$ by \eqref{red:inputvector}. For example,
$3u+w-6t\le15N+30N+6N$. All required counts are nonnegative
integers, and the first is at least $29N+1$.
Adding the columns in \eqref{red:cliques} gives
\[
 \begin{pmatrix}u\\ w\\ \tau(F)\end{pmatrix}+Ma
 = Mb+\begin{pmatrix}0\\0\\N-\nu\end{pmatrix}.
\]
Multiplying out proves the stated formulas. No clique has degree
above three. The graph is of size linear in $N$ for fixed $L$.
\end{proof}

The coefficient $L$ allows a variable number of triangles to be
included without changing the difference of one between the order
and the size. To decrease the ratio between the cover number and
the order, we use a second operation. Replacing a single-edge
component by a star with $h+1$ leaves increases both order and
size by $h$ and leaves its cover number equal to one. It therefore
moves the ratio in the desired direction without changing the
deficit. The use of many single-edge components will keep the
maximum degree bounded.

\subsection{Setting the ratio and preserving the deficit}

\begin{proof}[Proof of Theorem~\ref{red:prescribed}]
The ground sets in the matching problem are given explicitly, so
$N$ is bounded by the input length. If unused elements are omitted
and $N$ is given in binary, one can replace inputs with $q<N$ by
a fixed negative matching instance before this reduction.
Write $\theta=\beta-1=a_*/b_*$ in lowest terms with
$a_*,b_*>0$. Since $\theta<2/3$, choose a fixed $L\ge0$ such that
\begin{equation}\label{red:choose}
 \frac{280+2L}{\theta}>440+3L .
\end{equation}
When $\theta\le1/2$, $L=0$ works. Put $p=280+2L$.
Before forming the conflict graph take a fixed number of disjoint
copies of the matching instance on disjoint ground sets. The
matching number and the class size both add, so the two matching
promises are preserved with the same $\epsilon$. We may therefore
assume $N$ is divisible by $a_*$ and sufficiently large that
\[
 d=\frac{pN}{\theta}\quad\text{is an integer with}\quad
 d\ge (440+3L)N+2 .
\]
The strict inequality in \eqref{red:choose} means a fixed
replication count suffices even for the smallest input.

Apply Lemma~\ref{red:normalize}. Reserve one added single edge
and distinguish one of its endpoints $v$. Among $29N$ other
added single edges distribute $d-d_0$ new leaves as evenly as
possible, attaching the leaves allocated to an edge to one fixed
endpoint of that edge. This gives a graph $H$ with
\[
 |V(H)|=d,\qquad |E(H)|=d-1,\qquad
 \tau(H)=pN+1+(N-\nu).
\]
Every modified component is a star. The degrees in these stars
are at most $1+\lceil p/(29\theta)\rceil$, independent of $N$.
Orient their edges away from the center. Thus even when the
degree bound depends on $\theta$, the indegree in the new
components is at most one. In $F$ the indegree is at most twelve
for any orientation. Consequently a fiber of the tensor has at
most twelve ones, since only the fiber at a vertex and the shared
row can have more than two.

Form $X(H,v)$ as in Lemma~\ref{red:last}. We have the exact identity
\begin{equation}\label{red:deficit}
 \underline{\operatorname{cR}}(X(H,v))=R(X(H,v))
  =d+pN+(N-\nu)=\beta d+(N-\nu).
\end{equation}
The last equality uses $\theta d=pN$. A perfect matching gives
the required equality. In the other case $N-\nu\ge\epsilon N$,
so we can take
\[
 \delta_\beta=\frac{\epsilon\theta}{p}.
\]
All operations are polynomial for fixed $\beta$.
\end{proof}

For example, taking $\beta=3/2$ gives $d=560N$ and yes rank
$840N$. The first stage builds $440N+2$ vertices. Adding $120N-2$
leaves changes the format and preserves the cover number. If the
input matching falls short by $j$, the rank is exactly $840N+j$.
All three flattening ranks remain $560N$. Each missing triple costs exactly one additional term.

\subsection{The range of the construction}

\begin{proposition}[Upper and lower endpoints]\label{red:range}
For every cube of the form $X(H,v)$ in Lemma~\ref{red:last},
\[
 d\le R(X(H,v))<\tfrac53 d-1 .
\]
The limiting upper coefficient $5/3$ is sharp. At the lower
endpoint $R(X(H,v))=d$ exactly when $H$ is a star.
\end{proposition}

\begin{proof}
Use the random-order proof of the Caro--Wei bound
\cite[Theorem~2.4]{red:degree}. For an ordering of the vertices
retain every vertex occurring
before all its neighbors. The retained set is independent. Under a
uniform random ordering its expected size is
$\sum_{u\in V(H)}1/(\deg(u)+1)$. Thus by Cauchy--Schwarz
\[
 \alpha(H)\ge\sum_u\frac{1}{1+\deg(u)}
 \ge\frac{d^2}{d+2(d-1)}>\frac d3 .
\]
Using \eqref{red:lastcost} gives the strict upper bound. A disjoint
union of one edge and $j$ triangles has $d=3j+2$, $d-1$ edges and
cover number $2j+1$. Its ratio tends to $5/3$. The lower endpoint
requires $\tau(H)=1$. Then every edge meets a common vertex and
there are no isolated vertices, which is precisely a star.
Conversely its center covers all the edges.
\end{proof}

The upper bound in Proposition~\ref{red:range} applies only to
this class of graph cubes. Even within that class the approach to
the lower endpoint has a cost. The relative gap supplied by
Theorem~\ref{red:prescribed} for $\beta\le3/2$ is
$\epsilon(\beta-1)/(280\beta)$, which tends to zero. There is
no inference from the family of fixed rational ratios to a
constant gap at ratio one. The endpoint itself is recognizable
from a graph presentation.

\subsection{Gaps at a sublinear distance from the flattening bound}

The same bookkeeping gives a useful sequence of promises when the
ratio is allowed to tend to one with the input dimension.

\begin{theorem}[Every rational power]\label{red:power}
For any fixed rational number $0<\sigma<1$ there is an NP-hard
distinction on concise binary cubes of side $d$,
\[
 R(X)=d+d^\sigma
 \quad\text{versus}\quad
 \underline{\operatorname{cR}}(X)\ge
 d+(1+\epsilon/280)d^\sigma .
\]
The number $d^\sigma$ is integral on the output family, $X$ has
$3d-2$ ones, and every fiber has at most twelve ones.
\end{theorem}

\begin{proof}
Write $\sigma=h/k$ for positive integers $h<k$. Starting with class
size $N$, repeat the matching instance on disjoint ground sets
$(280N)^{h-1}$ times. The new class size $N'$ satisfies
$280N'=(280N)^h$. Set
\[
 d=(280N)^k,\qquad d^\sigma=280N'.
\]
The construction of Lemma~\ref{red:normalize} with $L=0$ at size
$N'$ has order $440N'+2\le d$. Add leaves as in the proof of
Theorem~\ref{red:prescribed} to reach order $d$. Retain the
single-edge component containing $v$ and orient all stars away from
their centers. Even though some degrees can now grow with $d$, the
indegrees are bounded as before. Equation~\eqref{red:deficit} in
this notation gives rank
\[
 d+280N'+(N'-\nu'),
\]
where $\nu'$ is the replicated matching number. The last summand
is either zero or at least $\epsilon N'$. The replication and the
dense output are polynomial in the explicit input for fixed $h,k$.
If a matching input allows the class size to be given in binary
with unused elements omitted, one first replaces any instance with
$q<N$ by a fixed negative matching instance with nonempty ground
sets. Thereafter $N$ is bounded by the explicit input size.
\end{proof}

This proves a constant-factor obstruction for estimating the
\emph{excess} over the flattening bound when that excess has
prescribed sublinear scale. Dividing the two rank thresholds instead
gives only a factor $1+O(d^{\sigma-1})$. A bound on additive error,
or on relative error measured against the excess, is the natural
way to express the result.

\subsection{Simultaneous control of the threshold and tolerance}
\label{red:tolerance}

We give a quantitative refinement using the distance estimate of
Section~\ref{sec:distance}. The argument below is placed here to
keep the parameters of the reductions together. The proof of the
distance estimate itself is independent of this refinement.

For a graph with many large stars a bound involving its maximum
degree would deteriorate along the sequence in
Theorem~\ref{red:power}. To avoid that loss, vary the magnitudes
in the reference contraction on the leaves. This will give the same
constant for all the constructions.

\begin{lemma}[Disjoint stars in the distance estimate]\label{red:stars}
Let $H$ be a disjoint union of a graph of maximum degree at most
twelve and any number of stars of arbitrary sizes. Orient the
bounded-degree part from higher to lower in a proper coloring
with colors $1,\ldots,13$, and the stars from center to leaf.
For the constant $K_{12}$ of Theorem~\ref{dist:profile} one has
\[
 D(H)-\underline{\operatorname{cR}}(Y)
 \le K_{12}\|Y-T_H\|_F^2 .
\]
For the cubes of Lemma~\ref{red:last} the same bound holds with
$T_H$ replaced by $X(H,v)$ and with $Y$ of the corresponding
cubic format.
\end{lemma}

\begin{proof}
We detail the modifications to the proof of
Theorem~\ref{dist:profile}. Put $D=12$ and $q_0=13$. Keep the
reference moduli of the bounded-degree part unchanged. On a star
with $j\ge1$ leaves assign modulus two to the center and
$j^{-1/2}$ to every leaf. All reference moduli are bounded by
$q_0$, the difference of the endpoint moduli along an edge is at
least one, and the smaller-to-larger ratio on every star edge is
at most $1/2$. The reference vector has norm at least one whenever
there is an edge. In the notation of \eqref{dist:basic}, all
$|g_i(u)|$ therefore still lie between one and $2q_0$ and the
inverse bound is unchanged.

On the star with center $a$ the squared norm contributed by $w_0(y)$
is bounded by
\[
 \sum_{b\text{ leaf}}
 \left|\frac{u_a y_b-u_b y_a}{u_a+u_b}\right|^2
 \le 8\sum_{b\text{ leaf}}|y_b|^2+2|y_a|^2 .
\]
Indeed each denominator has modulus at least one and
$\sum_b|u_b|^2=1$. The stars are vertex-disjoint and have no
edge to the remaining graph. Thus the bound
$q_0\sqrt{2D}$ for the full operator norm of $w_0$ is still valid.

In Lemma~\ref{dist:phases} the frequency count bounds the number
of edges with a prescribed \emph{head}. This number is at most
$D$ here as well, since a star leaf is the head of a single edge
and its center is never a head. The geometric series and all their
squared sums are bounded by the same constants, by the ratio bound
above on stars and by the original coloring on the remaining
graph. These checks give all three estimates of that lemma. The
repair in Lemma~\ref{dist:repair} uses only those bounds, the
reference inverse estimate, the reference norm lower bound and
the norms of the diagonal forms. Each of the latter is still at
most $\sqrt2$. The remainder of the proof of
Theorem~\ref{dist:profile} uses the operator bound just verified
and the graph inequality of Lemma~\ref{dist:dpp}, valid without
any degree assumption. This proves the estimate for $T_H$.

For a cube, delete the slice $c_0$ from the perturbed tensor.
Projection cannot increase border cactus rank, by the argument
in Lemma~\ref{red:last}, or the Frobenius norm of the error.
The unperturbed tensor after projection still has cost $D(H)$.
\end{proof}

\begin{corollary}[Robust prescribed gaps]\label{red:robust}
In Theorem~\ref{red:prescribed} write $s=\delta_\beta d$, and in
Theorem~\ref{red:power} write $s=(\epsilon/280)d^\sigma$. Let
$r$ be the exact yes threshold in either theorem. On the no side
one may strengthen the conclusion to
\[
 \underline{\operatorname{cR}}(Y)\ge r+s/2
 \quad\text{for every}\quad
 \|Y-X\|_F\le \sqrt{s/(2K_{12})}.
\]
The hard input is still the binary cube $X$.
\end{corollary}

\begin{proof}
In the two constructions orient the conflict graph by greedy
coloring with thirteen colors, keeping all star orientations as
specified and coloring the extra cliques separately. These choices
leave all rank identities and fiber bounds unchanged. The original
cost is at least $r+s$ on the no side. Apply Lemma~\ref{red:stars}.
\end{proof}

Since $\|X\|_F^2=3d-2$, this is a fixed relative tolerance in the
fixed-ratio case. In the power case it is of order
$d^{(\sigma-1)/2}$ relative to the input norm. In particular the
large degrees needed for a small rank excess introduce no additional
loss in that exponent.

\subsection{A converse on the same family}\label{red:converse}

There is a matching order of magnitude for the gap as the threshold
approaches the largest flattening rank. We give an algorithm directly
on the arrays, allowing independent permutations of the coordinates
in each of the three modes. We assume the order of the modes is
known. The promise is that the array is a cube $X(H,v)$ as in
Lemma~\ref{red:last}, including the condition on $v$.

\begin{proposition}[Reading the graph and estimating the excess]
\label{red:read}
From any such permuted cube one can determine in polynomial time
an integer $U$ and a signed decomposition of length at most $U$
such that, with $D_X=R(X)$,
\[
 D_X\le U\le D_X+(D_X-d).
\]
For every integer $t\ge0$ one can decide whether $D_X\le d+t$
in time $2^{t+1}$ times a polynomial in the input size.
\end{proposition}

\begin{proof}
The unique third slice with a single one identifies $c_0$, $v$
and $z$. For each other third slice the two positions outside the
row $z$ specify an unordered pair of vertices, recovering every
edge of $H$. The remaining position in that slice selects its head.
The common row of the two private positions identifies $f_i$.
Thus all the data required to construct the graph decomposition
can be read in the permuted bases, and no search for a permutation
is required.

Delete $v$ and its incident edges. Because some minimum cover
contains $v$, the residual graph $H-v$ satisfies
\[
 \tau(H-v)=\tau(H)-1=D_X-d .
\]
One inequality follows by removing $v$ from such a cover and the
other by adjoining $v$ to any residual cover. Apply the maximal matching approximation
\cite{red:greedy} to $H-v$, by taking any available edge and
discarding every edge incident with its endpoints. If $j$ edges
were taken, every cover needs at least $j$ vertices. The $2j$
endpoints cover the residual graph because otherwise the matching
would not be maximal. Adjoining $v$ therefore gives a cover of
$H$ of size $1+2j$ containing $v$. Its signed decomposition is
constructed as in Lemma~\ref{red:last}. If a vertex has no
assigned edge, omit its correction term, except that $v$ still
carries $c_0$. Thus we can take $U=d+2j$. In fact
\[
 D_X\le U\le d+2(D_X-d)=D_X+(D_X-d),
\]
as claimed.

For exact decision use the same deletion of $v$ and the standard
edge branching algorithm \cite{red:branch}. To find a cover
of size at most $t$ in the residual graph, if there is an edge,
branch on including either endpoint and delete the included vertex,
decrementing the budget. Accept an empty graph, and reject a
nonempty edge set with zero remaining budget. Every valid cover
follows at least one branch at every step. The search tree has
fewer than $2^{t+1}$ nodes for $t\ge1$ and one node for $t=0$.
\end{proof}

In particular, on this same family one can distinguish
$D_X=d+t$ from $D_X>d+2t$ in polynomial time by a single comparison
with $U$. For $t=d^\sigma$, the hardness of Theorem~\ref{red:power}
and this upper bound place the scale of the difficult additional
cost between two absolute constant multiples of $t$. The
fixed-ratio case with $t=(\beta-1)d$ has the same interpretation.
This also shows why a construction with $t=o(d)$ confined to these
cubes cannot establish a constant-factor gap relative to $d+t$,
unless $\mathrm P=\mathrm{NP}$. For any proposed fixed factor larger
than one, eventually the no threshold exceeds $d+2t$. The finitely
many smaller dimensions can be handled by direct enumeration.
The claim concerns only these graph cubes in their specified bases
up to coordinate permutations.

\section{Direct sums and identification of rows}\label{sec:sum}

The reductions above compute with disjoint unions of graphs, which
produce tensors sharing a single row. What happens if one keeps the
row directions separate? General additivity of border rank fails
by Sch\"onhage's construction~\cite{main:sch}, and ordinary rank
also fails to be additive by Shitov's theorem~\cite{main:shitov}.
For the present tensors we can keep the lower bounds for several
summands at once. The point is that the common subspace, which need
not be a direct sum, projects to a feasible subspace for each
summand.

All statements about closures in this section are over an algebraically
closed field. A direct sum of tensors uses disjoint summands in
\emph{all three} factors, with every mixed block zero. A restriction
means application of three linear maps, one on each factor.

\subsection{Combining lower bounds from different reference blocks}

We recall the closure argument for arbitrary restrictions. If any map
is zero there is nothing to prove. For a nonzero map in each mode
and any finite spanning scheme, first apply invertible changes in
the three factors so no support point is killed. These changes form
a nonempty open set, by avoiding the finitely many kernel conditions.
On the scheme the projective maps are now defined. Its image has
length no larger than its original length and spans the transformed
tensor if this tensor is nonzero, as in Lemma~\ref{red:last}.
The inverse image of the target border cactus locus under the linear
restriction is closed. First vary the changes back to the identity,
then take the closure of the original cactus locus. Thus restrictions
cannot increase border cactus rank. This reasoning avoids any need
to define a rational projective map on a base point of a fixed
nonreduced scheme.

Fix the order of the three factors. For a tensor $T$ allow any
restriction $S$ to a format $n\times(m+1)\times(m+q)$ with $m\ge1$
and a probe $u$ as in~\eqref{pen:norm}. Define
\[
 b(S,u)=m+\min_L\operatorname{codim} L,
\]
where the minimum uses simultaneous solutions of
\eqref{pen:alt} and~\eqref{pen:tail}. Let $b(T)$ denote the maximum
of these numbers over such data, with zero included as an option.
To distinguish the two meanings, $b(S,u)$ always has two arguments.
This maximum exists since all these integers are bounded by
$\underline{\operatorname{cR}}(T)$ by Theorem~\ref{pen:kernel}.
The notation is local to this section. A permutation of the three
factors can change the available data. We keep one order throughout
any comparison.

\begin{theorem}\label{sum:combine}
For tensors $T_1,\ldots,T_a$ in a fixed order of the modes,
\[
 b(T_1\oplus\cdots\oplus T_a)\ \ge\ \sum_j b(T_j).
\]
Consequently if each $b(T_j)$ equals its border rank, both the border
rank and border cactus rank of the direct sum equal the sum of
the border ranks. If in addition each ordinary rank equals that
value, all four ranks of the direct sum agree.
\end{theorem}
\begin{proof}
Ignore any summand whose bound is zero by restricting it away.
If none remain the inequality is automatic. For each remaining
summand choose maximizing data $S_j,u_j$. Take the corresponding
block restrictions. In the row space keep all top rows separate and
send all bottom basis vectors to one common basis vector. This is
a further restriction. Order columns with all private blocks first
and all extra columns last. In the variable space write a probe as
a tuple $y=(y_j)_j$ and take $u=(u_j)_j$. The top reference block
is block diagonal with invertible blocks. After normalization,
\begin{align*}
 M(y)&=\operatorname{diag}(M_j(y_j)),&
 N(y)&=\operatorname{diag}(N_j(y_j)),\\
 w(y)&=(w_j(y_j))_j,&
 v(y)&=(v_j(y_j))_j .
\end{align*}
The diagonal notation for $N$ means a rectangular block diagonal
matrix, allowing missing blocks.

Let $L_j$ be the projection of a common solution $L$ to the $j$th
probe space. The component of each identity in the columns of $j$
involves only the projected variables. Any two elements of $L_j$
can be lifted separately to $L$, so $L_j$ solves both identities
for $S_j$. Since $L\subseteq\bigoplus_j L_j$, its codimension is
at least the sum of the codimensions. Conversely the direct sum of
any local solutions solves the combined equations. The minimum
codimension is therefore precisely the sum for this restriction.
Adding back the sizes of the reference blocks proves the inequality.

For the remaining assertions use subadditivity of border rank,
obtained by adding sums in disjoint blocks and taking closures.
More explicitly the product of the two rank loci is dense in the
product of their closures, by successively taking each closure in
its own variable. Addition in the direct sum is a morphism. Repeating
this argument proves the upper bound for any finite number of blocks.
Ordinary rank has the same upper bound from concatenation whenever
each block already has that ordinary rank.
\end{proof}

\begin{corollary}\label{sum:one}
For any finite collection of tensors of form~\eqref{pen:T} with the
private directions in the same mode, border rank and border cactus
rank are additive. Ordinary rank is additive for these tensors over
every field. No equality between ordinary and border rank in the
individual blocks is required.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{pen:planes} shows that the normalization
in the displayed form already attains the border rank bound. In
fact the annihilator of $L$ must solve~\eqref{pen:proj}, and every
solution gives such an $L$ by the alternating form calculation and
the required containment of $V$. Apply Theorem~\ref{sum:combine}.

For ordinary rank identify the bottom directions as in that proof.
The resulting tensor has form~\eqref{pen:T} over the original field.
If $W$ is an affine solution for this combined tensor, then
$W\cap A_j$ contains all required vectors of block $j$, including a
choice of $h_i+\lambda_i g_i$ for each of its private columns.
These intersections lie in independent spaces, so their dimensions
sum to at most $\dim W$. Conversely take the direct sum of optimal
affine solutions. Theorem~\ref{pen:planes} shows that the restricted
tensor already has ordinary rank equal to the sum of the block ranks.
Concatenation gives the opposite inequality.
\end{proof}

The argument gives a further freedom. Keep all variable and column
blocks disjoint and keep the private rows disjoint, but send the
common row of each block to any nonzero vector $z_j$ in an auxiliary
row space disjoint from the private rows. The $z_j$ may be dependent.
Over an infinite field a linear functional nonzero on every $z_j$
exists. Applying it leaves one common row with nonzero scalar
multipliers on the blocks. These multipliers change neither minimum
in~\eqref{pen:aff}--\eqref{pen:proj}, since they scale all $h_i,v_i$
in each block by a common unit. Thus the border conclusions persist
over the algebraic closure, and the ordinary conclusion persists
over an infinite base field. For graph blocks the ordinary conclusion
also holds over a finite base field. The lower bound follows after
extending scalars and the signed cover construction still gives the
upper bound over the original field with $z$ replaced by $z_j$.

\subsection{Multiplication by a diagonal tensor}

For a three-tensor $T$, let $T\boxtimes S$ denote the tensor product
in which corresponding factors are grouped. Put
$I_a=\sum_{j=1}^a e_j\otimes e_j\otimes e_j$. The grouped product
$T\boxtimes I_a$ is a direct sum of $a$ copies of $T$. We obtain
for $T$ of form~\eqref{pen:T}
\[
 \underline{\operatorname{cR}}(T\boxtimes I_a)
   =\underline R(T\boxtimes I_a)=a\underline R(T),\qquad
 R(T\boxtimes I_a)=aR(T).
\]
For example the tensors of Corollary~\ref{pen:strict} keep their
ordinary to border ratios under this product. There is no conclusion
here about a power of $T$ with itself.

A second useful case is an additional tensor $S$ that admits one
matrix contraction of rank $h$ in the variable mode. Restrict its
row and column spaces to an invertible $h$-by-$h$ minor at that
probe and give it a zero bottom row. This shows $b(S)\ge h$.
Therefore
\[
 \underline{\operatorname{cR}}(T\oplus S)
      \ge \underline R(T)+h
 \qquad(T\text{ of form }\eqref{pen:T}).
\]
If $\underline R(S)=h$, the border bound is exact. The choice and
size of the other contractions of $S$ play no role.

\subsection{What diagonal padding can do to a promise}

Suppose a graph instance has threshold $r$ and maximum flattening
rank $f$. Direct sum with $I_a$ changes the two numbers to $r+a$
and $f+a$. Each flattening is block diagonal in suitable bases and
the graph rank increases by exactly $a$. Consequently a positive
excess $r-f$ cannot be removed by diagonal padding. If a pair of
costs $r,r+s$ is compared, the factor becomes $1+s/(r+a)$.
Multiplication by $I_a$, on the other hand, multiplies the excess
and both costs by $a$ and preserves the factor. The distinction
accounts for the more specific graph modifications in
Section~\ref{red:location}. Neither of these two elementary operations
can by itself move a positive threshold excess to zero.

\section{The cost of losing rank in Frobenius norm}\label{sec:distance}

Could a negative instance lie extremely close to a positive one over
the complex numbers, perhaps one with no recognizable graph structure?
With a suitable order of the endpoints of each edge, a loss of $s$
terms costs order $\sqrt{s}$ in Frobenius norm on graphs of bounded
degree. The estimates below hold throughout the range of $s$.

Write $\rho$ for complex border cactus rank. Adding $j$ simple tensors
increases $\rho$ by at most $j$. Indeed, adjoin their reduced
projective points to a spanning scheme, skipping any points already
in the support. Translation by a fixed tensor is continuous, so this
bound passes to the closure. It includes zero using the empty sum.

\begin{theorem}[Distance profile]\label{dist:profile}
Let $D\ge1$ be an integer. Color a simple graph of maximum degree at
most $D$ properly with colors $1,\ldots,D+1$, ordering each edge with
the higher color at $a_i$ and the lower color at $b_i$. Use these
orders in $T_G$. Put
\[
 q=D+1,\qquad H=5q^3,\qquad K_D=10^6 q^6 H^2,\qquad r_G=m+\tau(G).
\]
For every complex tensor $X$ of the same format,
\begin{equation}\label{dist:defect}
 r_G-\rho(X)\ \le\ K_D\|X-T_G\|_F^2 .
\end{equation}
Consequently for $0\le s\le r_G$ integral,
\begin{equation}\label{dist:sandwich}
 \sqrt{s/K_D}\ \le\
 \inf_{\rho(X)\le r_G-s}\|X-T_G\|_F
 \ \le\ \inf_{R(X)\le r_G-s}\|X-T_G\|_F
 \ \le\sqrt{3s}.
\end{equation}
The last bound holds for arbitrary orientations.
\end{theorem}

A greedy coloring suffices. The constant is deliberately generous.
Its size will have no effect on the rank approximation factors.

\subsection{Averages over coordinate sets}

Write $V=\mathbb C^n$ for the space of probes $y$ with the usual
Hermitian norm. Contractions are linear in $y$. If $F(y)$ is a row
or matrix of linear forms, write
\[
 \|F\|_{\rm HS}^2=\sum_j\|F(e_j)\|_F^2 .
\]
For a bilinear function we sum over ordered pairs of basis elements.
These norms are invariant under orthonormal changes of basis.
Restricting one or both variables to subspaces decreases them.
We denote the operator norm by $\|\cdot\|_{\rm op}$.

For $L\subset V$ of dimension $d$, let $U$ be the $n\times d$ matrix
of an orthonormal basis. Write $U_i$ for row $i$ and put
\[
 p_{ij}=\|U_i\|^2\|U_j\|^2-|\langle U_i,U_j\rangle|^2\quad(i\ne j).
\]
These are the two-point probabilities of a projection determinantal
process, as in Kulesza and Taskar~\cite{main:dpp}. Here is the
elementary argument we need.

\begin{lemma}\label{dist:dpp}
For every simple graph on the coordinate indices,
\[
 d-\alpha(G)\ \le\ \sum_{\{i,j\}\in E(G)}p_{ij}.
\]
If $F(y,t)$ has one entry
$(y_{b_i}t_{a_i}-y_{a_i}t_{b_i})/\beta_i$ per edge, with
$0<|\beta_i|\le B$, then
\[
 d-\alpha(G)\ \le\frac{B^2}{2}\|F|_{L\times L}\|_{\rm HS}^2.
\]
\end{lemma}
\begin{proof}
Sample a $d$-set $S$ with probability $|\det U_S|^2$, where $U_S$
consists of the rows indexed by $S$. The total mass is one by
Cauchy--Binet, including $d=0$. For a pair of independent rows change
the column basis unitarily so they are supported on the first two
positions. Expanding along them in every minor containing the pair
leaves a squared two-by-two determinant $p_{ij}$ times squared minors
of the remaining columns outside the pair. Those columns are still
orthonormal there. Their squared minors sum to one. A dependent pair
is never sampled together and has $p_{ij}=0$. Removing an endpoint
of each edge of $G[S]$ leaves at least $d-|E(G[S])|$ independent
vertices. Take expectations. Finally the squared norm of the
alternating form for an edge, summed over ordered basis pairs, is
$2p_{a_i b_i}/|\beta_i|^2$ by expansion.
\end{proof}

One nonsingular minor can certify an independent set in the exact
case. Here we need a bound on the \emph{number} of lost coordinates,
which is why the sum of squared minors is useful.

\subsection{A normalization chosen after the error is known}

Write the contractions of the graph and of $X$ as
\[
 T_G(y)=\binom{B(y)}{b(y)},\qquad
 X(y)=\binom{B(y)+E(y)}{b(y)+e(y)},\qquad
 \varepsilon^2=\|E\|_{\rm HS}^2+\|e\|_{\rm HS}^2.
\]
Thus $B(y)=\operatorname{diag}(g_i(y))$, $g_i(y)=y_{a_i}+y_{b_i}$,
and the $i$th entry of $b(y)$ is $y_{b_i}$.
For a probe $u$ with all $g_i(u)\ne0$ put
\[
 B_0=B(u),\quad v=b(u)B_0^{-1},\quad
 M_0(y)=B_0^{-1}B(y),\quad w_0(y)=b(y)-vB(y).
\]
In particular $w_{0,i}(y)=(u_{a_i}y_{b_i}-u_{b_i}y_{a_i})/g_i(u)$.
If the moduli of $u_j$ equal the colors, then
\begin{equation}\label{dist:basic}
 1\le |g_i(u)|\le 2q,\qquad
 \|B_0^{-1}\|_{\rm op}\le1,\qquad
 \|w_0:V\to\mathbb C^m\|_{\rm op}\le q\sqrt{2D}.
\end{equation}
The last inequality follows by squaring each entry and using the
degree bound. Although each $v_i$ is bounded by $q$, the norm of the
row can grow like $\sqrt m$. The following choice prevents this
growth from entering the error estimate.

\begin{lemma}[Choice of phases]\label{dist:phases}
There is a probe $u$ of the prescribed moduli for which, writing
$F=e-vE$,
\[
 \|E(u)\|_F\le H\varepsilon,\qquad
 \|F\|_{\rm HS}\le H\varepsilon,\qquad
 \|F(u)\|_2\le H\varepsilon.
\]
\end{lemma}
\begin{proof}
Let $u_j=c_j\xi_j$, where $c_j$ denotes the color in this proof and
the $\xi_j$ are independent uniform phases on the unit circle.
Then $\mathbb E\|E(u)\|_F^2\le q^2\|E\|_{\rm HS}^2$ and the same
estimate holds for $e$. The orientation ensures the absolutely
convergent series
\[
 v_i=\sum_{\ell\ge1}(-1)^{\ell-1}
     (c_{b_i}/c_{a_i})^\ell \xi_{b_i}^{\ell}\xi_{a_i}^{-\ell}.
\]
The characters in distinct entries are disjoint because the graph is
simple. Orthogonality and $|v_i|\le q$ give
$\mathbb E\|vE\|_{\rm HS}^2\le q^2\|E\|_{\rm HS}^2$.

For the evaluation $vE(u)$ the same phases occur twice. A term indexed
by $(i,\ell,j)$ has exponent vector
\[
 \ell(\mathbf e_{b_i}-\mathbf e_{a_i})+\mathbf e_j
\]
in the character lattice $\mathbb Z^n$. Each exponent has at most
$4D$ representations. Indeed $b_i$ must be among at most two positive
positions. For each such $b_i$ there are at most $D$ edges. Once the
edge is fixed the coordinate at $b_i$ determines $\ell$ up to the two
choices according as $j=b_i$ or not, and then $\mathbf e_j$ is
determined. Cauchy--Schwarz within each frequency and orthogonality
between frequencies give
\begin{align*}
 \mathbb E\|vE(u)\|_2^2
 &\le 4D \sum_{i,j} c_j^2\|E(e_j)_{i,*}\|_2^2
                      \sum_{\ell\ge1}(c_{b_i}/c_{a_i})^{2\ell}\\
 &\le 4D q^4\|E\|_{\rm HS}^2 .
\end{align*}
Here the inner sum equals $\mathbb E|v_i|^2$. One can first truncate
all series and then use uniform convergence. The expectation of the
sum of the three squared norms in the assertion is at most
$(5q^2+8Dq^4)\varepsilon^2\le H^2\varepsilon^2$, using
$\|x-y\|^2\le2\|x\|^2+2\|y\|^2$. Choose a point no larger than this
average.
\end{proof}

The probe is for the proof of separation. The reduction only orients
edges and writes the entries of $T_G$. It never evaluates these phases.

\subsection{Repairing a singular reference contraction}

Fix such a probe and write $h=H\varepsilon$. A large error may make
$B_0+E(u)$ singular. We allow a small number of extra simple tensors
in the comparison. A separate small-error argument avoids paying a
whole extra term when $h$ tends to zero.

\begin{lemma}\label{dist:repair}
There exists a tensor $\widetilde X$ with
$\rho(\widetilde X)\le \rho(X)+104h^2$
whose top reference block at $u$ is invertible. Its normalized matrices
$M,w$ as in the kernel argument satisfy
\[
 \|M-M_0\|_{\rm HS}\le 6h,\qquad
 \|w-w_0\|_{\rm HS}\le 6h .
\]
\end{lemma}
\begin{proof}
Choose the functional $\lambda(y)=u^*y/\|u\|^2$. We have
$\lambda(u)=1$ and $\|\lambda\|\le1$. Split
$E(u)=A+J$ by singular values, placing values strictly above $1/2$
in $J$. Thus $\|A\|_{\rm op}\le1/2$, $\|A\|_F\le h$ and
$\operatorname{rank}J\le4h^2$. Subtract $\lambda(y)J$ from the top
block. This costs at most $4h^2$ simple terms. The new error
$\widetilde E=E-\lambda J$ has Hilbert--Schmidt norm at most
$\varepsilon$, since $E-\lambda E(u)$ vanishes on $u$ and the two
singular parts of $E(u)$ are orthogonal. The new reference block
$B_0+A$ has inverse of norm at most two. Hence
\[
 M-M_0=(B_0+A)^{-1}\big(\widetilde E-A M_0\big).
\]
Since each diagonal form of $M_0$ has norm at most $\sqrt2$,
$\|AM_0\|_{\rm HS}\le\sqrt2\|A\|_F$. This proves the first estimate.

If $h\ge1/10$, subtract from the bottom row the single simple term
\[
 \lambda(y)\big(b(u)+e(u)-v(B_0+A)\big).
\]
It costs at most $100h^2$ in the rank budget. The normalized bottom
row now equals
\[
 b+e-v(B+\widetilde E)-\lambda\big(b(u)+e(u)-v(B_0+A)\big)
  = w_0+F-\lambda F(u).
\]
The terms involving $vJ$ cancel. Orthogonal projection in the input
variable bounds the error by $h$.

If $h<1/10$, then $J=0$ and we leave the tensor unchanged. In this
case
\[
 w-w_0=F-F(u)M,\qquad
 \|F(u)M\|_{\rm HS}\le \|F(u)\|_2(\sqrt2+6h).
\]
The diagonal estimate was used again for $M_0$. This gives the asserted
bound and handles $h=0$ as well.
\end{proof}

\subsection{Counting the missing terms}

\begin{proof}[Proof of Theorem~\ref{dist:profile}]
Write $r'=\rho(\widetilde X)$. Its reference matrix has rank $m$, so
$r'\ge m$. By Theorem~\ref{pen:kernel}, there is a space of codimension
at most $r'-m$ on which $w(y)M(t)-w(t)M(y)$ vanishes. If the
codimension allowance exceeds $n$, use the zero space.

Regard $w-w_0$ as a map $V\to\mathbb C^m$. Its right singular vectors
with singular values above one span a space of dimension at most
$36h^2$. Intersect the preceding space with their orthogonal complement
and call the result $L$. Thus
\begin{align*}
 d=\dim L&\ge n-(r'-m)-36h^2,\\
 \|w|_L\|_{\rm op}&\le q\sqrt{2D}+1=:P .
\end{align*}
We bound the bilinear error on $L\times L$. Before antisymmetrization,
write
\[
 w(y)M(t)-w_0(y)M_0(t)
 =(w-w_0)(y)M_0(t)+w(y)(M-M_0)(t).
\]
The first term has Hilbert--Schmidt norm at most $6\sqrt2 h$ by the
diagonal estimate. For the second, fix a unit basis vector $t$ and
sum over an orthonormal basis $y$ of $L$. Applied to each column of
$(M-M_0)(t)$, the squared norm bound for this sum is $P^2$ times the
squared column norm. This uses the ordinary transpose of the linear
map for $w|_L$, which has the same operator norm even over $\mathbb C$.
Summation over $t$ gives the bound $6Ph$. This restriction of the
operator norm is important when many terms are lost.

After antisymmetrization the perturbed expression vanishes. Hence
\[
 \|(w_0(y)M_0(t)-w_0(t)M_0(y))|_{L\times L}\|_{\rm HS}
 \le 12(\sqrt2+P)h.
\]
The $i$th entry of this expression is the edge determinant divided by
$g_i(u)$. Apply Lemma~\ref{dist:dpp} with $B=2q$. We obtain
\[
 r_G-\rho(X)
 \le 140h^2+288q^2(\sqrt2+P)^2 h^2
 \le K_D\varepsilon^2,
\]
using $r_G=m+n-\alpha(G)$ and $q\ge2$.

For the upper bound in~\eqref{dist:sandwich}, if $s\le m$ erase any
$s$ third-mode slices. The remaining graph has cover number at most
$\tau(G)$, and zero extension preserves the upper bound from its cover
decomposition. Exactly $3s$ ones have disappeared. If $s>m$, erase the
whole tensor, at squared cost $3m$. This proves both assertions.
\end{proof}

\subsection{Approximation by a sum of prescribed length}

For a nonzero tensor $T$ define
\[
 \rho_\theta(T)=\min\{\rho(X):\|X-T\|_F\le\theta\|T\|_F\}.
\]
One can use ordinary rank, cactus rank or border rank in this definition
as well. The minimum of the set of integer values exists in each case.
We never require a closest minimizer for ordinary tensor rank.

\begin{corollary}\label{dist:relative}
On the oriented inputs of Theorem~\ref{dist:profile}, for each of the
four choices of rank the least value at relative tolerance $\theta$
belongs to
\[
 [\,r_G-3K_Dm\theta^2,\ r_G\,].
\]
For $0\le\theta\le1$ it is at most $r_G-\lfloor m\theta^2\rfloor$.
\end{corollary}
\begin{proof}
The squared norm of the graph tensor is $3m$. Apply the two bounds of
Theorem~\ref{dist:profile}, using the explicit slice deletion for the
upper bound.
\end{proof}

\begin{theorem}[A fixed relative error and a fixed factor]\label{dist:hard}
For every rational $1<\gamma<250/249$ there is a fixed rational
$\theta>0$ for which it is NP-hard, on binary tensors and a supplied $r$,
to distinguish
\[
 R(T)\le r
 \qquad\text{from}\qquad
 \rho(X)>\gamma r\ \text{ for every }\
        \|X-T\|_F\le\theta\|T\|_F .
\]
The same promise works simultaneously for all four minimum rank
values at that tolerance.
\end{theorem}
\begin{proof}
Choose $\gamma'$ rational strictly between $\gamma$ and $250/249$.
Use the degree-four construction of Section~\ref{red:section} with
gap $\gamma'$ and the orientation of Theorem~\ref{dist:profile}.
It has $m\le r$. The orientation changes neither the entry count nor
the graph formula. Take any positive rational $\theta$ with
$3K_4\theta^2<\gamma'-\gamma$. In the negative case
\[
 \rho(X)\ge r_G-3K_4m\theta^2
 >\gamma' r-(\gamma'-\gamma)r=\gamma r.
\]
In the positive case take $X=T$. No numerical data about $X$ are part
of the reduction.
\end{proof}

In particular the separation allows errors distributed throughout the
ambient array. A promise of small error on each of the original ones
alone would leave the other entries uncontrolled and is a different
question.

\section{Removing the orientation requirement in the distance bound}
\label{sec:orientation}

An orientation used for spectral control need not come from a decreasing
color order. In particular a balanced orientation of a regular graph
with edges always has a directed cycle. We show that the distance
estimate itself survives an arbitrary orientation, with a larger
constant. This lets one keep the spectral conclusions of
Proposition~\ref{red:grams} on the very inputs for which the
Frobenius gap is asserted.

\begin{theorem}\label{orient:any}
For every fixed $D\ge1$ there is a finite constant $K'_D$ such that
for every ordered choice of the endpoints of every simple graph of
maximum degree at most $D$,
\[
 m+\tau(G)-\underline{\operatorname{cR}}(X)
        \le K'_D\|X-T_G\|_F^2 .
\]
In particular the balanced instances of Theorem~\ref{red:explicit}
also admit the relative-error conclusion of Theorem~\ref{dist:hard}.
\end{theorem}

The difficulty is the row $v=b(u)B(u)^{-1}$. Independent uniform
phases with distinct radii give $\mathbb E v_i=1$ on every edge where
the head has larger radius than the tail. A common mean on many edges
can cost a factor growing with $m$ in the estimate for $vE$. We will
choose correlated probes with centered entries $v_i$. The correlations
extend only a bounded distance in the original graph.

\subsection{A distribution of probes}

Color vertices so that vertices at distance one, two or three have
distinct colors. A greedy coloring uses at most
$C=1+D+D^2+D^3$ colors, taken to be the integers starting at one.
Write $c_x$ for the color of $x$. Attach independent fair bits to
the edges. Select an edge if its bit is one and all other bits on
edges meeting it are zero. The selected edges form a matching.
For edge $i$ its probability $p_i$ of selection satisfies
\[
 p_*=2^{-2D}\le p_i\le1/2 ,
\]
since at most $2D-1$ prescribed bits are involved. Put $\delta=p_*$.

Condition on the matching. Each unmatched vertex is its own group.
Each matched pair forms a group whose representative is the head $b$
of that edge. Give every vertex $x$ an independent uniform unit phase
$\xi_x$, independent also of the bits, and use just the phases at
group representatives. An unmatched vertex has $u_x=c_x\xi_x$.
On a selected edge $(a,b)$ put
\begin{equation}\label{orient:choice}
 u_b=c_b\xi_b,\qquad u_a=\sigma_i(c_b+\delta)\xi_b,
\end{equation}
where the sign $\sigma_i$ is sampled independently for each edge
with a bias to be specified. These choices give
\[
 1\le |u_x|\le C+1,\qquad \delta\le |u_a+u_b|\le 2(C+1)
 \quad\text{on every edge}.
\]
Indeed on a nonselected edge the two groups differ by simplicity of
the graph. Their representatives are at distance at most three,
so the base colors differ by at least one. The two moduli differ by
at least $1-\delta$.

On an edge $i$ that was not selected, conditional on the matching
and all signs, the two phases are independent and uniform.
The conditional mean of $v_i=u_b/(u_a+u_b)$ is zero if the tail's
group has higher color and one otherwise. This follows by the
geometric series of Lemma~\ref{dist:phases}, using $1-v_i$ in
the opposite ordering. These comparisons depend only on the matching.
Let $\mu_i$ be the probability that edge $i$ is not selected
and its head's group has higher color. On a selected edge the possible
values of $v_i$ are
\[
 -c_b/\delta\quad\text{and}\quad c_b/(2c_b+\delta).
\]
Their interval contains $-\mu_i/p_i$ since $c_b\ge1$ and
$\delta\le p_i$. Fix the probability of each sign in
\eqref{orient:choice} so that the conditional mean has this prescribed
value. The sign laws are fixed constants for the given graph. They
do not depend on the bits sampled in any trial. It follows that
\begin{equation}\label{orient:center}
 \mathbb E v_i=0,\qquad \mathbb E u_j=0,\qquad
 \mathbb E(v_i u_j)=0
\end{equation}
for every edge and vertex. The last two identities follow by
multiplying all phases by the same unit scalar. The laws are invariant,
the $v_i$ are unchanged, and the $u_j$ acquire that scalar.

\subsection{Two estimates with local dependence}

Index the random variables $v_i,u_j$ by the disjoint union of edges
and vertices. For each index list all independent primitive random
choices that could affect it, regardless of the outcome. For $u_j$
these are the phases of $j$ and its neighbors, signs on incident edges
and bits on edges incident to $j$ or to its neighbors. For $v_i$
take the union for the two endpoints. Declare two indices related if
their lists meet, including each index itself. Collections with no
relations between them are independent.

Let $L_0$ bound the number of indices related to a given index. We can
take
\[
 L_0=2(D+1)\sum_{a=0}^{6}(D+1)^a .
\]
Indeed every primitive choice in a list is at distance at most two
from an endpoint, counting both endpoints of an edge choice. If two
lists meet there is a pair of endpoints at distance at most six.
Count vertices in these balls and then vertices and edges incident to
them. Use $M_*=(C+1)/\delta$ as a simultaneous bound on the moduli
of $u_j,v_i$.

\begin{lemma}\label{orient:variance}
For deterministic arrays $x_i,y_j,z_{ij}$ taking values in any
finite-dimensional complex Hilbert space,
\begin{align*}
 \mathbb E\left\|\sum_i v_i x_i\right\|^2
  &\le L_0 M_*^2\sum_i\|x_i\|^2,\\
 \mathbb E\left\|\sum_j u_j y_j\right\|^2
  &\le L_0 M_*^2\sum_j\|y_j\|^2,\\
 \mathbb E\left\|\sum_{i,j}v_i u_j z_{ij}\right\|^2
  &\le 4L_0^6 M_*^4\sum_{i,j}\|z_{ij}\|^2 .
\end{align*}
\end{lemma}
\begin{proof}
For the first two bounds the matrix of second moments is zero
off the relation by independence and centering. Its absolute row
sums are bounded by $L_0 M_*^2$. Expanding the squared norm and using
$2|\langle x,y\rangle|\le\|x\|^2+\|y\|^2$ proves the estimates.

For the last bound, fix $(i,j)$ and consider a nonzero moment
$\mathbb E[v_i u_j\overline{v_{i'}u_{j'}}]$. On the four positions
draw edges for related indices, so equal indices in different
positions are connected. Any component consisting entirely of the
last two positions gives zero, by independence from the others
and~\eqref{orient:center}. This includes a singleton component.
Thus each of $i',j'$ has a path of length at most three to $i$ or
$j$. There are at most $2L_0^3$ choices for each by reflexivity of
the relation. Hence the matrix of second moments has absolute row
sums bounded by $4L_0^6 M_*^4$. Apply the same expansion as before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orient:any}]
Write $Q=C+1$, $R_0=L_0 M_*^2$, $R_1=4L_0^6M_*^4$ and choose
$H'=\sqrt{1+5R_0+2R_1}$. Apply Lemma~\ref{orient:variance} to
$E(u)$ and $e(u)$, to the coefficient array of $vE$, and to
$vE(u)$ with $z_{ij}$ the $i$th row of $E(e_j)$. The sum of the
squared norms of the $z_{ij}$ is exactly $\|E\|_{\rm HS}^2$.
Thus the expected sum of the three squared quantities of
Lemma~\ref{dist:phases} is at most
$(H')^2\varepsilon^2$. Fix such a probe and put $h=H'\varepsilon$.
The inverse bound is now $\delta^{-1}$, the diagonal forms of $M_0$
have norms at most $\sqrt2/\delta$, and
$\|w_0\|_{\rm op}\le Q\sqrt{2D}/\delta$.

Here are the changed constants in the repair argument. Trim the
singular values of $E(u)$ above $\delta/2$, at cost at most
$4h^2/\delta^2$ terms. The inverse has norm at most $2/\delta$,
so the normalized top error is at most $Ah$ in Hilbert--Schmidt
norm, where $A=(2/\delta)(1+\sqrt2/\delta)$. If
$h\ge\delta/10$ include the bottom correction at cost at most
$100h^2/\delta^2$. The same cancellation gives bottom error at most
$h$. Otherwise the top trim was empty and the bound on bottom error
is $(1+\sqrt2/\delta+A\delta/10)h$. Set
$B=1+\sqrt2/\delta+A$. The two errors are thus bounded by $Ah,Bh$.

Intersect the common subspace with the subspace on which the bottom
error has operator norm at most one, losing at most $B^2h^2$
dimensions. The operator norm there of the normalized bottom row
is at most $P'=1+Q\sqrt{2D}/\delta$. The skew norm estimate in the
proof of Theorem~\ref{dist:profile} becomes
$2(\sqrt2 B/\delta+P'A)h$. With denominator bound $2Q$,
Lemma~\ref{dist:dpp} proves the claim with
\[
 K'_D=(H')^2\left(104/\delta^2+B^2+
                  8Q^2(\sqrt2 B/\delta+P'A)^2\right).
\]
Use this constant in the proof of Theorem~\ref{dist:hard} to obtain
the assertion for balanced orientations.
\end{proof}

The matching in this proof need not contain many edges in a particular
trial. Its role is to make every edge eligible for a local adjustment
with probability bounded away from zero. The algorithmic recovery at
fixed relative error in Section~\ref{ext:frob} uses the simpler
decreasing orientation, where the required finite probability space
has a direct description.

\section{Reading a cover from an approximate decomposition}\label{sec:decode}

We now change the input to the recovery problem. A list of simple
tensors is given, perhaps with severe cancellations. No term is assumed
to have bounded norm or to resemble a term in the cover construction.
We want a cover whose size is controlled by the \emph{length} of
this list and the error of its sum. This separates the information
provided by a list from the information provided only by its length.

We give first a uniform bound valid at every degree and every edge
orientation. We then give a test which can tolerate much larger errors
in certain entries. Both use the all-ones probe. A later algorithm in
Section~\ref{ext:source} works even without access to a list if one has
additional data on the origin of the tensor.

\begin{theorem}[Entrywise separation and recovery]\label{rob:graph}
Let $G$ be a simple graph with $m\ge1$ edges on $n$ vertices, and
let $X$ be any complex tensor satisfying
\begin{equation}\label{rob:ball}
 \max_{i,j,k}|X_{ijk}-(T_G)_{ijk}|\le\frac1{100nm}.
\end{equation}
Then $\underline{\operatorname{cR}}(X)\ge m+\tau(G)$.
If $X$ is given as a list of $s$ simple tensors with coordinates
in $\mathbb Q(\mathrm i)$, a vertex cover of size at most $s-m$
can be found deterministically in time polynomial in the explicit
input size, including the bit lengths of the coordinates.
\end{theorem}

\subsection{A local error certificate}

For this section use $u=(1,\ldots,1)$ and suppose the top block
of $X(u)$ is invertible. Write $M,w$ for its normalized blocks and
put $A_X(y,t)=w(y)M(t)-w(t)M(y)$. Denote the standard probes by
$e_j^*$. For each edge define a computable discrepancy
\[
 \Delta_i=\sum_{j,k=1}^n
 \left|(A_X-A_{T_G})(e_j^*,e_k^*)_i\right| .
\]
In particular, for all $y,t$ the $i$th error is bounded by
$\Delta_i\|y\|_\infty\|t\|_\infty$. One can also use any smaller
certified upper bound for this bilinear norm. In exact computations
over the Gaussian rationals we may replace every absolute value
inside the sum by the sum of the absolute real and imaginary parts
to obtain an efficiently comparable rational bound. Denote the
chosen bounds by $\widehat\Delta_i$.

\begin{proposition}\label{rob:bad}
For $c\ge1$ let $B_c$ consist of the edges with
$\widehat\Delta_i\ge1/(2c^2)$. Then
\[
 \underline{\operatorname{cR}}(X)\ge m+\tau(G-B_1),
\]
where edge deletion retains all vertices. A subspace $L$ of
codimension $k$ on which $A_X$ vanishes supplies a cover of
$G-B_c$ of size $k$ from any basis matrix of $L$ normalized to have
identity pivot rows and maximum entry modulus at most $c$.
\end{proposition}
\begin{proof}
Write $d=\dim L$. If a surviving edge $i$ has both endpoints among
the pivots, choose for $y,t$ the corresponding two columns. Their
norms are at most $c$ and their restrictions to the endpoint pair
form an identity matrix in the appropriate order. By
\eqref{pen:edgeform} the modulus of $A_{T_G}(y,t)_i$ is $1/2$.
Its error is strictly less than $1/2$, contradicting $A_X(y,t)_i=0$.
The complement of the pivots therefore works.

For the numerical inequality use Theorem~\ref{pen:kernel} with
$k=\underline{\operatorname{cR}}(X)-m\ge0$. If $k\ge n$ the bound
is immediate. Otherwise choose $n-k$ columns spanning a solution
space of that dimension. Select the row minor of maximum absolute
determinant and multiply on the right by its inverse. Every entry
of this normalized matrix has modulus at most one by the formula
for replacing one row of a determinant. Apply the preceding argument
with $c=1$.
\end{proof}

The loss here can be much smaller than the number of affected edges.
A cover of $G-B_c$ can be extended by a cover of the graph with edge
set $B_c$. For instance, if all failed tests involve the same vertex,
one more vertex suffices. More generally take a maximal matching of
the failed edges and add its endpoints. These cover every failed edge
since a disjoint edge could otherwise be added. Their number is at
most twice the minimum number needed to cover the failed subgraph.
One may omit all failed edges already covered before performing this
step.

\begin{example}[Perturbations of arbitrary size]
Add to column $i$ a multiple of $g_i\otimes z$, with a different
scalar for each $i$. This changes the bottom row $b(y)$ by $aB(y)$
for a constant row $a$. Its effect on $w(y)$ cancels exactly, so
all discrepancies are zero. This cancellation is also valid for a
nondiagonal top block. In contrast, replacing $h_i$ by $g_i$ just
on one edge removes its alternating form. The other forms remain
unchanged and the certificate loses only that edge. In this latter
case the exact answer is $m+\tau(G-\{i\})$ by using one simple term
in the changed column and a cover of the remaining graph.
\end{example}

\subsection{Obtaining the subspace from a supplied list}

One detail in an exact implementation is that a summand's first
factor can vanish at the reference probe. We can account for every
such term without changing the probe or taking any limits.

\begin{lemma}\label{rob:list}
Suppose the given sum of length $s$ has invertible top block at $u$.
There is a subspace $L$ of codimension at most $s-m$ on which $A_X$
vanishes, computable using linear algebra over the field of the list
and $u$.
\end{lemma}
\begin{proof}
Remove the $a$ summands whose first linear forms vanish at $u$.
The other $b=s-a$ terms still give the same reference contraction,
so $b\ge m$. On the intersection of the kernels of the $a$ removed
forms, all contractions of the remaining sum and the full sum
agree. As their reference contractions agree too, this statement
holds after normalization.

For the remaining terms let the diagonal entries of $D(y)$ be
the ratios of their first forms at $y$ and $u$. Multiply the second
factors by the denominator evaluations and apply the normalizing
row operation, obtaining the columns of $\binom{P}{p}$. Use the third
factors as rows of $Q$. Then $PQ=I_m$, $pQ=0$. Solve
\[
 pD(y)(I_b-QP)=0
\]
together with the $a$ kernel equations. The first set costs at most
$b-m$ independent conditions since $I_b-QP$ has that rank. The
calculation in Theorem~\ref{pen:kernel} gives the skew identity for
the remaining sum, hence for the full sum on the intersection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rob:graph}]
The norm calculation of Lemma~\ref{ext:errors} below uses only the
entry hypothesis, no assumption about a source or a decomposition.
It gives invertibility and the uniform bound $12/100<1/8$ on the
modulus of each skew error for unit inputs in maximum norm. Thus
$B_2$ and $B_1$ are empty when this estimate is used as certificate.
Proposition~\ref{rob:bad} gives the lower bound.

For recovery compute the basis in Lemma~\ref{rob:list}. Pick any
invertible maximal row minor by elimination, and exchange one row
whenever the modulus of its determinant increases by a factor greater
than two. At termination all entries after normalization have modulus
at most two by row replacement. If the dimension is zero simply
take the full cover. Otherwise take the complement of the final
pivots. Proposition~\ref{rob:bad} proves the required size bound.

To check the running time, clearing common rational denominators
costs at most the sum of their bit lengths. Minors of an integer
matrix of order at most $b'$ and entry moduli at most $M'$ have
moduli bounded by $b'!(M'+1)^{b'}$, also for Gaussian integers.
Nonzero Gaussian integers have modulus at least one. The matrices
defining the basis require a constant number of stages of inversions,
products and linear solves. Their bit sizes are polynomial by these
minor bounds, using ratios of minors for elimination. The pivot search
works with the original basis matrix, so the ratio of its largest to
smallest nonzero absolute maximal minor has polynomial logarithm.
Each step more than doubles a nonzero determinant modulus and tests
at most $n^2$ candidates by exact squared modulus comparisons. This
proves the claimed polynomial bound.
\end{proof}

\subsection{Consequences for approximation certificates}

Suppose a procedure, on graph tensors, returns a list whose sum meets
\eqref{rob:ball} and whose length satisfies
\[
 s\le (1+\delta)(m+\tau(G)).
\]
If the list is explicit over the Gaussian rationals, we can convert it
to a cover of size at most
\[
 \tau(G)+\delta(m+\tau(G)).
\]
At maximum degree $D$, each edge touches a covered vertex and each
covered vertex accounts for at most $D$ edges. Hence $m\le D\tau(G)$
and the factor on the cover is at most $1+(D+1)\delta$. The same
additive conversion holds for an upper estimate of the rank by
subtraction of $m$, but an estimate alone supplies no pivot set.
This is one reason for distinguishing approximation of a number from
the production of factors.

Conversely, given any cover of size $k$, the formulas in
Theorem~\ref{pen:graph} give at most $m+k$ summands with zero error.
Thus for this family there is a lossless additive conversion between
the two types of witnesses at tolerance~\eqref{rob:ball}. For example
a list of length $m+\tau(G)+a$ yields a cover using at most $a$ extra
vertices. Each entry of the list can be much larger than the tensor
itself. The estimate concerns the error after summation, with bit
lengths of the factors included in computational cost.

The argument has a useful version with partially corrupted data.
Suppose the list meets the local tests with $c=2$ outside a specified
edge set $B$. Extend the pivot cover by a cover of $B$ of size $t$.
Then $s-m+t$ is an upper bound on the size of the cover returned.
Given a promise $\tau(G)\le k$ or $\tau(G)>k+\ell$, any such witness
with $s\le m+k$ and $t\le\ell$ certifies the first alternative.
The use of the strict inequality in the second alternative is
essential when the bounds are integral.

\section{Extraction from a source at the flattening bound}
\label{ext:source}

The threshold in the graph reduction may exceed every flattening rank. There is a
natural way one might try to remove it. Construct a larger tensor $U$
having largest flattening rank $r=m+k$, arrange that $U$ has rank $r$
when a cover of size $k$ exists, and exhibit maps taking $U$ to $T_G$.
Monotonicity and Theorem~\ref{pen:graph} would then carry the lower
bound on negative instances. Even a degeneration in place of a
restriction would suffice for this argument.

There is a difficulty with the positive instances alone. The maps and
the entries of $U$ already give enough information to \emph{find} the
cover in polynomial time. This remains true when $U$ has only a
scheme of length $r$ witnessing its cactus rank. Neither a
decomposition nor equations for the scheme need be given. We first
state a quantitative version for graphs and then develop the linear
algebra that permits the recovery.

\subsection{Input and guarantee}

Write $a_i=a(i)$, $b_i=b(i)$ for the oriented endpoints and $V_1,V_2,V_3$ for the three source spaces with their specified
bases. The output spaces are $A,B,C$ of dimensions $n,m+1,m$ from
the graph construction. We refer to their modes, in this order, as
the variable, row and column modes. The input contains
\begin{itemize}
\item a simple graph $G$ with $m\geq 1$ edges on $n$ vertices,
including the order and orientation of the edges,
\item a rational three-way tensor $U$ in the source spaces, and
\item three linear maps $D_i(z)$ from the respective source spaces to
the corresponding output spaces, with entries in $K=\mathbb Q(z)$.
\end{itemize}
The variable $z$ in the maps is an indeterminate. The distinguished
last row of the graph tensor will be called the bottom row throughout
this part of the paper. The data are explicit arrays. Univariate
polynomials are specified by dense lists of rational coefficients and
a rational function by a numerator and a nonzero denominator. Bit
lengths count throughout. We set
\[
 T(z)=(D_1(z)\otimes D_2(z)\otimes D_3(z))U .
\]
When we refer to $T(0)$ we require all entries of $T(z)$ to be
regular at zero. This condition permits poles in each of the maps.
Constant maps give the case of a restriction.

We use the cactus rank of Definition~\ref{pen:four}.
The distinction between the span of an actual finite scheme
and a limit of such spans will be important.

\begin{theorem}[Finding a vertex cover without finding a decomposition]
\label{ext:main}
Let $r=m+k$ be the largest flattening rank of $U$, with $k\geq 0$.
There is a deterministic polynomial-time algorithm which returns
a verified cover of $G$ of size at most $k$ or reports failure.
The following two conditions together guarantee success.
\begin{enumerate}
\item the complex cactus rank of $U$ is $r$,
\item $T(z)$ is regular at zero and
\begin{equation}\label{ext:tolerance}
  \max_{a,b,c}|(T(0)-T_G)_{abc}|\leq \frac{1}{100nm}.
\end{equation}
\end{enumerate}
In particular, ordinary complex rank $r$ suffices in the first
condition. Any one mode of flattening rank $r$ may be used.
\end{theorem}

The size of the recovered cover can be strictly smaller than $k$.
If $k\geq n$, one may return all vertices immediately. We will
generally have $0\leq k<n$. There is no promised relation between
the largest flattening ranks of $U$ and $T(0)$ other than those
forced by the maps. In particular the latter rank may drop.

The proof proceeds by exhibiting a large subspace of the variable
space of the pencil, found by solving linear equations over $K$.
This is where it matters which flattening of $U$ supplies the bound.
At the end we specialize the subspace and select independent vertex
coordinates, using a well-conditioned choice of coordinates for
the perturbed problem. One auxiliary device simplifies all three
cases. We may change a map in high powers of $z$ before solving the
linear equations. Those changes leave $T(0)$ intact and make certain
inverses exist in a finite algebra that the algorithm never computes.

\subsection{A finite algebra behind the slice space}

For context, the characterization of cactus rank using restrictions
of multiplication tensors is given by Jagie{\l}{\l}a and Jelisiejew
\cite[Theorem~1.5 and Corollary~4.11]{pen:apolar}. We give the particular
argument needed here, including what equality with a flattening
means for a \emph{projected} space of slices. All vector space duals
in this argument are linear duals, without complex conjugation.

\begin{lemma}[Full access to functionals]\label{ext:functionals}
Suppose a flattening of $U$ in mode $i$ has rank $r$ and a finite
scheme of length at most $r$ spans $[U]$ in the Segre embedding.
There are a commutative unital $\mathbb C$-algebra $H$ of dimension
$r$, three lists of elements $(a_j),(b_l),(c_s)$ of $H$, indexed by
the bases of $V_1,V_2,V_3$, respectively, and a linear functional
$\lambda$ on $H$ such that
\begin{equation}\label{ext:rep}
 U_{jls}=\lambda(a_j b_l c_s).
\end{equation}
Every list has nonzero image as a vector in each residue field of
$H$. If $i=1$, the slice space in mode $1$ is
\begin{equation}\label{ext:Wraw}
 \big\{(\varphi(b_l c_s))_{l,s}:\varphi\in H^*\big\},
\end{equation}
and the analogous descriptions hold for $i=2,3$ by permutation.
After applying arbitrary maps in the other two modes, replace the
corresponding lists by their images under the maps in this formula.
This conclusion holds also over the scalar extension to $\mathbb C(z)$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{pen:algebra} to $U$ and take $H$ to be
the coordinate ring of the scheme. Evaluating the three linear
maps of that lemma on the respective dual bases gives our lists
and \eqref{ext:rep}. In the construction a linear combination of
each list is $1$, giving the residue assertion.

For $i=1$, the flattening factors through
\[
 V_1^*\longrightarrow H^*
    \longrightarrow V_2\otimes V_3,\qquad
 x\longmapsto\big[h\mapsto\lambda\big((\textstyle\sum_j x_j a_j)h\big)\big],
 \quad
 \varphi\longmapsto(\varphi(b_l c_s))_{l,s}.
\]
The rank is $r$ while $\dim H\leq r$. Consequently $\dim H=r$,
the first map is onto and the second is injective. In particular
\eqref{ext:Wraw} holds. Applying the two maps to those slices
acts by the indicated linear combinations on the lists. The second
arrow can now have a kernel, but the functionals in its domain still
range over the whole dual. The same factorization works in each
mode. Scalar extension preserves the ranks used in the argument.
\end{proof}

This proof also shows that cactus rank bounds every flattening
rank from above. Ordinary rank bounds cactus rank from above by taking
a finite reduced set of simple points, so the ordinary rank case
of Theorem~\ref{ext:main} follows from the scheme case. When an
ordinary decomposition of length $r$ exists, one can take $H=\mathbb
C^r$ with coordinatewise multiplication and use the decomposition
itself in \eqref{ext:rep}. In this case \eqref{ext:Wraw} says precisely
that the projected slice space is spanned by the projected simple
matrices. The proof for a general $H$ will use multiplication in
the algebra in place of scaling each such matrix separately.

\begin{example}[Why the extension can matter]\label{ext:dual}
Let $H=\mathbb C[\epsilon]/(\epsilon^2)$, take the list
$(1,\epsilon)$ in all three modes and let $\lambda$ extract the
coefficient of $\epsilon$. Then
\[
 U=e_2\otimes e_1\otimes e_1+e_1\otimes e_2\otimes e_1
        +e_1\otimes e_1\otimes e_2 .
\]
The three lists define the length-two scheme parametrized by
$([1:\epsilon],[1:\epsilon],[1:\epsilon])$. It is isomorphic to
$\operatorname{Spec}H$ since even the first affine coordinate
generates $H$. A linear equation on this scheme kills the
coefficient of $\epsilon$, so its span contains $[U]$. The
flattenings have rank two, yet the matrices in a slice space have form
\[
 \begin{pmatrix}x&y\\y&0\end{pmatrix}.
\]
Their determinant is $-y^2$. The simple matrices in the space span
only a line, precluding ordinary rank two. This example shows
why replacing a length-$r$ scheme by a list of $r$ simple matrices
in the argument would discard cases covered by the theorem.
\end{example}

\subsection{High-order changes with prescribed specialization}
\label{ext:generic}

Write $\mathcal H=H\otimes_{\mathbb C}\mathbb C(z)$ and take its
dual over $\mathbb C(z)$. All use of $\mathcal H$ is confined to the
proof of correctness. The actual algorithm will work over $K$.
An element of $\mathcal H$ is a unit if it is nonzero under every
residue map of $H$ extended to $\mathbb C(z)$. Here is an elementary
verification. The commuting multiplication operators of a basis of
$H$ are simultaneously upper triangular over $\mathbb C$. Indeed,
one finds a common eigenvector by successively restricting to
eigenspaces, then uses induction on the quotient by the common line.
Each diagonal position gives a unital algebra homomorphism
$H\to\mathbb C$, hence a residue map. The triangular form persists
after extension, so the stated test guarantees that multiplication
by the element is invertible. Applying the inverse to $1$ gives a
multiplicative inverse.

A projection may send all entries of a list to zero at a support
point. Even when this does not happen, evaluating its image at a
fixed test vector might give zero there. The following construction
avoids both problems for the list that will be divided by. Write
$u=(1,\ldots,1)^{\mathsf T}$ throughout.

\begin{lemma}[Preserving the limit]\label{ext:perturb}
Choose one of the three maps $D$ with $p$ source coordinates.
Let $\xi$ be any nonzero constant rational row of the appropriate
output length. There is a polynomial-time modification of one row
of $D$ with the following properties.
\begin{enumerate}
\item The change in the entire tensor $T(z)$ is regular and vanishes
at zero.
\item For every nonzero constant complex column $q$ of length $p$,
the rational function $\xi D_{\mathrm{new}}(z)q$ is nonzero.
\end{enumerate}
The modification needs neither $q$ nor a list of candidate columns.
\end{lemma}

\begin{proof}
Take a common polynomial denominator $d(z)\ne 0$ for the entries of
$D$, and let $N$ bound the degrees of all entries of $dD$.
Let $P$ bound the sum of the maximum pole orders at zero of the
two other maps, counting a regular map as having pole order zero.
Take $M> \max(N,P)$ and choose a row index $h$ with $\xi_h\ne 0$.
Add $z^{M+j}$ to entry $(h,j)$ for $1\leq j\leq p$. The change in
every tensor entry has order at least $M+1-P>0$. For nonzero $q$
the added part of $d\,\xi Dq$ is
\[
 d(z)\xi_h z^M\sum_{j=1}^p q_j z^j .
\]
It is nonzero and all of its terms have degree $>N$. Thus it
cannot cancel against the old part. One may take $d$ to be the
product of the denominators and $M=1+\max(N,P)$.
\end{proof}

In the row and column cases, apply Lemma~\ref{ext:perturb} to
$D_1$ with $\xi=u^{\mathsf T}$. The resulting list in $\mathcal H$
will be denoted by $(a'_j)_{j=1}^n$. The element
\[
 \alpha(u)=\sum_{j=1}^n u_j a'_j
\]
is a unit, because the original list has nonzero residue vector
at every support point. In the variable case, apply the lemma
to $D_2$, taking $\xi$ to select its bottom row. Then the bottom
coordinate of the projected second list is a unit. We use $D_i$
and $T$ again for the changed maps and tensor. Only one of the
modifications is made on any run.

\subsection{An accessible space and a target identity}

Having chosen a mode $i$ of flattening rank $r$, apply the two
other maps and take all slices in mode $i$. Denote their $K$-linear
span by $W$ and let $d_W=\dim_K W\leq r$. This is computed by
ordinary elimination. Slices of the mapped tensor $T(z)$ in mode
$i$ belong to $W$ since $D_i$ takes linear combinations of the
original slices. The first $m$ rows and the bottom row of its
variable contraction are denoted by $B(y)$ and $b(y)$. Provided
$B(u)$ is invertible at zero, use the normalization
\begin{equation}\label{ext:normalize}
 \begin{pmatrix}M(y)\\ w(y)\end{pmatrix}
 =
 \begin{pmatrix}B(u)^{-1}&0\\-b(u)B(u)^{-1}&1\end{pmatrix}
 \begin{pmatrix} B(y)\\ b(y)\end{pmatrix}.
\end{equation}
Then $M(u)=I_m$ and $w(u)=0$. The normalizing matrix is regular
and invertible at zero. For $T(0)=T_G$ one has $B(u)|_{z=0}=2I_m$.
Invertibility in the perturbed case will follow from
Lemma~\ref{ext:errors}. A failed invertibility check can always
be handled by reporting failure.

In the variable and column cases apply the same row operations to
the whole of $W$ and keep the notation $W$. In the row case the
operations only recombine the rows of the mapped tensor and $W$ is
unchanged. In every case $W$ contains all slices of the normalized
tensor in the chosen mode. Formula~\eqref{ext:Wraw} and its
permutations describe the extended space after these operations.

We seek $L\subseteq K^n$ of codimension at most $k$, and a row
$v\in K^{1\times m}$ regular and zero at $z=0$, such that
\begin{equation}\label{ext:identity}
 \begin{aligned}
 w_*(y)&=w(y)+vM(y),\\
 w_*(y) M(t)&=w_*(t)M(y)\qquad(y,t\in L).
 \end{aligned}
\end{equation}
The identity is bilinear in $y,t$. With $L$ given, it is readily
checked on pairs of basis columns. The problem of selecting a
large subspace subject to an alternating identity can be difficult.
We next reduce that selection to a single linear system or kernel
calculation in each mode. No iteration over subspaces will be
necessary.

\section{Three linear procedures for the hidden scheme}
\label{ext:procedures}

For each mode we describe the procedure first and prove that the
unknown algebra ensures its success. When a linear system with
coefficients in $K$ has a solution over $\mathbb C(z)$ it also has a
solution over $K$. Indeed the coefficient and augmented ranks are
determined by the nonzero minors, which do not change on extending
the field. This observation is essential since the scheme may
have no rational presentation available to the algorithm.

\subsection{A symmetric right inverse in the variable mode}
\label{ext:variable}

Here $W$ consists of matrices with $m+1$ rows and $m$ columns.
For $Z\in W$ write $M_Z$ for its top block and $w_Z$ for its
bottom row. The choice of the auxiliary row $v$ uses one more
high-order change, this time only in a test functional. Let $F$
be the full map from the second source space into the row space
after \eqref{ext:normalize}. Clear its denominators by a common
nonzero $d_F$ and let $N_F\geq 0$ bound the degrees of the entries
of $d_F F$. Take
\begin{equation}\label{ext:v}
   v_j=z^{j(N_F+1)},\qquad 1\leq j\leq m .
\end{equation}
For any constant complex vector $q$ such that $Fq\ne 0$, the
bottom coordinate of $Fq$ plus $v$ times the top coordinates
is nonzero over $\mathbb C(z)$. After multiplying by $d_F$, the
bottom component and the $m$ shifted top components occupy
pairwise disjoint degree intervals.

Write $w_{*,Z}=w_Z+vM_Z$. Solve for a $K$-linear map
$Y:K^{1\times m}\to W$ satisfying
\begin{equation}\label{ext:sym}
 w_{*,Y(x)}=x,\qquad xM_{Y(t)}=tM_{Y(x)}
 \quad(x,t\in K^{1\times m}).
\end{equation}
Only the $m d_W$ coefficients of the images of the standard rows
in a basis of $W$ are unknown. It suffices to impose the first
identity on the standard rows and the second on distinct pairs of
them. In particular this is a linear system despite the presence
of two arguments.

Given a solution, set
\[
 L=\left\{y\in K^n:
       \begin{pmatrix}M(y)\\ w(y)\end{pmatrix}\in\operatorname{im}Y
       \right\}.
\]
The first identity makes $Y$ injective. Passing to the quotient
of $W$ by its image shows $\operatorname{codim}L\leq d_W-m\leq k$.
For a contraction belonging to $\operatorname{im}Y$, the unique
preimage is $w_*(y)$. Substituting two such preimages in the second
identity proves \eqref{ext:identity}.

\begin{proposition}\label{ext:symexists}
Under the rank and invertibility hypotheses the system
\eqref{ext:sym} is consistent.
\end{proposition}

\begin{proof}
Use the variable-mode description of $W$ in
Lemma~\ref{ext:functionals}. Write the normalized projected second
list as the column $(p_1,\ldots,p_m,c)^{\mathsf T}$ and the projected
third list as the row $(q_1,\ldots,q_m)$, with entries in $\mathcal H$.
Denote the top column by $p$. The matrices of the extended space
$W$ are
\[
 Z(\varphi)_{ij}=\varphi(p_i q_j)\quad(i\leq m),\qquad
 Z(\varphi)_{m+1,j}=\varphi(c q_j)
     \qquad(\varphi\in\mathcal H^*).
\]
The element $\gamma=c+vp$ is a unit. In fact at any support point
the original second list specializes to a constant nonzero column.
After modifying $D_2$, its projected bottom coordinate before
normalization is nonzero by Lemma~\ref{ext:perturb}. The
normalizing matrix is invertible over $K$, so the column after
normalization is still nonzero. The separated degree intervals
in \eqref{ext:v} then give a nonzero residue of $\gamma$.

The contraction at $u$ belongs to $W$, so it has a lift
$\mu\in\mathcal H^*$ with $\mu(p_iq_j)=\delta_{ij}$. For a row $x$ put
\[
  \varphi_x(h)=\mu\big((xp)\gamma^{-1}h\big),\qquad
  Y(x)=Z(\varphi_x).
\]
In coordinate $j$ the modified bottom row equals
$\varphi_x(\gamma q_j)=\mu((xp)q_j)=x_j$. The $j$-th entry of
$xM_{Y(t)}$ equals $\mu((tp)(xp)\gamma^{-1}q_j)$. Commutativity
makes this symmetric in $x,t$ even in the presence of nilpotents.
This proves consistency over $\mathbb C(z)$, which suffices.
\end{proof}

Observe the two different roles of $z$ here. At the generic point
the terms $v_j$ keep the test functional invertible in the unknown
algebra. At specialization the entire term $vM(y)$ disappears.
There is no need for a bound on $\gamma^{-1}$ or on a solution
to \eqref{ext:sym} near zero.

\subsection{Factoring the skew difference in the row mode}
\label{ext:row}

Now $W$ consists of rows of length $m$ depending linearly on $y$.
Evaluation at $u$ maps $W$ onto $K^{1\times m}$ since the rows of
$M$ evaluate to the standard rows. Let $F_1,\ldots,F_{d_W-m}$ be
a basis for its kernel. Take $v=0$ and solve for scalar linear
forms $X_1,\ldots,X_{d_W-m}$ on $K^n$ satisfying
\begin{equation}\label{ext:roweq}
 w(t)M(y)-w(y)M(t)
  =\sum_{j=1}^{d_W-m}\big(X_j(y)F_j(t)-X_j(t)F_j(y)\big).
\end{equation}
Here the left and right sides are alternating bilinear functions
of $y,t$. Testing on distinct pairs of basis columns gives a linear
system with $n(d_W-m)$ unknowns and at most $m\binom{n}{2}$ scalar
equations. The simultaneous kernel $L$ of the $X_j$ has codimension
at most $d_W-m$ and satisfies \eqref{ext:identity}. If $d_W=m$
this prescription simply tests whether the left side vanishes
identically.

\begin{proposition}\label{ext:rowexists}
Under the rank and invertibility hypotheses the system
\eqref{ext:roweq} is consistent.
\end{proposition}

\begin{proof}
Write $\alpha(y)=\sum_j y_j a'_j$ in the projected first list from
Section~\ref{ext:generic}. Since $\alpha(u)$ is a unit, we can
absorb multiplication by $\alpha(u)$ into a change of coordinates
in the dual of $\mathcal H$. Thus, with
$\ell(y)=\alpha(y)\alpha(u)^{-1}$, each member of the extended
space $W$ is a row of the form
\[
 R_\varphi(t)=\big(\varphi(\ell(t)q_j)\big)_{j=1}^m,
 \qquad \varphi\in\mathcal H^*,
\]
where the $q_j$ are the entries of the projected third list. Every
$\varphi$ is allowed. The equality $\ell(u)=1$ makes evaluation
particularly simple. Choose lifts $\mu_1,\ldots,\mu_m,\nu$ of
the rows of $M$ and of $w$, respectively. They satisfy
\[
 \mu_i(q_j)=\delta_{ij},\qquad \nu(q_j)=0.
\]
For each $y$ form the functional
\[
 \rho_y(h)=\nu(\ell(y)h)-\sum_{i=1}^m w_i(y)\mu_i(h).
\]
It kills every $q_j$ since $\nu(\ell(y)q_j)=w_j(y)$.
Hence $R_{\rho_y}$ is in the evaluation kernel and has unique
coordinates $X_j(y)$ in the given basis $F_j$. These coordinates
are linear in $y$. Uniqueness here concerns this row of functions,
not its lift to the dual algebra.

The $j$-th coordinate of $R_{\rho_y}(t)$ is
\[
   \nu(\ell(y)\ell(t)q_j)-(w(y)M(t))_j .
\]
Subtracting $R_{\rho_t}(y)$ cancels the first term. The difference
is exactly the left side of \eqref{ext:roweq} and its expansion
in the $F_j$ is the desired right side. Descent of the linear
system completes the proof.
\end{proof}

In this case it would not be enough to express the skew difference
using forms with unrelated coefficients on the two sides. It is
the single set of $d_W-m$ linear forms in \eqref{ext:roweq}
that keeps the codimension cost within the available budget.

\subsection{An evaluation kernel in the column mode}
\label{ext:column}

Here each $Z\in W$ is a column of length $m+1$ depending linearly
on $y$. Write $Z_{\rm top}(y)$ for its first $m$ entries and
$Z_{\rm bot}(y)$ for its last. Put $v=0$. Define
\begin{equation}\label{ext:col}
 L=\{y\in K^n:
       Z_{\rm bot}(y)=w(y)Z_{\rm top}(u)\text{ for all } Z\in W\}.
\end{equation}
This is a kernel given by $d_W$ equations on testing a basis.
As a linear map from $W$ to $(K^n)^*$, the difference between
the sides in \eqref{ext:col} vanishes on each of the $m$ columns
of the normalized tensor. Those columns are independent since
their tops evaluate at $u$ to the columns of $I_m$. Consequently
$\operatorname{codim} L\leq d_W-m$ without any assumption on a
spanning scheme.

\begin{proposition}\label{ext:colexists}
Under the rank and invertibility hypotheses the kernel
\eqref{ext:col} satisfies \eqref{ext:identity}.
\end{proposition}

\begin{proof}
Use $\ell(y)=\alpha(y)\alpha(u)^{-1}$ as in the row case and
write $(p_1,\ldots,p_m,c)^{\mathsf T}$ for the projected,
normalized second list. Set $p=(p_1,\ldots,p_m)^{\mathsf T}$.
By Lemma~\ref{ext:functionals}, the extended space $W$ consists
of all columns
\[
 Z_\varphi(t)=
   \big(\varphi(\ell(t)p_1),\ldots,\varphi(\ell(t)p_m),
                       \varphi(\ell(t)c)\big)^{\mathsf T}
       \qquad(\varphi\in\mathcal H^*).
\]
For $y\in L$, testing \eqref{ext:col} on these columns proves
$\varphi(\ell(y)c)=\varphi(w(y)p)$ for every functional, hence
\[
  \ell(y)c=w(y)p\qquad\text{in }\mathcal H.
\]
Multiply by $\ell(t)$ and interchange $y,t\in L$. Commutativity
gives $w(y)(\ell(t)p)=w(t)(\ell(y)p)$. Applying every functional
shows that $w(y)Z_{\rm top}(t)=w(t)Z_{\rm top}(y)$ on all of
$W$, and in particular on the $m$ columns of the normalized
tensor. This is the required identity.
\end{proof}

\subsection{What was computed}

For later use we record the conclusion independently of the graph
specialization. In the table, an evaluation kernel refers to
evaluation of the elements of $W$ at $u$. All dimensions refer to
the projected space, even when its dimension is smaller than the
flattening rank of the source.
\[
\begin{array}{c|c|c}
 \text{mode of rank }r &\text{linear calculation}
        &\text{subspace returned}\\ \hline
 \text{variable}&\text{right inverse in \eqref{ext:sym}}
     &\text{preimage of }\operatorname{im}Y\\
 \text{row}&\text{expansion in \eqref{ext:roweq}}
     &\bigcap_j\ker X_j\\
 \text{column}&\text{test in \eqref{ext:col}}
     &\text{kernel of the tests}
\end{array}
\]

\begin{corollary}\label{ext:abstract}
Suppose that $U$ has cactus rank equal to a mode flattening
rank $r$, and that the output format is $n\times(m+1)\times m$.
Assume $T(z)$ is regular at zero and the top block of the
contraction of $T(0)$ at $u$ is invertible. The procedure in
that mode gives a subspace of codimension at most $r-m$
satisfying \eqref{ext:identity} over $K$ for the modified maps,
with $v(0)=0$. In fact its codimension is at most $d_W-m$.
\end{corollary}

\begin{proof}
In the variable case use Proposition~\ref{ext:symexists} and
the preimage construction. In the row and column cases use
Propositions~\ref{ext:rowexists} and \ref{ext:colexists}.
The modification in Lemma~\ref{ext:perturb} preserves the
hypotheses at zero, and \eqref{ext:v} gives the asserted
specialization of $v$ in the only case where $v$ can be nonzero.
\end{proof}

The three computations are asymmetric because one is allowed to
see more slices in just one mode. For example, the row mode
uses the ability to subtract from an arbitrary evaluation the
corresponding combination of the rows of $M$. In the column
mode we can instead impose all the relations
\eqref{ext:col} directly on $y$. Requiring a decomposition of the
projected space into a basis of simple matrices would make neither
argument valid for Example~\ref{ext:dual}.

\section{Specialization and quantitative recovery}
\label{ext:specialization}

A basis returned by a linear system over $K$ can have poles.
Even a pole-free basis can lose independence at zero. In this
section we first specialize without dimension loss, then control
the sizes of the coordinates used in reading the graph. The two
choices of basis solve different problems.

\subsection{Specializing with all pivots intact}

For nonzero $f\in K$ let $\operatorname{ord}_0(f)$ be the
multiplicity at zero of its numerator minus that of its
denominator. Set $\operatorname{ord}_0(0)=+\infty$. Regular
elements have nonnegative order.

\begin{lemma}\label{ext:val}
From an $n\times h$ matrix $D$ of column rank $h$ over $K$
one can compute a matrix $\widehat D$ with the same column space
whose entries are regular at zero and with $h$ rows equal to
$I_h$. This calculation is polynomial in the dense bit size of $D$.
\end{lemma}

\begin{proof}
The assertion is immediate for $h=0$. For positive $h$, choose
$h$ rows $I$ whose nonzero determinant has minimum order at zero
among all such choices. Then
$\widehat D=D(D_I)^{-1}$ has the required identity rows. By the
single-row replacement formula, every entry off these rows is,
up to sign, a ratio of a maximal minor of $D$ to $\det D_I$.
Minimality makes all entries regular.

To implement the choice, work from left to right. At each column
choose among the remaining rows a nonzero entry of smallest order
as pivot and clear the entries below it. Such an entry exists by
full column rank and the preceding elimination. The row multipliers
are regular, and both the resulting row operations and their
inverses are regular. By expanding maximal minors of a product,
every maximal minor after an operation is a combination of the
old ones with regular coefficients. Its order is at least the
old minimum. Applying the inverse operation gives equality of
the minima. At the end the only nonzero maximal minor is on the
pivot rows. Its determinant up to sign is the original minor
on those rows, since each of those rows changed only by adding
multiples of earlier pivot rows. This proves the desired selection
rule without searching subsets of size $h$.

For the size bound, after a set of $j$ pivots the entries of the
remaining block are ratios of minors of orders $j+1$ and $j$ of
the original matrix. This follows by taking the determinant
of the pivot block bordered by the row and column in question
and eliminating that row against the pivot block. These ratios
can be recomputed directly using the selected indices.
The polynomial bounds for determinants over $K$ are given in
Section~\ref{ext:bits} below.
\end{proof}

Apply the lemma to a basis of the $L$ from
Corollary~\ref{ext:abstract} and put
$L_0=\operatorname{im}\widehat D(0)\subseteq\mathbb Q^n$. Then
$\dim L_0=h=\dim_K L$. The coefficients of $M,w$ are regular at
zero by \eqref{ext:normalize}. Evaluating \eqref{ext:identity}
on the columns of $\widehat D$ and setting $z=0$ therefore yields
\begin{equation}\label{ext:special}
 w_0(y)M_0(t)=w_0(t)M_0(y)\qquad(y,t\in L_0),
\end{equation}
where the subscript denotes normalization of the original $T(0)$.
We used $v(0)=0$ and preservation of the specialization by the
modified maps.

For $T(0)=T_G$, the $i$-th entry of the skew difference in
\eqref{ext:special} is
\begin{equation}\label{ext:edge}
  \frac{y_{b_i}t_{a_i}-y_{a_i}t_{b_i}}{2}.
\end{equation}
Indeed $M_0(y)$ is diagonal with entries $(y_{a_i}+y_{b_i})/2$,
and $w_0(y)$ has entries $(y_{b_i}-y_{a_i})/2$.
Two adjacent vertex coordinates thus restrict to dependent
functionals on $L_0$. The $h$ identity rows give an independent
set of vertices and the other $n-h$ vertices form a cover.
This proves exact recovery subject to the complexity bound.

\subsection{A bounded basis for reading perturbed coordinates}

To handle entrywise errors we first select a new set of pivot rows
\emph{after} specialization. In contrast with the preceding
elimination, the relevant quantity is now the ordinary absolute
value of a rational determinant.

\begin{lemma}\label{ext:bounded}
Given a rational matrix $D_0$ of rank $h$ with $h$ columns,
in polynomial time one can select $h$ rows $I$ such that
$D_0(D_0|_I)^{-1}$ has entries of absolute value at most two.
\end{lemma}

\begin{proof}
Start with any $h$ independent rows. If replacing one selected row
by an unselected row more than doubles the absolute determinant,
make such a replacement. Iterate until no replacement is possible.
For $h=0$ there is nothing to do. For positive $h$, clear
denominators of the entire original matrix by a single positive
integer. This leaves all ratios unchanged. If the resulting
integer entries are bounded in absolute value by $2^b$, the
nonzero absolute minors of order $h$ lie between $1$ and
$h!\,2^{bh}$. Hence fewer than $1+\log_2(h!)+bh$ replacements
can occur. At each step at most $h(n-h)$ determinants of
replacements need testing if there are $n$ rows. One can always
use submatrices of the original array. The bit length $b$ after
clearing denominators is polynomial in its input size. The
single-row replacement formula gives the assertion at termination.
\end{proof}

The error estimate requires both column and row sums, since we
will multiply a perturbed inverse by a matrix and a row by a
perturbed matrix. Set
\[
 \|D\|_\diamond=
 \max\left\{\max_i\sum_j|D_{ij}|,\ \max_j\sum_i|D_{ij}|\right\}
\]
for square matrices. This norm is submultiplicative by the two
triangle inequalities for row and column sums. In particular
$\|aD\|_\infty\leq\|a\|_\infty\|D\|_\diamond$ for every row $a$.
The latter estimate avoids multiplying by the number of columns
a second time.

\begin{lemma}[A uniform skew estimate]\label{ext:errors}
Write the normalized blocks of $T_G$ as $M,w$ and those of a
perturbed tensor $T'$ as $M',w'$, using $u=(1,\ldots,1)^{\mathsf T}$
for both. Suppose the maximum entry error is at most
$\eta/(nm)$ for $0\leq\eta\leq 1/100$. Then the normalization
exists for $T'$ and for $\|y\|_\infty,\|t\|_\infty\leq 1$ one has
\begin{equation}\label{ext:skewerror}
 \left\|
  \big(w'(y)M'(t)-w'(t)M'(y)\big)
   -\big(w(y)M(t)-w(t)M(y)\big)
 \right\|_\infty\leq 12\eta .
\end{equation}
\end{lemma}

\begin{proof}
Before normalization denote the corresponding top blocks and rows
by $B',B$ and $b',b$. For $\|y\|_\infty\leq1$ the top block
error has $\diamond$-norm at most $\eta$, since each entry is
a sum of at most $n$ errors and each row and column has $m$
entries. The row error has maximum norm at most $\eta/m\leq\eta$.
The same bounds hold at $u$. Since $B(u)=2I_m$, the inverse
series gives $\|B'(u)^{-1}\|_\diamond\leq 1/(2-\eta)$.
Now $\|M(y)\|_\diamond\leq 1$ and
\[
 B'(u)\big(M'(y)-M(y)\big)
     =B'(y)-B(y)-(B'(u)-B(u))M(y).
\]
It follows that
\[
 \|M'(y)-M(y)\|_\diamond
       \leq \frac{2\eta}{2-\eta}\leq \frac{11}{10}\eta .
\]
In the formula $w'(y)=b'(y)-b'(u)M'(y)$, charge the error in
$b'(u)$ against $M(y)$ and the error in $M'(y)$ against
$b'(u)$. Since $\|b(u)\|_\infty=1$, this yields
\[
 \|w'(y)-w(y)\|_\infty
 \leq 2\eta+(1+\eta)\frac{11}{10}\eta\leq 4\eta .
\]
The row $w(y)$ has maximum norm at most one. The error in
$w'(y)M'(t)$ is consequently at most
$4\eta+(1+4\eta)\frac{11}{10}\eta\leq 6\eta$.
Subtracting the analogous product with the two arguments
interchanged proves \eqref{ext:skewerror}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{ext:main}]
Check the format, flattening rank, regularity and entry condition.
If a check fails, report failure. In the nontrivial case $k<n$,
use Corollary~\ref{ext:abstract} and Lemma~\ref{ext:val} to
construct $L_0$. Report failure for an inconsistent linear
system, insufficient dimension or failure of the skew test on
a basis. Under the hypotheses these exits do not occur.
Lemma~\ref{ext:errors} gives the required invertibility.

Use Lemma~\ref{ext:bounded} on the specialized basis with
$h=\dim L_0$. After normalizing the selected rows, if they
contained both ends of an edge, take the two corresponding
basis columns and divide each by two. They belong to $L_0$
and have maximum norm at most one. By \eqref{ext:edge} the
absolute value of the graph skew difference on that edge is
$1/8$. For the observed tensor it is zero by \eqref{ext:special}.
But $12/100<1/8$, contradicting \eqref{ext:skewerror}. Thus the
selected rows give an independent set. Return its complement,
which has at most $n-h\leq k$ vertices, after verifying its size
and checking that it meets every edge. The verification also
ensures unconditional soundness if the assumed rank is wrong.
We give the bit complexity details next.
\end{proof}

\subsection{Exact bit complexity}\label{ext:bits}

We spell out the implementation bounds since a limiting argument
alone could require a map with very large exponents or a pivot
chosen from exponentially many minors. Let $S$ be the total input
bit length. In the explicit model all matrix dimensions, counts
of entries, input degrees and coefficient bit lengths are bounded
by polynomials in $S$. The use of the indeterminate in
Lemma~\ref{ext:perturb} increases a degree by at most a polynomial
in these quantities. Similarly the maximal exponent in
\eqref{ext:v} is $m(N_F+1)$. The bound on $N_F$ uses a single
normalization and is polynomial by the following estimates.

Consider a matrix of rational functions of polynomial dimensions,
degrees and coefficient bit lengths. Clear denominators of
rational coefficients and take a common polynomial denominator
for all entries. The resulting polynomial matrix has polynomial
entry degree $D$ and coefficient bit length $b$. Indeed a
product of $s$ degree-$d$ integer polynomials of coefficient
magnitude at most $2^a$ has degree at most $sd$ and coefficients
of magnitude at most $(d+1)^s2^{as}$. The common denominator may be
taken to be a product, so the estimate applies to both the
denominator and the rescaled entries.

An order-$j$ minor of the cleared matrix has degree at most $jD$
and coefficients of magnitude at most
\[
  j!\,(D+1)^j 2^{jb}.
\]
It can be computed in polynomial time by evaluating at the
integers from $0$ to $jD$ and interpolating. The values used in
the integer determinants have polynomial bit length by the
degree and coefficient bounds. Integer determinants can be
computed by elimination with exact rational arithmetic, reducing
fractions at each step. The Schur complement expressions as ratios
of minors bound their bit sizes. Interpolation is itself a
rational linear system with polynomial dimensions and bit sizes,
since the largest exponent in its Vandermonde matrix is $jD$.
The product of denominators used for the original matrix is
retained when passing back to minors over $K$.

To find independent rows and columns one may grow an invertible
minor by a single bordering row and column whenever possible.
After pivoting the old minor to the top left, the remaining
entries of its Schur complement are precisely the bordered
determinants divided by the old determinant. Thus if all choices
fail, the old rank is the full rank. This uses a polynomial
number of determinant tests. Solving a consistent system on
the selected rows and columns by minors, with unused free
variables zero, gives one solution. Setting each free variable
in turn to one with the others zero in a homogeneous system
gives a basis for its kernel. These procedures also compute the
preimage used in the variable mode by adjoining the coefficients
of $Y$ as columns of a linear system and projecting the kernel.

Only a constant number of such stages are composed. The repeated
steps in valuation pivoting use ratios of minors of the
\emph{same} basis matrix by Lemma~\ref{ext:val}, and the doubling
steps work on the same specialized matrix by
Lemma~\ref{ext:bounded}. Orders and constant terms at zero
are obtained by inspecting the first nonzero coefficients.
Consequently degree and coefficient growth are polynomial and
the total running time is polynomial. We have made no complexity
claim for maps specified by circuits or by lists of monomials
with exponents in binary.

\section{Rational lifts and the cost of descent}\label{ext:lifts}

For the larger family $T(g,h;v)$ in \eqref{pen:T}, extracting a
subspace over the input field has an arithmetic consequence. A
complex subspace of the optimal dimension need not descend to
$\mathbb Q$. We will see that this can prevent the existence of
\emph{any} rational source at the corresponding flattening bound,
even when the source is allowed to use a complex spanning
scheme and the maps may have poles.

\subsection{Keeping the additional columns}

First we extend the computed identities to output format
$n\times(m+1)\times(m+q)$. In the notation of \eqref{pen:norm},
write the normalized blocks as
\[
 \begin{pmatrix}M(y)&N(y)\\ w(y)&b_+(y)\end{pmatrix}.
\]
Here $b_+$ names the last $q$ entries of the bottom row to avoid
confusion with the auxiliary test row $v$ in \eqref{ext:identity}.

\begin{proposition}\label{ext:more}
Assume the hypotheses of Corollary~\ref{ext:abstract}, allowing
$q$ further columns and testing invertibility on the first $m$
columns of the top block. One can compute over $\mathbb Q$ a
subspace $L_0$ of codimension at most $r-m$ satisfying both
\eqref{ext:special} and
\begin{equation}\label{ext:moretail}
 b_{+,0}(y)=w_0(y) N_0(u)\qquad(y\in L_0).
\end{equation}
The computation is polynomial in the explicit input size.
\end{proposition}

\begin{proof}
Keep the additional columns in the two projected maps defining
$W$ whenever the column mode is projected. If that mode supplies
the flattening of rank $r$, the slice space already includes
all columns after mapping. In the formulas below the unmodified
symbols $w,M$ and the corresponding blocks of a slice refer
to the first $m$ columns only. Use the changes of maps from
Section~\ref{ext:generic} without altering the specialization.

In the variable case, $Z\in W$ has $q$ additional columns with
top and bottom blocks $N_Z,b_{+,Z}$. In \eqref{ext:sym} also
impose the linear equation
\[
 b_{+,Y(x)}+vN_{Y(x)}=xN(u)
\]
for each standard row $x$. In the proof of
Proposition~\ref{ext:symexists} the additional columns correspond
to elements $q'_j$ of $\mathcal H$. The contraction at $u$ is
lifted as a whole by $\mu$, so $\mu(p_i q'_j)=N(u)_{ij}$.
Consequently $\varphi_x(\gamma q'_j)=\mu((xp)q'_j)$ gives exactly
the extra equation. The preimage condition for $L$ now yields
$b_+(y)+vN(y)=w_*(y)N(u)$ on $L$.

In the row case choose the $F_j$ to be a basis of the rows whose
\emph{first $m$} entries vanish at $u$. The dimension is still
$d_W-m$. Use their first $m$ entries in \eqref{ext:roweq} and
their remaining entries $F_{j,+}$ in the further equation
\[
 b_+(y)-w(y)N(u)=
      \sum_{j=1}^{d_W-m} X_j(y)F_{j,+}(u).
\]
Indeed use the full rows when choosing $\nu,\mu_i$ in the
proof of Proposition~\ref{ext:rowexists}. The left side is
$R_{\rho_y,+}(u)$ since $\ell(u)=1$, and its expansion gives the
same coefficients $X_j$ as in the alternating equation. Both
systems are therefore consistent simultaneously. The common
kernel of the $X_j$ gives the extra identity.

In the column case \eqref{ext:col} already applies to each
additional column. Its application to those columns is exactly
$b_+(y)=w(y)N(u)$. The equations are still zero on the first $m$
columns as functions of $y$, so the codimension estimate is
unchanged.

All additional equations are linear in the previous unknowns.
The blocks are regular at zero, and $v(0)=0$ in the variable case.
Specializing by Lemma~\ref{ext:val} now gives both identities.
\end{proof}

\subsection{The minimum dimension of a rational source}

For a nonzero rational tensor $T$, define $\lambda_{\mathbb Q}(T)$
to be the least integer $r$ with the following property. There is
a rational tensor $U$ in some three finite-dimensional spaces,
with largest flattening rank and complex cactus rank both $r$,
and three maps over $\mathbb Q(z)$ such that their application to
$U$ is regular at zero with value $T$. The parameter measures
a flattening rank, independently of the array sizes chosen for
$U$. The set in the definition is nonempty since a sum of
$r$ rational simple tensors is a restriction of the diagonal
tensor $\sum_{j=1}^r e_j^{\otimes 3}$.

\begin{theorem}[Rational lifting formula]\label{ext:rational}
For rational data as in \eqref{pen:T}, with every $g_i\ne0$,
\begin{equation}\label{ext:lambda}
 \lambda_{\mathbb Q}(T(g,h;v))=m+d_{\rm proj}(\mathbb Q).
\end{equation}
A witness $U$ and its maps yield a feasible rational subspace in
\eqref{pen:proj} of dimension at most $r-m$ in polynomial time.
Conversely, a basis of a feasible rational subspace of dimension
$k$ gives maps from a diagonal tensor of side $m+k$ in polynomial
time. In particular the minimum is unchanged if the source is
required to have ordinary complex rank equal to its largest
flattening rank.
\end{theorem}

\begin{proof}
For the lower bound we may first make an invertible rational change
of variables so that all $g_i$ evaluate nontrivially at the
all-ones vector. Explicitly, for $a\in\mathbb Q$ the probe
$(1,a,\ldots,a^{n-1})$ misses any fixed $g_i$ at no more than
$n-1$ values, where a miss means zero evaluation. Try the first
$m(n-1)+1$ positive integers and map the all-ones vector to a
successful probe by extending both to bases. The dual coordinate
change is applied to the output of $D_1$ and inverted on the
answer. This computation uses rational numbers of polynomial
bit length.

The flattening in the last mode of $T(g,h;v)$ has rank at least
$m$, as witnessed by the first $m$ independent columns on
contraction. Therefore $r\geq m$ since rank bounds on flattenings
are preserved by linear maps and specialization of the minors.
Apply Proposition~\ref{ext:more}. For this tensor $N_0(y)=0$,
and $b_{+,0}(y)$ consists of the evaluations of the prescribed
$v_j$ in \eqref{pen:T}. Thus $W_0=L_0^\perp$, the annihilator
in $A$, contains $V=\operatorname{span}\{v_j\}$. In the first
$m$ columns \eqref{ext:special} gives
\[
 \frac{y(h_i)t(g_i)-t(h_i)y(g_i)}{u(g_i)}=0
                  \qquad(y,t\in L_0).
\]
It follows that $g_i,h_i$ have dependent images in $A/W_0$.
This is exactly the projective condition, including the case
where one of them projects to zero. The space $W_0$ is rational
and $\dim W_0\leq r-m$.

For the reverse direction suppose that $W_0$ is feasible and
has basis $s_1,\ldots,s_k$. If $g_i\notin W_0$ then
$h_i=\beta_i g_i+t_i$ for a rational $\beta_i$ and $t_i\in W_0$.
Here write $f_*$ for the distinguished bottom basis vector in
the row mode. Use the simple term
$g_i\otimes(f_i+\beta_i f_*)\otimes c_i$ for this column and
reserve $t_i\otimes f_*\otimes c_i$ for the correction. If
$g_i\in W_0$, use instead
\[
 (g_i+z h_i)\otimes(f_i+z^{-1}f_*)\otimes c_i
 \quad\text{and reserve}\quad
 -z^{-1}g_i\otimes f_*\otimes c_i .
\]
Their sum equals the required column plus
$z h_i\otimes f_i\otimes c_i$. All reserved terms, together with
all the prescribed additional columns, belong over $K$ to
$W_0\otimes\langle f_*\rangle\otimes K^{m+q}$. Expressing them
in the basis $s_j$ therefore costs at most $k$ simple terms,
with zero terms allowed. Sending the corresponding diagonal
basis vectors in the three modes to the three factors of each
of the $m+k$ terms gives the desired maps. The coordinates are
obtained by rational linear algebra and the only nonconstant
powers used in individual factors are $z$ and $z^{-1}$. The
diagonal tensor has flattening rank $m+k$ and ordinary rank
$m+k$, completing the proof.
\end{proof}

\begin{example}[A strict cost for rational maps]\label{ext:rotation}
In \eqref{pen:quad} take $D e_1=e_2$ and $D e_2=e_1+e_2$.
This gives a binary tensor. A two-dimensional solution to the
projective problem is equivalent to an eigenline of $D$, as
shown in Proposition~\ref{pen:field}. Its characteristic polynomial
$X^2-X-1$ has no rational root. A three-dimensional solution always
exists since a hyperplane meets each two-plane. Thus
\[
 R_{\mathbb C}(T)=\underline R_{\mathbb C}(T)=6,\qquad
       \lambda_{\mathbb Q}(T)=7.
\]
Even a rational source admitting an arbitrary complex spanning scheme
of length six cannot achieve the target at a flattening of rank six
by rational maps with poles.
\end{example}

\begin{proposition}[Degree of a field for optimal maps]\label{ext:degree}
For every $b\ge1$ there is an integral tensor of the form
\eqref{pen:T} with $4b$ columns, complex rank and border rank
$6b$, and $\lambda_{\mathbb Q}=7b$. Among number fields $F$
over which one can use a source and maps as in
Theorem~\ref{ext:rational} at rank $6b$, the minimum degree
over $\mathbb Q$ is $2^b$.
\end{proposition}

\begin{proof}
The proof of \eqref{ext:lambda} applies over any subfield of
$\mathbb C$ in place of $\mathbb Q$ if one only asks for the
equality of minima. All choices use linear algebra over that
field and orders of univariate rational functions, and complex
solutions of linear systems still descend. Choose distinct
positive primes $p_1,\ldots,p_b$ and use $b$ groups of four
planes as in \eqref{pen:quad} in disjoint four-dimensional
summands of $A$. Use one common bottom row for all columns.
In group $j$ use $D_j e_1=e_2$ and $D_j e_2=p_j e_1$.

Intersecting any feasible subspace with each summand gives a
feasible subspace there since its four planes lie in that
summand. The dimensions of these intersections add to at most
the dimension of the original subspace. Conversely the direct
sum of the individual solutions is feasible. This argument
applies also to the affine problem, so no additivity principle
for tensor rank is needed. The projective minimum over $F$ is
therefore $2b$ plus the number of $j$ for which $\sqrt{p_j}$
is missing from $F$. Over $\mathbb C$ the affine minimum is
$2b$ as well, by Proposition~\ref{pen:field} applied to each
group. All rank formulas follow.

For clarity, the field $F_j=\mathbb Q(\sqrt{p_1},\ldots,\sqrt{p_j})$
has degree $2^j$ with basis the square roots of the squarefree
products of the first $j$ primes in the list, including $1$.
Inductively, assume this basis and the independent sign changes
of its radical generators are available for $F_{j-1}$. A square
root of $p_j$ there would be carried to itself or its negative
under every sign change. The basis elements have pairwise
distinct sign characters, so this root would be a rational
multiple of a single basis element. Squaring contradicts the
odd exponent of $p_j$ on one side. Adjoining the new root thus
doubles the degree, gives the claimed basis and allows both
signs above every old automorphism. The induction starts with
$\mathbb Q$. A field attaining $6b$ must contain $F_b$, and
$F_b$ itself suffices.
\end{proof}

\subsection{Consequences for reductions}

The graph case is unusual in that every optimal projective
solution has a discrete consequence over the original field.
Indeed, for $T_G$ the same coordinate argument as in
\eqref{ext:edge} gives a cover, and any cover provides rational
corrections. Hence $\lambda_{\mathbb Q}(T_G)=m+\tau(G)$.
The fact that such sources \emph{exist} is compatible with
a computational obstruction to producing them.

\begin{corollary}\label{ext:barrier}
Fix any NP-hard promise problem on $(G,k)$ with the positive
instances satisfying $\tau(G)\leq k$ and the negative instances
satisfying $\tau(G)>k$. Suppose a deterministic polynomial-time
construction gives a rational source $U$ and maps of the
specified encoding on the inputs, such that on the positive
instances the hypotheses of Theorem~\ref{ext:main} hold with
largest flattening rank at most $m+k$. Then $\mathrm P=\mathrm{NP}$.
The conclusion holds even if no condition on the constructed
objects is imposed in the negative case.
\end{corollary}

\begin{proof}
Check the format and rank budget, then apply the theorem with
the actual flattening rank in place of $m+k$. A rank less than
$m$ cannot occur on positive instances by invertibility of the
top block at $u$ and the specialization of flattening minors.
Accept exactly on a directly verified cover of size at most $k$.
Every positive instance is accepted and no negative instance
has such a certificate. Composition with the reductions witnessing
NP-hardness gives the conclusion.
\end{proof}

One source of the required promise is the bounded-degree cover
gap used in Section~\ref{red:account}. The obstruction also
survives a bounded additive excess in a construction for multiple
copies, in the following precise sense.

\begin{corollary}[An averaged budget]\label{ext:copies}
For $a\geq1$ let $G^{\sqcup a}$ be the disjoint union of $a$
copies of $G$. Use its graph tensor, with a single common bottom
row. Suppose a rational source of cactus rank equal to its largest
flattening rank $r$ and supplied maps satisfy the regularity and
entry conditions for this larger graph. Then in time polynomial
in the explicit data one can find a cover of $G$ of size at most
$\lfloor (r-am)/a\rfloor$.
\end{corollary}
\begin{proof}
The entry tolerance is now $1/(100a^2nm)$. Extract a cover of
the union of size at most $r-am$. Its restrictions to the $a$
vertex sets indexed by copies are covers of $G$. Return the
smallest restriction.
\end{proof}

For example an overhead of $a-1$ above $a(m+k)$ still yields
a cover of size at most $k$. No assumption is made that the
source itself splits into copies. Nor is the target a tensor
power. The graph has $am$ edges, each with its own distinguished
top row, and the bottom row is shared.

Corollary~\ref{ext:barrier} addresses constructions that supply the
maps. Existence of maps without an efficient description does
not give the algorithm its input. Furthermore the proof uses an
actual finite scheme spanning the source. An assertion about a
limit of spans alone does not give the full dual access of
Lemma~\ref{ext:functionals}. These distinctions leave open the
general constant-factor question with the threshold fixed to the
largest flattening rank.

\section{Effective recovery at fixed relative error}
\label{ext:frob}

There is a constructive counterpart of Theorem~\ref{dist:profile}
for the source problem. It also handles errors large enough to make
the entire chosen reference minor singular. The loss will be
measured in vertices. Thus a sufficiently small fixed relative
error can be allowed in reductions starting with a constant gap.

\begin{theorem}[Recovery with a quadratic error term]\label{ext:quadratic}
Use the bounded-degree graphs, orientations and constants $D,q,H,K_D$
of Theorem~\ref{dist:profile}. Given the source and maps of
Section~\ref{ext:source}, let $X=T(0)$ and
$\varepsilon=\|X-T_G\|_F$. Suppose $T(z)$ is regular at zero and
the complex cactus rank of $U$ equals its largest flattening rank
$r$. Then one can deterministically find a vertex cover of size
at most
\[
                  r-m+K_D\varepsilon^2
\]
in polynomial time. Here $D$ is fixed and $r$ may even be smaller than $m$.
\end{theorem}

The lower bound on rank alone would imply existence of such a
cover. Finding it requires effective versions of the probe choice,
the repair and the final selection of vertices. We give these
details in turn. In what follows we take the colors
to be supplied or chosen as part of the prescribed orientation.

\subsection{A finite deterministic choice of phases}

Keep the notation $E,e,B_0,v,F$ from
Lemma~\ref{dist:phases}, in particular $F=e-vE$. Put
$M=q(m+1)$ and take $N$ to be the least power of two greater
than $2M+2$. Let $\zeta=\exp(2\pi\mathrm i/N)$. Draw each
$\xi_j$ independently and uniformly among the powers of $\zeta$
and put $u_j=c_j\xi_j$ as in that lemma. Consider the cost
\[
  \mathcal C=\|E(u)\|_F^2+\|F\|_{\rm HS}^2+\|F(u)\|_2^2 .
\]
Its average is at most $H^2\varepsilon^2$. To see this, use the
truncation $v^{(M)}$ through frequency $M$ of the series for $v$
in the proof of Lemma~\ref{dist:phases}. Every coordinate of a
frequency used for $v^{(M)}E$ or $v^{(M)}E(u)$ has absolute
value at most $M+1$. Distinct frequencies remain distinct modulo
$N$. Thus the orthogonality argument for the truncated series
gives
\begin{align*}
 \mathbb E\|v^{(M)}E\|_{\rm HS}^2
       &\leq q^2\varepsilon^2,\\
 \mathbb E\|v^{(M)}E(u)\|_2^2
       &\leq 4Dq^4\varepsilon^2 .
\end{align*}
The tail in each entry has absolute value bounded by
$q(1-1/q)^M\leq q\exp(-(m+1))$, so its row norm is at most $q$.
Also $\mathbb E\|E(u)\|_F^2$ and
$\mathbb E\|e(u)\|_2^2$ are each at most $q^2\varepsilon^2$.
Combining the two parts of $v$ by the squared triangle inequality
gives
\[
 \mathbb E\|vE\|_{\rm HS}^2\leq4q^2\varepsilon^2,\qquad
 \mathbb E\|vE(u)\|_2^2\leq(8D+2)q^4\varepsilon^2.
\]
Consequently
\[
 \mathbb E\mathcal C\leq
      \big(2+11q^2+(16D+4)q^4\big)\varepsilon^2
      \leq 25q^6\varepsilon^2.
\]
The truncation was used only to prove the bound. In computing the
cost, $v$ is the exact rational expression $b(u)B_0^{-1}$.

Fix the phases successively, choosing a value that minimizes the
average cost over the remaining phases. Expand the squared norms
entrywise. Each term of the expansion involves at most six phases,
as an entry of $v$ uses the two endpoints of one edge and evaluating
a linear form adds at most one more phase to a summand. The
conjugate summand uses at most three further phases. Each
conditional average is thus a sum of polynomially many terms,
each computed by enumerating at most $N^6$ choices. With the
chosen phases all three bounds in Lemma~\ref{dist:phases} hold
with the original $H=5q^3$. All operations here take place in
$\mathbb Q(\zeta)$, with a polynomial bound on $N$.

\subsection{Replacing singular subspaces by exact projections}

For a matrix $Z$ over $\mathbb Q(\zeta)$ and positive rational $a$,
one can find a subspace $S$ over the same field on which
$\|Zx\|_2\leq a\|x\|_2$, of codimension at most
$\|Z\|_F^2/a^2$. Indeed diagonalize the Hermitian form
$a^2 I-Z^*Z$ by congruence. Take the span of the nonnegative
directions in this diagonalization. The complementary negative
subspace has an orthonormal basis over $\mathbb C$, and summing
the strict reverse inequality squared over that basis proves the
codimension bound when it is nonzero. For exact computation one
can eliminate a nonzero diagonal entry. If the diagonal is zero
but an off-diagonal entry is nonzero, take the corresponding
two-by-two principal block as pivot. This block is invertible
with one positive and one negative direction. The sum or the
difference of the coordinate vectors gives a positive direction
if the real part of the off-diagonal entry is nonzero. Otherwise
multiply one vector by $\mathrm i$ first. Orthogonalize the other
direction for the form within the block. If the entire remaining
matrix vanishes, keep all remaining directions.

Apply this procedure to $Z=E(u)$, $a=1/2$ and let $\Pi$ be the
orthogonal projection onto $S$ for the usual Hermitian inner
product. With $h=H\varepsilon$ take
\[
 A=E(u)\Pi,\qquad J=E(u)(I-\Pi).
\]
Then $\|A\|_{\rm op}\leq1/2$, $\|A\|_F\leq h$,
$\operatorname{rank}J\leq4h^2$ and $A,J$ are Frobenius
orthogonal by cyclicity of trace. If $h<1/10$ choose $\Pi=I$.
These are precisely the properties of the splitting used in
Lemma~\ref{dist:repair}. Carry out its corrections, with the
same $\lambda(y)=u^*y/\|u\|^2$, including the correction to the
bottom row when $h\geq1/10$. The corrected tensor
$\widetilde X$ has invertible reference block and satisfies
the two estimates
\[
 \|M-M_0\|_{\rm HS}\leq6h,\qquad
 \|w-w_0\|_{\rm HS}\leq6h
\]
of that lemma. The corrections are explicit sums of $s\leq104h^2$
simple tensors over $\mathbb Q(\zeta)$, obtained by factoring
$J$ into a product of matrices through its rank.

To retain access to the hidden scheme, enlarge $U$ by the direct
sum of a diagonal tensor of side $s$ in fresh coordinates in all
three modes. Send these new coordinates to the factors of the
correction terms, using constant maps. The enlarged source has
a flattening of rank $r+s$ because the old flattening and the new
diagonal flattening occupy disjoint blocks. Its cactus rank is at
most $r+s$ by taking the union of the old spanning scheme and
the new simple points in the enlarged projective product.
Consequently equality holds. The new maps specialize to
$\widetilde X$. We may apply the construction of
Corollary~\ref{ext:abstract} and Lemma~\ref{ext:val} over
$\mathbb Q(\zeta)$, since they use field operations, ranks and
orders at zero only. To use the selected probe $u$, change the
variable coordinates diagonally by the nonzero $u_j$ so that
evaluation at all ones in the new coordinates gives evaluation
at $u$ in the old coordinates. Return to the old coordinates
on the computed subspace.

As in the proof of Theorem~\ref{dist:profile}, intersect that
subspace with a subspace on which $w-w_0$ has operator norm at
most one, using the congruence procedure above with $a=1$.
The resulting $L$ has dimension
$d\geq n-(r-m)-140h^2$. The estimates before the final application
of Lemma~\ref{dist:dpp} in that proof use only this operator
norm bound and the vanishing skew identity. They give
\[
 \sum_{\{i,j\}\in E(G)}p_{ij}
 \leq 288q^2(\sqrt{2}+P)^2 h^2,\qquad P=q\sqrt{2D}+1,
\]
for the two-point probabilities associated with $L$.

\subsection{Computing a set no worse than the mean}

Take any $n\times d$ basis matrix $Y$ of $L$. For a $d$-set $I$
use weights $|\det Y_I|^2$. These differ from the weights for
an orthonormal basis by the same positive factor for every $I$.
We need a set of positive weight with at most the mean number
of induced edges. This can be done by fixing vertex memberships
one at a time. For disjoint sets $A_0,B_0$ of required and
forbidden vertices, respectively, the total weight consistent
with the choices is the coefficient of $t^{|A_0|}$ in
\[
 \det\big(Y^*\operatorname{diag}(d_i(t))Y\big),\qquad
 d_i(t)=
 \begin{cases}
 t&i\in A_0,\\
 0&i\in B_0,\\
 1&\text{otherwise}.
 \end{cases}
\]
This follows from Cauchy--Binet. The conditional weighted sum
of the numbers of induced edges is found by adding the weights
with the two endpoints of each edge required as well, counting
incompatible choices as zero. Divide by the total weight to
obtain the conditional mean. Each decision has a positive-weight
continuation whose mean does not increase, since the old mean
is a convex combination of the available means. Determinant
evaluation and interpolation of degree at most $d$ suffice at
each step. At the end, delete an endpoint of every surviving
edge within the selected set and take the complement. By the
dimension and probability bounds its size is at most
\[
 r-m+\big(140+288q^2(\sqrt{2}+P)^2\big)h^2
 \leq r-m+K_D\varepsilon^2 .
\]

\subsection{Implementation over the phase field}

For completeness, the field operations used in this proof admit
the claimed bit bounds. The primitive $N$-th root has minimal
polynomial $X^{N/2}+1$ by Eisenstein at $2$ after translation by
one. Thus the power basis, with reduction by $X^{N/2}=-1$,
supports exact products and complex conjugation. Inversion is a
rational linear system in this basis. After clearing denominators,
a product of $s$ elements with integral coordinates bounded by $B$
has coordinates bounded by $(NB)^s$. This gives the minor bounds
of Section~\ref{ext:bits} with only polynomial growth in $N$.
In particular the congruence procedure can use Schur complements
on the original pivot indices throughout. The entries of a
remaining block are ratios of bordered minors. The lifts of the
directions in each one- or two-dimensional pivot block are found
by solving against the preceding principal block, imposing
orthogonality to all preceding indices for the form. This avoids
accumulation of changes of basis. The usual orthogonal projection
onto a space with basis columns $C$ is $C(C^*C)^{-1}C^*$.
All conditional expectations can be recomputed from the original
data and the fixed choices.

To compare real elements, clear a positive integer denominator.
A nonzero algebraic integer with integral power-basis coordinates
bounded by $B\ge1$ has absolute value at least $(NB)^{-N}$
in the chosen embedding. Indeed its norm is the nonzero integer
determinant of its multiplication matrix, while every conjugate
has absolute value at most $NB$. Exact zero is tested in the
power basis. For a nonzero element this bound permits sign
determination with polynomially many bits. For instance, one
can compute the real and imaginary parts of the chosen root
starting at $\mathrm i$ and repeatedly halving the angle, using
the positive square roots of $(1\pm\cos t)/2$. Bisection gives
the square roots. Even using just
$|\sqrt a-\sqrt b|\leq\sqrt{|a-b|}$ for $a,b\ge0$, the loss of
precision through $\log_2 N$ steps is handled by increasing the
starting precision by a factor polynomial in $N$. Clipping
approximate cosines to $[-1,1]$ cannot increase their errors.
Evaluating the power-basis expansion at the resulting approximation
needs only polynomially many further guard bits by the triangle
inequality. Thus all selections, including the real comparisons,
are deterministic polynomial-time computations. This completes
the proof of Theorem~\ref{ext:quadratic}.

\begin{corollary}\label{ext:relative}
On the oriented bounded-degree graphs above, suppose a proposed
construction has $r\le m+k$ and
$\|T(0)-T_G\|_F\leq\theta\|T_G\|_F$ on the positive instances
with cactus rank $r$ at the flattening bound. A cover of size
at most $k+3K_D m\theta^2$ can be recovered on those instances.
In particular, for a fixed rational $\delta>0$ and a promise
$\tau(G)\leq k$ versus $\tau(G)>k+\delta m$, any fixed positive
rational $\theta$ with $3K_D\theta^2<\delta$ suffices to decide
the promise from such a polynomial-time construction.
\end{corollary}
\begin{proof}
Use $\|T_G\|_F^2=3m$ in Theorem~\ref{ext:quadratic}. For the
decision procedure, reject on any failed check or inconsistent
linear system and accept only on verification of a cover of
size at most $k+\delta m$. The linear calculations can always
be stopped at a failed pivot or rank check. The bounds on their
sizes do not require the cactus rank hypothesis.
\end{proof}

\section{A calculation on four vertices and the endpoint question}\label{sec:closing}

\subsection{From a list to a cover and back}

Consider the cycle with ordered edges $(1,2),(2,3),(3,4),(4,1)$
in that order. Write $g_i=e_{a_i}+e_{b_i}$. At the all-ones
probe the normalized top block is the identity and the normalized
bottom row vanishes. At a general probe $y$ the blocks are
\begin{align*}
 M(y)&=\tfrac12\operatorname{diag}(y_1+y_2,y_2+y_3,y_3+y_4,y_4+y_1),\\
 w(y)&=\tfrac12(y_2-y_1,y_3-y_2,y_4-y_3,y_1-y_4).
\end{align*}
The four-cycle needs two vertices in a cover since it contains two
disjoint edges. The even vertices suffice. The cover construction
gives the following six terms, with one factor in each column.
\[
\begin{array}{c|ccc}
 j& A&B&C\\ \hline
 1&g_1&f_1&c_1\\
 2&g_2&f_2+z&c_2\\
 3&g_3&f_3&c_3\\
 4&g_4&f_4+z&c_4\\
 5&e_2&z&c_1-c_2\\
 6&e_4&z&c_3-c_4
\end{array}
\]
In particular the coefficient of $z\otimes c_2$ in the last two
modes, viewed as a vector in $A$, is $g_2-e_2=e_3$. This sign is
important. Reversing the sign in the fifth term would not produce
the required head.

Suppose now that only the list is presented as a witness. Normalize
the second factors as in Lemma~\ref{rob:list}. No first factor
vanishes at the chosen probe. The matrices in that lemma are
\[
 P=[\,I_4\ \ 0\,],\qquad
 Q=\begin{pmatrix} I_4\\ C_0\end{pmatrix},\quad
 C_0=\begin{pmatrix}1&-1&0&0\\0&0&1&-1\end{pmatrix},
 \quad p=(-1,1,-1,1,1,1).
\]
Indeed the first four evaluations are two, so after top normalization
their top factors are the standard columns. In the bottom coordinate
we subtract one half of the sum of the original four top entries.
This gives $pQ=0$. Now
\[
 I_6-QP=\begin{pmatrix}0&0\\-C_0&I_2\end{pmatrix},\qquad
 pD(y)(I_6-QP)=(-y_2,y_2,-y_4,y_4,y_2,y_4).
\]
The kernel is the plane spanned by the first and third coordinate
probes. The only nonsingular two-row minor of its standard basis
matrix uses rows $1,3$. Taking the complement recovers exactly the
cover $2,4$. A cancellation among three or more contributions to an
entry in a different list would not change the algorithm. It would
only change the intermediate matrices.

There is a second cover decomposition, obtained by taking the odd
vertices. The corresponding plane has nonzero pivot minor $2,4$.
No single jump of independent sets joins these two bases. In
particular a path allowing arbitrary complex summands, with no
restriction on their norms along the path, cannot join the lists at
length six by Theorem~\ref{geom:path}.

\subsection{A cube with the same two choices}

Add an isolated edge $(5,6)$ to the cycle and designate vertex $6$
in the added component. The resulting graph has six vertices, five
edges and minimum cover size three. In the enlarged tensor include
$e_6\otimes z\otimes c_0$. The additional two terms relative to the
cycle list are
\[
 (e_5+e_6)\otimes f_5\otimes c_5,\qquad
 e_6\otimes z\otimes(c_5+c_0).
\]
The result is a concise cube of side six with sixteen ones. Its rank
and border cactus rank are eight. One can also see the lower bound
directly from the subspace equations with an extra column. The tail
forces $y_6=0$ on the common subspace. The edge $(5,6)$ then imposes
nothing further, and the largest possible dimension is two on the
cycle plus one free coordinate at $5$. Thus the common subspace has
codimension at least three, in addition to the five private columns.
The two maximum planes for the cycle extend by the same line at
vertex $5$.

Deleting vertex $6$ gives a residual cover problem on the cycle
and one isolated vertex. The excess over the cube side is precisely
the residual optimum, two. Padding by an identity tensor of side
$a$ changes the side to $6+a$ and the cost to $8+a$. The excess
stays two, illustrating the distinction between making a ratio
close to one and attaining equality.

\subsection{Finite checks and their scope}

The accompanying programs use integer, rational and symbolic
arithmetic. The graph check enumerates all $33\,861$ labeled
simple graphs with at least one edge on two through six vertices.
It checks the signed coefficients after grouping by vertex, and
tests the kernel calculation separately on rational matrices.
The reduction checks enumerate the $256$ subsets of a
$2$-by-$2$-by-$2$ set of triples and test the padding formulas.
They also compare cover costs and support bounds on $7\,408$
choices of graph and designated vertex.

A separate test of the geometry compares the two descriptions of
connectivity on all $1\,099$ labeled simple graphs of orders one
through five, including empty edge sets. It tests the minor weights
by Cauchy--Binet and inclusion--exclusion, and integrates the phases
in~\eqref{orient:choice} conditionally to check centering for all
orientations of the triangle and four-cycle. The linear recovery
checks solve examples in each of the three modes using explicitly
given spans and rational probes. They test the linear identities,
leaving the existence of suitable probes in general to the proofs.
No enumeration of small inputs is used to infer an assertion about
arbitrarily large graphs or a computational hardness result.

\subsection{Recognizing equality before the last slice is added}

The endpoint can also be understood on the original rectangular
tensors with the graph supplied. Delete isolated vertices, which
does not change any rank, and write $n'$ for the remaining order.
Let $f$ be the largest flattening rank.

\begin{proposition}\label{end:forest}
For a nonempty simple graph,
\[
 f=\max(n',m+1),\quad
 R(T_G)=f\ \Longleftrightarrow\ 
 \text{every nontrivial component is a star}.
\]
Given $G$ one can produce an exact decomposition of length
at most $f+2(R(T_G)-f)$ in polynomial time.
\end{proposition}
\begin{proof}
The vertex directions at an edge are spanned by $e_a+e_b,e_b$,
so the first flattening has rank $n'$. Private entries give rank
$m$ in the third mode. The $m$ private slices in the second mode
are independent and the common slice is outside their span since
$e_b$ is never a scalar multiple of $e_a+e_b$. This proves the
formula for $f$.

If $f=m+1$, equality requires a single vertex covering all edges,
which gives a star. For the approximation, fix any edge. In two
trials choose one of its endpoints, delete that vertex and cover
the rest by the endpoints of a maximal matching. In one trial
the chosen vertex belongs to a minimum cover. That trial uses at
most $1+2(\tau(G)-1)$ vertices. Choose the smaller list and use
the cover construction.

If $n'>m+1$, write $a$ for the number of tree components and put
$b=\sum_C(|E(C)|-|V(C)|)$ over components containing a cycle.
Then $b\ge0$, $n'-m=a-b$, and the excess is
\[
 \sum_{C\ {\rm tree}}(\tau(C)-1)
       +\sum_{C\ {\rm cyclic}}\tau(C)+b.
\]
All terms are nonnegative and every cyclic component contributes
positively. Thus equality holds precisely for a forest of stars.
In each tree use the preceding two trials, and on every cyclic
component take endpoints of a maximal matching. The excess of the
resulting length is at most twice the displayed expression. In both
cases a union of star components indeed has rank $n'$ by the cover
formula, including the single-star tie.
\end{proof}

\subsection{The remaining threshold}

The main unresolved question here asks for some absolute $\delta>0$
and a hard distinction between ordinary rank equal to the largest
flattening rank $f$ and complex border rank at least $(1+\delta)f$.
One difficulty is already visible at the level of the reductions.
In the prescribed-ratio construction the deficit in matching size
enters with coefficient one, but the budget above the flattening
bound in the positive case pays for a positive multiple of the
matching input. Making this budget sublinear in the output dimension
also makes the gap sublinear. On these cubes Proposition~\ref{red:read}
gives an algorithmic reason why the loss cannot be removed by tuning
those counts alone.

A second difficulty concerns the information supplied by a larger
tensor. If a positive solution makes a source attain its flattening
rank by an actual finite scheme, the linear systems of
Section~\ref{ext:procedures} can use that equality without access to
the scheme. Explicit rational maps to the graph tensor then reveal
a cover. The algorithm has no such premise for an arbitrary point
in the closure of the locus of scheme spans. Nor does it construct
the maps from their mere existence. Those distinctions delimit the
obstruction and leave the general endpoint open.
\clearpage
\phantomsection
\end{document}